\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfglyphtounicode
  \newcommand{\extendmathmap}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}}
  \extendmathmap{big}\extendmathmap{Big}
  \extendmathmap{bigg}\extendmathmap{Bigg}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{tildewide}{02DC}
\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{linkblue}{RGB}{18,90,150}
\definecolor{deepteal}{RGB}{0,121,119}
\definecolor{burnt}{RGB}{184,77,16}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Sharp gain limits for nonlinear feedback stabilization with controlled directions},pdfauthor={Haibo Lu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{mainA}{Theorem A}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\sphere}{\mathbb S}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}

\newcommand{\cV}{\mathcal V}

\newcommand{\co}{\operatorname{co}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\propos}[1]{Proposition~\ref{#1}}
\newcommand{\corol}[1]{Corollary~\ref{#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\exmp}[1]{Example~\ref{#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
{\bibliofont\fontencoding{OT1}\selectfont}
\title[Sharp gain limits for nonlinear stabilization]{Sharp gain limits for nonlinear feedback stabilization with controlled directions}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\begin{abstract}
We study local asymptotic stabilization under $|u(x)|\le d(|x|)$
by continuous autonomous feedback with unique classical forward
solutions. Consider analytic plants with $n$ states, $n$ commands
and scaled leading velocity $B(p)+G(p)|y|^{q-1}y$ in direction $p$
for input $y$, with invertible $G(p)$, odd $q$ and a uniform
angular steering margin. For odd $n\ge3$ a nondecreasing vanishing
cap works exactly when, on every sufficiently small sphere, its
left limit exceeds the minimum command norm for zero velocity
there. For even $n\ge6$ we average the minimum leading drift of
$\log|x|$ along feasible angular loops. The infimum determines the
infimal coefficient at the largest feasible power exponent. One
negative mean suffices for all small starts. With finitely many
calibrated nondegenerate point or circle contacts, analytic germs
decide attainment and give sharp physical decay orders when feasible.
In coupled polynomial plants, differentiability at zero can require
more gain.
We also treat common directional orbits and planar reversals.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}

How small can a stabilizing command be at each distance from an
equilibrium? Christopherson and Jafari \cite[Question~1]{CJ}
ask when an otherwise locally asymptotically stabilizable system
admits a feedback satisfying
\begin{equation}\label{eq:problem}
        \dot x=f(x,u),\qquad f(0,0)=0,\quad u(0)=0,\qquad
                     |u(x)|\le d(|x|)
\end{equation}
near zero, where $d$ is nondecreasing and tends to zero at zero.
We require a continuous closed-loop field with unique classical
forward solutions. For the class below, our constructions give
continuous autonomous commands smooth off zero. The converse bounds
also cover discontinuous commands yielding such a field.

One input can affect both radial growth and the next direction.
A command that minimizes growth now may steer the state away from
directions favorable for sustained contraction. We ask when a
single closed angular path of negative mean growth suffices to
stabilize from every nearby state.

\subsection{The gain threshold}
We first answer this question for a polynomial plant. Take
$x,u\in\R^n$, $n\ge3$, $r=|x|$, $p=x/r\in S=\sphere^{n-1}$ and $P_p=I-pp^\top$.
Let $B$ be the restriction to $S$ of a homogeneous polynomial
vector field of degree $\ell\ge1$. Take positive integers $a,q$
with $q$ odd and $\ell-a$ even and nonnegative. Consider
\begin{equation}\label{eq:frontplant}
   \dot x=r^\ell B(p)+r^{\ell-a}|u|^{q-1}u,\qquad
   \max_S|P_p B(p)|<\min_S p^\top B(p).
\end{equation}
The two terms have the same order at $|u|=C r^{a/q}$.
Write $\nabla h$ for the spherical gradient.

\begin{mainA}
For \eqref{eq:frontplant} the largest exponent of a feasible power
cap is $a/q$. In the dimensions below, $C r^{a/q}$ permits local
asymptotic stabilization exactly when
\[
 C^q>
 \begin{cases}
    \displaystyle\min_{p\in S}|B(p)|,& n\text{ odd},\\[3pt]
    \displaystyle\sup_{h\in C^\infty(S)}
      \min_{p\in S}
       \frac{(p-\nabla h)^\top B(p)}{|p-\nabla h|},
                  & n\text{ even},\ n\ge6 .
 \end{cases}
\]
For an analytic perturbation by terms of strictly higher order
after the substitution $u=r^{a/q}y$, the infima and exponents
are unchanged. Attainment at the infimum can change.
\end{mainA}

Theorem~A follows from Theorems~\ref{thm:dual} and
\ref{thm:steer}, which allow direction-dependent velocity ellipsoids.
To interpret the second threshold, put $c=C^q$ and suppose
$c>\max_S|P_pB|$. For \eqref{eq:frontplant}, prescribing angular
velocity $v$ in the time $\dd\tau=r^{\ell-1}\dd t$ leaves the least
possible logarithmic radial speed
\[
      p^\top B(p)-\sqrt{c^2-|v-P_pB(p)|^2}.
\]
For even $n\ge6$ the cap works exactly when this expression has
strictly negative mean along some closed, piecewise $C^1$ path
with real square root. The infimum $c_0$ of feasible $c$ can lie
strictly between $\min_S p^\top B$ and $\min_S|B|$. Smooth functions
in Theorem~A give lower bounds. For rational polynomial data and
rational $c>\max_S|P_pB|$, \corol{cor:finite} gives finite
certificates for $c<c_0$ and $c>c_0$.

To construct one feedback in these even dimensions, we first
choose a stationary or smoothly embedded path, using the strict
inequality to allow approximation. We realize it as an orbit
of a smooth tangent field. All trajectories of that field
have a uniform bound on the integral of squared distance to the
orbit, even though large excursions can occur arbitrarily late.
We then solve for a command producing the prescribed angular
velocity at every direction. For a minimizing orbit with interior
velocities, the first
variation leaves an error of order squared distance in the
radial estimate. Its accumulated contribution is thus bounded.
In dimension four the construction applies to stationary
directions and to smooth embedded unknotted witnesses with
interior velocities. The case of arbitrary knots remains open.

For odd $n\ge3$ a topological obstruction can prevent stabilization
even when every initial direction can reach a contracting path.
On each sufficiently small sphere the closed-loop field must point
strictly inward along some radius. In fact, for the analytic class
of \sect{sec:authority}, \thm{thm:odd} gives an exact test. At
\emph{every} sufficiently small $r>0$, the limit of $d$ from
smaller radii must strictly exceed the least command norm needed
to cancel the velocity somewhere on that sphere. A tangent field
obtained by stereographic translation gives sufficiency even when
the excess tends to zero arbitrarily fast.

\subsection{Attainment and regularity}
In even dimensions $n\ge6$, equality at the power threshold
presents a different question. A higher term can vanish along the
original minimizing orbit and still favor a displacement of that
orbit. Suppose a smooth function certifies the leading threshold
with finitely many nondegenerate point or circle contacts as in
Definition~\ref{def:contact}. For the critical power and its
convergent fractional-power corrections, \thm{thm:contact}
reduces attainment to the sign of the least of finitely many
analytic functions. The proof uses radial graphs and, at a circle,
a periodic boundary value problem. If the minimum is negative
for all sufficiently small positive
arguments, the lower and upper physical decay orders agree. An
identically zero minimum
prevents attraction. By \propos{prop:open} the leading certificate
persists at the recomputed threshold under small analytic changes
of the leading data.

The polynomial family \eqref{eq:plantPoly} has a periodic optimum
spanning the state space. Its velocity images rule out a
decomposition into independent lower-dimensional blocks under
smooth state diffeomorphisms and regular input changes. In rescaled
time we add
$r^{2h}\psi(p)+d_2r^{4h}$ to the logarithmic radial speed, where
$h$ is a positive integer and $\psi$ vanishes on the orbit.
At $d_2=0$ the perturbed and leading plants therefore agree over
the orbit, yet only the perturbed plant attains the critical cap
(\propos{prop:shift}).

In the six-dimensional pair of \corol{cor:six}, both corrections
on that orbit point outward. At the same cap $12r$, the plant
with $d_2=1/50$ admits a locally Lipschitz stabilizer with sharp
decay order $T^{-1/38}$ in physical time $T$ from each fixed
small nonzero start. The plant with $d_2=1/40$ admits no stabilizer
under this cap. Even in the first case differentiability at zero
requires strictly more gain. Exponential decay in the rescaled
time gives physical exponential decay for $\ell=1$. For $\ell>1$
the balanced power cap precludes any positive physical exponential
rate.

\subsection{Relation to earlier criteria}
Brockett's obstruction \cite{Brockett} and its continuous versions
\cite{Zabczyk,Coron} concern the image of the joint state and
command map. For its inradius $\Omega_f(r)$ at zero on the joint
radius-$r$ ball, Christopherson and Jafari
\cite[Theorem~5 and Corollary~6]{CJ} give
\[
      \Omega_{f(\cdot,u(\cdot))}(r)
                \le\Omega_f\big(\sqrt{r^2+d(r)^2}\big).
\]
An inverse gain bound uses a specified lower openness rate.
Asymptotic stability alone permits arbitrarily weak rates
\cite[Remark~2]{CJ}. Reflection of the state gives identical
joint inradii for $x^3+u^3$ and $-x^3+u^3$. Zero command suffices
for the second, whereas for the first a cap $cr$ works exactly
for $c>1$, by testing $x>0$ and taking $u=-cx$.
Linear openness and metric regularity are used in \cite{GJKM},
and local sections and composition operators in \cite{CMJ}.
Our thresholds use the velocities available at a prescribed state.

For \eqref{eq:frontplant} with $\ell=1$ the leading system under
its balanced cap also has a bilinear representation. Indeed the
ball of radius $c|x|$ equals $\{Mx:\|M\|\le c\}$ in operator
norm. Gr\"une \cite[Section~4]{Gruene96} computes extremal Lyapunov
exponents for constrained bilinear systems by discounted control
on the sphere. Wang \cite{Wang} characterizes stabilizability
regions using the Lyapunov spectrum.
Wang's construction in \cite[Theorem~3.2]{WangThesis} uses
piecewise analytic feedback on a cone obtained from projective
control sets. Gr\"une \cite[Theorem~2.6]{Gruene} obtains
homogeneous control Lyapunov functions and sampled stabilization
from asymptotic controllability under his homogeneity hypotheses.
In three dimensions, the test of Coleman recalled in
\cite[Theorem~2.1]{MK} examines the stationary directions and
periodic angular trajectories of a given homogeneous field.
Restricting the feedback to be homogeneous can change
stabilizability \cite{SA}. Our necessity arguments allow arbitrary radial
dependence, and the realization gives classical solutions of
one continuous autonomous field. The odd-dimensional examples
in \sect{sec:coupling} distinguish this requirement from the
existence of contracting controlled trajectories.

The infimum of action and its description by dominated functions
are familiar from weak KAM theory \cite{Fathi}. Bernard
\cite[Theorem~1]{Bernard} obtains smooth critical subsolutions
for Tonelli Hamiltonians with a finite hyperbolic Aubry set of
fixed and periodic orbits. We prove the dual formula directly
for our bounded velocity domains. At the analytic endpoint we
assume an explicit leading inequality with positive transverse
Hessian. We use it to continue the minimizing graphs in the
radius, compare every controlled trajectory with them and
construct a feedback attaining the resulting decay order.

\subsection{Common directional orbits and planar systems}
Suppose the initial direction fixes an oriented orbit, and all
admissible commands move the direction along that orbit with
positive speed. We can compare
radii at equal values of the parameter along that orbit.
For nondecreasing caps, even with jumps and nonconvex
velocity sets, \thm{thm:scalar} reduces stabilization to an
entrance test on a sequence of shrinking annuli. A scalar
comparison solution from each outer radius must reach a
prescribed smaller radius, with bounds on time and excursion
uniform in the initial direction at that scale. In the plane,
if logarithmic radial growth per unit angle is bounded,
\corol{cor:turn} reduces the test to strict contraction of a
scalar return.

The minimizing command may jump. To construct a continuous law,
\thm{thm:realize} uses a local state coordinate increasing along
all permissible velocities. Its hypothesis separates zero from
the convex hull of the velocities allowed by the right limit of
the cap. For the plant in Theorem~A, once $c>\max_S|P_pB|$,
the available angular velocities contain a ball about zero in
each tangent space. This precludes a common oriented flow.

Artstein \cite{Artstein} relates smooth control Lyapunov functions
to relaxed stabilization. Lin and Sontag \cite{LS} give a
bounded-input formula from a suitable control Lyapunov function.
The integral approximation in \lem{lem:integrals} is related to
directionally continuous selections \cite{Bressan} and to
Bressan and Colombo \cite[Lemma~3, (4.1)]{BC}, who use
time-dependent selections on a fixed time interval. Ancona and
Bressan \cite{AB} construct discontinuous patchy controls.
Here the clock depends on the controlled velocity and the
approximating command depends only on the state.

The angular integral for a rotating homogeneous planar field
is classical \cite[Theorem~2.1, attributed to Hahn]{JKS}.
Jerbi, Kharrat and Sioud \cite{JKS} treat homogeneous feedback
for planar homogeneous polynomial systems with one affine input.
Zevin and Pinsky \cite[(2.11), (2.14)--(2.17), (3.1)--(3.2)]{ZP}
optimize a radial-to-angular quotient with a rate parameter over
planar matrix choices, including both senses of rotation and real
eigendirections. We consider continuous attainment and
radius-dependent perturbations at an unstable focus in
\thm{thm:focus}. For analytic power inputs along rotating
directions, \thm{thm:powers} decides critical attainment by
a convergent fractional power expansion. Analyticity of a
displacement in a piecewise analytic planar system is studied
under Hypothesis~H in \cite[preprint, Theorem~13]{BPM}. Here
the switching angles result from minimization and can coalesce
at zero.

\medskip
\noindent\textbf{Organization.}
Sections~\ref{sec:authority}--\ref{sec:odd} give the lower bounds,
construct a law from a path and prove the odd-dimensional
criterion. The same change of coordinates used to follow a moving
point in \sect{sec:odd} allows us to follow a displaced circle
in \sect{sec:critical}. The resulting sign test distinguishes
the coupled plants in \sect{sec:coupling}.

The realization theorem of \sect{sec:realization} leads to the
common-orbit criterion of \sect{sec:directions}. We use that
criterion for growth and rates in
Sections~\ref{sec:averages}--\ref{sec:rates} and for analytic
returns and gain ratios in Sections~\ref{sec:analytic}--\ref{sec:windows}.
Sections~\ref{sec:reversals}--\ref{sec:osc} treat planar stops,
reversals and regularity at the optimal gain. In particular,
\propos{prop:reverse-return} combines \thm{thm:realize} with
the return iteration in \corol{cor:turn}. \sect{sec:limits}
collects open cases. Appendix~\ref{sec:choice} supplies the
analytic selection arguments for both parts.

\medskip
\noindent\textbf{Conventions and notation.}
\emph{Plants and feedback.} State and command spaces are Euclidean.
We write $n$ for the
state dimension. In Sections~\ref{sec:realization}--\ref{sec:windows}
$m$ denotes the command dimension. The plant is continuous near $(0,0)$ and $C^1$ there off
$x=0$, with $f(0,0)=0$. We use autonomous static state feedback,
zero at zero, with the local cap in \eqref{eq:problem}. We use the
continuous-field convention of \cite[Section~2 and Remark~3]{CJ}
and also specify when the command itself is continuous. In both
cases the closed-loop ordinary differential equation has unique
classical forward solutions from nearby states.

\emph{Stability.} Local asymptotic
stability means Lyapunov stability and convergence to zero for
all starts in some neighborhood, with forward existence for all
time. Local exponential stability requires
$|x(t)|\le M e^{-\lambda t}|x(0)|$ for some $M\ge1$, $\lambda>0$,
uniformly for all such starts and $t\ge0$ in physical time.
A cap works if it permits local asymptotic stabilization, unless
a rate is specified. All tests and constructions are local.

\emph{Notation.} We write $\co$ for convex
hull, $z_+=\max\{z,0\}$ for real $z$, and $|\cdot|$ for Euclidean
norm or interval length.

\section{Gain thresholds when the command steers the direction}\label{sec:authority}

We minimize the leading logarithmic radial speed at each feasible
angular velocity. The infimum of its means over closed paths gives
the linear term in the lower bound \eqref{eq:dualbound} for all
trajectories. The bound allows a constant offset and an integral
error from higher terms. The upper bounds in \thm{thm:steer}
depend on dimension.

\subsection{The leading velocity ellipsoids}
Write $S=\sphere^{n-1}$, $p=x/r$, $r=|x|>0$ and $P_p=I-pp^\top$.
In Sections~\ref{sec:authority}--\ref{sec:coupling} we take $n\ge3$
and $n$ commands. Let $a,\ell,q$ be positive integers with $q$ odd,
and put
\[
  \alpha=a/q,\qquad s=r^{1/q},\qquad \phi_q(y)=|y|^{q-1}y .
\]
For an analytic plant we assume
\begin{equation}\label{eq:leading}
 r^{-\ell}f(rp,r^\alpha y)
  = F(s,p,y)= B(p)+G(p)\phi_q(y)+s E(s,p,y)
\end{equation}
with $G(p)$ invertible and all functions real analytic up to and
across $s=0$ locally on bounded sets of $y$. Under $x=s^qp$ and
$u=s^ay$, a monomial of degrees $i,j$ in $x,u$ has weight
$qi+aj$. Terms of weight below $q\ell$ must vanish, and those
of weight $q\ell$ must give $B(p)+G(p)\phi_q(y)$. Higher
weights are unrestricted. The \emph{exact leading plant}
has $E=0$.

Throughout these sections the balanced power cap has the form
\begin{equation}\label{eq:ccap}
     d(r)=C r^\alpha,\qquad c=C^q.
\end{equation}
We express thresholds in $c$ and take the $q$th root to obtain
the gain in the original command. The equations in the time
$\dd\tau=r^{\ell-1}\dd t$ are
\begin{equation}\label{eq:tauSphere}
    p'=V=P_p F,\qquad (\log r)'=b=p^\top F,\qquad |y|\le C .
\end{equation}
Here and below a prime in a trajectory equation denotes differentiation
in $\tau$ unless a different variable is specified. A bound
$r(\tau)\le M e^{-\lambda\tau}r(0)$ is called a rate $\lambda$
in $\tau$. For $\ell=1$ this is the physical exponential estimate.

Let $K=G^{-\top}G^{-1}$ and define
\[
 k=p^\top Kp,\qquad e_p(w)=p^\top Kw/k,\qquad
 |w|_{\perp,p}=|G^{-1}(w-e_p(w)p)|,\qquad \Omega=P_pB.
\]
The last seminorm is a norm on $T_pS$. We often omit the subscript
$p$. Our uniform steering assumption is
\begin{equation}\label{eq:authority}
 c_{\rm turn}:=\max_S|\Omega|_\perp
      < c_{\rm rad}:=\min_S \frac{p^\top B}{|G^\top p|}.
\end{equation}
For $G=I$ this just compares the largest tangential speed with the
smallest outward speed. Below $c_{\rm rad}$ even the least
radial speed is strictly positive near zero. Above $c_{\rm turn}$
the leading angular velocity set contains a fixed ball about zero
in each tangent space. We will also use $e_p(B)>0$.
Indeed, $e_p(\Omega)=e_p(B)-p^\top B$ and
\[
 \begin{aligned}
 p^\top B-e_p(B)
  &=p^\top G G^{-1}\big(\Omega-e_p(\Omega)p\big)\\
  &\le |G^\top p|\,|\Omega|_{\perp,p}
  <c_{\rm rad}|G^\top p|\le p^\top B .
 \end{aligned}
\]
At $s=0$ the velocity fills the ellipsoid $|G^{-1}(F-B)|\le c$.
For $F=v+bp$ with $v\in T_p S$, orthogonal projection in the
metric $K$ gives
\[
 |G^{-1}(F-B)|^2
  =|v-\Omega|_{\perp,p}^2+k\big(b+e_p(v)-e_p(B)\big)^2.
\]
We therefore obtain the angular velocity set and the least
logarithmic radial speed at each of its velocities,
\begin{align}
 D_c(p)&=\{v\in T_pS: |v-\Omega|_\perp\le c\},\label{eq:D}\\
 L_c(p,v)&= e_p(B)-e_p(v)
     -\sqrt{(c^2-|v-\Omega|_\perp^2)/k} .\label{eq:L}
\end{align}
To keep the direction fixed we must take $v=0$. In
Figure~\ref{fig:velocity} the velocities $F=\zeta e+bp$ satisfy
$(\zeta-3)^2+(b-4)^2\le81/4$. The least radial speeds at
the open and filled dots are
\[
 L_c(p,0)=4-3\sqrt5/2>0,\qquad L_c(p,\Omega)=-1/2 .
\]
Here every inward velocity changes the direction.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.57cm,y=.57cm,>=Latex,font=\small]
  \fill[linkblue!6] (3,4) circle[radius=4.5];
  \begin{scope}
    \clip (-1.5,-.5) rectangle (7.5,0);
    \fill[deepteal!32] (3,4) circle[radius=4.5];
  \end{scope}
  \draw[black!60,dashed,thick] (7.5,4) arc[start angle=0,end angle=180,radius=4.5];
  \draw[deepteal,very thick] (-1.5,4) arc[start angle=180,end angle=360,radius=4.5];
  \draw[->] (-2.20,0)--(8.42,0) node[above right,inner sep=1.8pt] {$\zeta$};
  \draw[->] (0,-.86)--(0,9.20) node[above] {$b$};
  \draw[black!45,densely dotted] (-1.5,4)--(-1.5,-1.34) (7.5,4)--(7.5,-1.34);
  \draw[black!55,densely dotted] (0,4)--(3,4)--(3,-.5);
  \node[left] at (0,4) {$4$};
  \node[above right,inner sep=2pt] at (3,0) {$3$};
  \draw[linkblue,thick,->] (3,4)--(5.7,7.6)
     node[pos=.58,sloped,above] {$c=9/2$};
  \fill (3,4) circle[radius=2pt] node[below right] {$B$};
  \draw[linkblue,thick,{Bar}-{Bar}] (-1.5,-1.34)--(7.5,-1.34);
  \node[below,linkblue] at (3,-1.40)
     {$\{\zeta:\zeta e\in D_c(p)\}=[-3/2,15/2]$};
  \draw[burnt,thick] (0,{4-3*sqrt(5)/2})--(-2.5,1.65)--(-3,1.65);
  \draw[burnt,very thick,fill=white] (0,{4-3*sqrt(5)/2}) circle[radius=2.45pt];
  \node[burnt,anchor=south east,inner sep=2pt] at (-2.8,1.65)
     {fixed direction};
  \node[anchor=north east,inner sep=2pt] at (-2.8,1.65)
     {$L_c(p,0)>0$};
  \draw[deepteal,thick] (3,-.5)--(6.2,-.90)--(8.7,-.90);
  \fill[deepteal] (3,-.5) circle[radius=2.45pt];
  \node[deepteal,anchor=south west,inner sep=2pt] at (8.6,-.90)
     {moving direction};
  \node[anchor=north west,inner sep=2pt] at (8.6,-.90)
     {$L_c(p,\Omega)=-1/2$};
  \draw[black!75,->] (7.89,2.36)--(6.6,1.3);
  \node[right] at (7.75,2.57) {$b=L_c(p,\zeta e)$};
\end{tikzpicture}
\caption{A section of the velocity ball with $G=I$, $\Omega=3e$,
$|e|=1$, $p^\top B=4$ and $c=9/2$.}
\label{fig:velocity}
\end{figure}

For interior velocities we can impose the angular equation
exactly even in the presence of higher terms.

\begin{lemma}\label{lem:lift}
On every compact subset of $c>0$, $v\in\operatorname{int}D_c(p)$
(interior in $T_pS$), the minimum of $b$ at $V=v$, $|y|^q\le c$,
and its unique minimizing command are analytic for small $s$.
Denote them by $L(s,p,v,c)$ and $Y(s,p,v,c)$. Then $|Y|^q=c$,
$L(0,p,v,c)=L_c(p,v)$ and $\partial_c L<0$ there.
\end{lemma}

\begin{proof}
At $s=0$ the lower root $b=L_c(p,v)$ corresponds to
$\phi_q(y)=G^{-1}(v+bp-B)$ of norm $c>0$. Since $\phi_q^{-1}$
is analytic off zero, we can solve $F(s,p,y)=v+bp$ locally
for $y=y(s,p,v,b)$. Write $Q=|y(s,p,v,b)|^{2q}$. At the
leading root,
\[
 \partial_b Q=2k\big(b-e_p(B)+e_p(v)\big)<0.
\]
The analytic implicit function theorem applied to $Q=c^2$
gives $b=L(s,p,v,c)$ and the corresponding command $Y$.
In particular, $\partial_c L=2c/\partial_b Q<0$, and locally
any smaller $b$ violates the cap.

If a competing minimizer existed along a sequence $s\to0$,
compactness would give a limit with value at most the leading
minimum, since our branch is feasible. The leading minimizer
is unique. The competing commands would therefore enter the
neighborhood of local uniqueness. This argument also applies
when $(p,v,c)$ varies in the specified compact set.
\end{proof}

\subsection{Two quantities determined by the plant}
Let $c>c_{\rm turn}$. A path of period $T>0$ will mean a continuous,
piecewise $C^1$ map $\gamma:[0,T]\to S$ with matching endpoints
and $\dot\gamma\in D_c(\gamma)$ on each smooth piece. Constant
paths are allowed. Define
\begin{equation}\label{eq:muC}
 \mu(c)=\inf_{T,\gamma}\frac1T\int_0^T L_c(\gamma,\dot\gamma)\dd\tau,
 \qquad \nu(c)=\min_{p\in S}L_c(p,0).
\end{equation}
The inequality $\mu\le\nu$ can be strict. We give dual expressions
which avoid searching over all periods for lower bounds. Below,
$\nabla$ denotes the spherical gradient.

\begin{theorem}\label{thm:dual}
Both $\mu$ and $\nu$ are locally Lipschitz, strictly decreasing on
$(c_{\rm turn},\infty)$ and tend to $-\infty$. For $\lambda\ge0$
let $c_\lambda$ and $b_\lambda$ be the unique roots of
$\mu(c)+\lambda=0$ and $\nu(c)+\lambda=0$, respectively. Then
$c_{\rm rad}\le c_\lambda\le b_\lambda$, and
\begin{align}
 c_\lambda
  &=\sup_{h\in C^\infty(S)}\min_{p\in S}
  \frac{(p-\nabla h)^\top B+\lambda}{|G^\top(p-\nabla h)|},
       \label{eq:ratio}\\
 b_\lambda&=\min_{p\in S}|G^{-1}(B+\lambda p)|.\label{eq:bGain}
\end{align}
For any trajectory under \eqref{eq:ccap} in a small punctured ball,
\begin{equation}\label{eq:dualbound}
 \log\frac{r(\tau)}{r(0)}\ge
      \mu(c)\tau-K_0-K_1\int_0^\tau r(\xi)^{1/q}\dd\xi
\end{equation}
with constants independent of the trajectory and with $K_1=0$
for the exact leading plant.
\end{theorem}

\begin{proof}
We prove the variational formula, then derive the thresholds and
the trajectory estimate.

\step{Step 1. A function dominated by the action.}
Fix $p_0\in S$. For $p\in S$ let $h(p)$ be the infimum of
$\int_0^T(L_c(\gamma,\dot\gamma)-\mu(c))\dd\tau$ over admissible
piecewise $C^1$ paths from $p_0$ to $p$ of arbitrary duration
$T>0$. Any two points can be joined on a
shortest great-circle arc at a fixed sufficiently small speed by
\eqref{eq:authority} and \eqref{eq:D}. Such a joining path has
absolute cost bounded by a constant times the spherical distance.
Appending the return arc to $p_0$ bounds the infimum below since
every closed path has nonnegative cost. Appending short arcs at
either endpoint gives a Lipschitz bound on $h$. Moreover,
\begin{equation}\label{eq:dom}
 h(p(T))-h(p(0))\le\int_0^T (L_c(p,p')-\mu(c))\dd\tau
\end{equation}
on any admissible segment. The bounds are uniform for $c$ in a
compact subinterval of $(c_{\rm turn},\infty)$.

\step{Step 2. Smooth lower certificates.}
For $|z|\le c$ put $W_z(p)=P_p(B+Gz)$ and $a_z(p)=p^\top(B+Gz)$.
On a solution of $p'=W_z(p)$ the integrand in \eqref{eq:dom}
is at most $a_z(p)-\mu(c)$. We smooth $h$ without requiring
derivatives along arbitrary curves through its singularities.

We average $h(Rp)$ over $R\in SO(n)$ against a nonnegative smooth
density of mass one supported on $\|R-I\|\le\epsilon$, relative to
the volume induced by the Euclidean matrix norm. The average
$h_\epsilon$ is smooth. Indeed, locally write $p=Q(p)p_*$ by a
smooth rotation and change variable from $R$ to $RQ(p)$, so
differentiation acts on the density. The volume is invariant under
this change. The Lipschitz constant does not increase. For the
flow $\varphi_t$ of $W_z$ we have
\[
   |R\varphi_t(p)-\varphi_t(Rp)|
       \le K\epsilon t+O(t^2)\qquad(t\downarrow0)
\]
uniformly in $z,p,R$, by comparing the initial velocities.
We apply \eqref{eq:dom} to $\varphi_t(Rp)$, use the Lipschitz
bound to replace $h(\varphi_t(Rp))$ by $h(R\varphi_t(p))$,
and average over $R$. Since $a_z(Rp)=a_z(p)+O(\epsilon)$, taking
the right derivative at $t=0$ gives
\[
    a_z(p)-dh_\epsilon(W_z(p))\ge\mu(c)-K'\epsilon .
\]
For any smooth $g$ we have
\[
 \min_{|z|\le c}\{a_z(p)-dg(W_z(p))\}
     =(p-\nabla g)^\top B-c|G^\top(p-\nabla g)|.
\]
A uniform lower bound on this expression bounds $\mu(c)$ below.
Indeed, along each admissible path we may choose the leading
velocity $\dot\gamma+L_c(\gamma,\dot\gamma)\gamma$ and integrate.
On a closed path the integral of $dg(\dot\gamma)$ vanishes.
Taking $g=h_\epsilon$ and letting $\epsilon\downarrow0$ gives
the reverse bound. Thus
\begin{equation}\label{eq:dualc}
 \mu(c)=\sup_{h\in C^\infty(S)}\min_{p\in S}
 \big\{(p-\nabla h)^\top B-c|G^\top(p-\nabla h)|\big\}.
\end{equation}

\step{Step 3. Dependence on the gain.}
Since $|p-\nabla h|\ge1$, the factors $|G^\top(p-\nabla h)|$
have a common strictly positive lower bound. Thus $\mu$ decreases
at least linearly. On compact gain intervals the approximating
$h_\epsilon$ of Step 2 have uniformly bounded gradients, so using
them at a second gain gives the reverse Lipschitz bound.
The same properties for $\nu$ follow from \eqref{eq:L}.
At $c_{\rm rad}$, $h=0$ in \eqref{eq:dualc} gives
$\nu\ge\mu\ge0$. Hence both roots exist and have the stated
order. For $c>c_{\rm turn}$, strict monotonicity and \eqref{eq:dualc}
give
\[
 \begin{aligned}
 c<c_\lambda
 &\iff \mu(c)+\lambda>0\\
 &\iff \exists h\in C^\infty(S)\quad
 \min_{p\in S}\frac{(p-\nabla h)^\top B+\lambda}
                     {|G^\top(p-\nabla h)|}>c .
 \end{aligned}
\]
The second equivalence uses the positive denominator and
compactness for each fixed $h$. This proves \eqref{eq:ratio}
without assuming that the supremum is attained.
Since $e_p(B)>0$, the ellipsoid of velocities first meets the
ray $-\lambda p-\R_+ p$
at $-\lambda p$ as $c$ increases. Indeed,
$|G^{-1}(B+tp)|^2$ has derivative $2k(e_p(B)+t)>0$ for
$t\ge\lambda$. Minimization over $p$ gives \eqref{eq:bGain}.

\step{Step 4. A bound for actual trajectories.}
Along any actual trajectory, take $z=\phi_q(y)$ at the current
state. By \eqref{eq:tauSphere} and Step~2,
\[
 \begin{aligned}
  (\log r-h_\epsilon(p))'
   &\ge a_z(p)-dh_\epsilon(W_z(p))-K_1r^{1/q}\\
   &\ge\mu(c)-K'\epsilon-K_1r^{1/q}.
 \end{aligned}
\]
The uniform gradient bound allows $K_1$ to be chosen independently
of $\epsilon$. We first integrate up to $\tau$, use the uniform
oscillation bound on $h_\epsilon$, then let $\epsilon\downarrow0$
to obtain \eqref{eq:dualbound}.
\end{proof}

For polynomial leading coefficients, strict comparisons with
$c_\lambda$ can be certified by finite data. This is useful when
neither an optimal path nor an optimizing smooth $h$ is known.

\begin{cor}\label{cor:finite}
Suppose the restrictions $B,G$ in \eqref{eq:leading} are given
by rational polynomials satisfying the stated hypotheses, and
$c>c_{\rm turn}$, $\lambda\ge0$ are rational. There are two
searches using only rational arithmetic. One terminates exactly
when $c<c_\lambda$ and the other exactly when $c>c_\lambda$.
\end{cor}

Neither search terminates at equality. We give the proof in
\sect{sec:certificates} after establishing the path approximation.

\subsection{Which threshold governs feedback?}
The choice between \eqref{eq:ratio} and \eqref{eq:bGain} depends
on the topology of $S$. The difference already occurs with
$G=I$. We call a smooth embedded periodic path \emph{unknotted}
if it is the image of a parametrized great circle of the same period
under a diffeomorphism of $S$.

\begin{theorem}\label{thm:steer}
Assume \eqref{eq:leading} and \eqref{eq:authority}.
\begin{enumerate}
\item For even $n\ge6$ the largest feasible power exponent is
$\alpha$ and the infimum coefficient there is $c_0^{1/q}$.
The exact leading plant admits asymptotic stabilization under
\eqref{eq:ccap} exactly when $c>c_0$. With arbitrary higher terms,
$c>c_0$ suffices and $c<c_0$ is impossible.
\item For odd $n$ the same assertions hold with $b_0$ in place of
$c_0$. The exact criterion including higher terms and arbitrary
nondecreasing caps is given in \thm{thm:odd}.
\item In every dimension considered here, a rate $\lambda>0$ in
$\tau$ requires $c\ge c_\lambda$ and is possible for $c\ge b_\lambda$.
For even $n\ge6$, $c>c_\lambda$ suffices. In these even dimensions
the rate is attained at $c=c_\lambda$ if $\mu(c)$ is realized
by a stationary path or by a smooth embedded periodic path with
interior velocities.
\end{enumerate}
The negative conclusions allow any command giving a continuous
closed-loop field and unique classical forward solutions. The
constructions give continuous static commands, smooth off zero.
In dimension four the sufficient conditions involving $\mu(c)$
hold whenever a strict path with mean below the desired bound can
be chosen smooth, embedded and unknotted with interior velocities,
or stationary. The same geometric restriction applies to the
periodic witness at equality. The lower bounds hold unchanged.
\end{theorem}

\begin{proof}[Proof of the lower bounds from closed paths]
If $c<c_{\rm rad}$ the radial derivative is positive for small
$r>0$. This also excludes every cap $o(r^\alpha)$.
For $c\ge c_{\rm rad}$, \eqref{eq:dualbound} applies. On a
trajectory tending to zero, $\tau\to\infty$ since $(\log r)'$ is
bounded, and the last integral in \eqref{eq:dualbound} is $o(\tau)$.
Consequently $\mu(c)>0$ excludes attraction, and $\mu(c)=0$
excludes it for the exact leading plant. A rate $\lambda>0$
requires $\mu(c)+\lambda\le0$.

In physical time $|\dot x|\le K r^\ell$ under every fixed
balanced cap. For $\ell>1$ integration of $\dot r\ge-Kr^\ell$
gives
\[
 r(t)\ge r_0\big(1+K(\ell-1)t r_0^{\ell-1}\big)^{-1/(\ell-1)}
\]
for $r_0=r(0)>0$ while the trajectory stays in the ball.
This excludes every positive physical exponential rate. For
$\ell=1$ the analogous bound is $r(t)\ge r_0e^{-Kt}$. In
either case a nonzero trajectory cannot reach zero in finite time.
\end{proof}

We prove the upper bounds of \thm{thm:steer} in
\sect{sec:transport} and the stronger obstruction in part~(2)
in \sect{sec:odd}.

For the exact leading plant \eqref{eq:dualc} is a version of the
critical action formula with a bounded velocity domain. Domination
and the differential inequality for a Tonelli Lagrangian are
classical \cite[Propositions~4.2.1--4.2.3]{Fathi}. The path infimum
alone misses the odd-dimensional obstruction in \thm{thm:steer}(2).
For the upper bound we need to realize one suitable witness by a
law defined at every direction.

\section{From a closed path to one feedback on the sphere}\label{sec:transport}

A strict upper bound on $\mu(c)$ lets us replace the witnessing
path. For even $n\ge6$ we choose a smooth embedded path and realize
it as a periodic orbit of a smooth tangent field. Along \emph{every}
trajectory of this field the integral of squared distance to the
orbit is bounded uniformly in the initial direction, despite
possible late excursions. We first explain which paths can be
transported from a great circle.

\subsection{Perturbation and transport of a path}
For $n\ge4$ a strict upper bound allows an embedded witness.
We include the dimension count, since smoothing a self-intersection
alone would give insufficient information about the knot type.

\begin{lemma}\label{lem:isotopy}
Suppose $c>c_{\rm turn}$. If $n\ge4$, a strict upper bound on
$\mu(c)$ is witnessed by a smooth embedded periodic path of
strictly smaller mean with interior velocities. If $n\ge5$, every
smooth embedded periodic path in $S$ is unknotted.
\end{lemma}

\begin{proof}
We first obtain a smooth path with room to perturb its velocity.
Two dimension counts then give an embedding and, in the higher
dimensions, an isotopy to a great circle.

\step{Step 1. Smoothing within the velocity constraint.}
We slow a witnessing path by multiplying its velocities by
$1-\epsilon$ and its period by $(1-\epsilon)^{-1}$. Convexity
of \eqref{eq:D} and the uniform ball about zero give a common
interior margin. The mean changes continuously, so for small
$\epsilon$ the bound remains strict.

We smooth the slower path by periodic convolution in $\R^n$
and project radially back to $S$. Positions converge uniformly
and velocities converge away from the finitely many corners,
with a uniform bound. At time $t$ the derivative after projection
differs by $o(1)$ uniformly from an average of nearby velocities
projected to $T_{\gamma(t)}S$. By \eqref{eq:D} these projected
velocities still have a common margin there, even near a corner.
Convexity preserves this margin under averaging. The final change
of base point is uniformly small, so both the velocity constraint
and the strict mean bound persist.

\step{Step 2. Embedding for $n\ge4$.}
In stereographic coordinates off a point outside the curve, put
$d=n-1$. Such a point exists since a smooth curve has zero
$d$-dimensional volume for $d>1$. Write its expression in $\R^d$
as $y(t)$ of period $T$, and perturb by
\begin{equation}\label{eq:loopperturb}
     A\cos(2\pi t/T)+B\sin(2\pi t/T),\qquad A,B\in\R^d .
\end{equation}
A zero derivative determines one of the vectors $A,B$ from $t$
and the other vector. A coincidence at distinct times modulo $T$
determines one from two times and the other vector. In each case
at least one scalar coefficient is nonzero. The bad parameters
are contained in countably many smooth images of compact coordinate
boxes of dimension at most $d+2<2d$. Each image has measure zero,
as seen by covering the box by cubes of side $1/j$ and bounding
the diameter of each image by $O(1/j)$. Hence arbitrarily small
$C^1$ perturbations of the desired kind exist.

\step{Step 3. Isotopy for $n\ge5$.}
We remove a pole outside both the great
circle and the desired curve. We interpolate their parametrizations
linearly in the chart with parameter $u\in[0,1]$, adding
$u(1-u)$ times \eqref{eq:loopperturb}. The additional variable
$0<u<1$ raises the dimension bound to $d+3$, which is strictly
less than $2d$ precisely when $d\ge4$.
The endpoints are embeddings already. Thus a smooth family of
embeddings $\gamma_u$ joins the parametrizations. We extend the
velocity $\partial_u\gamma_u(t)$ to a smooth time-dependent
tangent field on $S$. Indeed the graph $(u,t)\mapsto
(u,\gamma_u(t))$ is embedded, so locally we can extend the
coefficients constantly in transverse coordinates, use cutoffs
and a smooth partition of unity, and project to the tangent
planes. Its flow from $u=0$ to $u=1$ gives the required
diffeomorphism by uniqueness.
\end{proof}

\subsection{Uniform control of excursions}
Distances to subsets of $S$ below are Euclidean. The next fields
have explicit flows before a change of coordinates and a positive
change of speed. Pointwise convergence of distances will be less
useful than a uniform integral estimate.

\begin{lemma}\label{lem:excursion}
Let $c>c_{\rm turn}$. Let $\Gamma$ be a point of $S$ or, for
even $n$, the image of an unknotted smooth embedded periodic path
$\gamma$ with interior velocities in $D_c$. There is a smooth
tangent field $W$ with interior velocities, equal to zero at the
point or to $\dot\gamma$ along the path, such that
\begin{equation}\label{eq:excursion}
   \sup_{p(0)\in S}\int_0^\infty \dist(p(\tau),\Gamma)^2\dd\tau
               <\infty,\qquad p'=W(p).
\end{equation}
For a point target $W=O(\dist(\cdot,\Gamma)^2)$ there.
\end{lemma}

\begin{proof}
\step{Case 1. A point.}
We take the point as the pole of stereographic coordinates
$y$ and use translation $y'=e_1$ in the chart. In the inverted coordinate
$w=y/|y|^2$ this is $w'=|w|^2 e_1-2w_1w$, so the field extends
smoothly with a quadratic zero. Squared distance from the pole is
$4/(1+|y|^2)$ and its time integral is at most $4\pi$. Multiplication
by a sufficiently small positive constant gives
interior velocities and preserves the integral bound up to a
constant factor.

\step{Case 2. A circle.}
For $n=2k_*$, we identify $\R^n$ with $\C^{k_*}$. Let $N$ be the
shift $N(z_1,\ldots,z_{k_*})=(z_2,\ldots,z_{k_*},0)$. The flow
\begin{equation}\label{eq:jordan}
  z(\tau)=e^{2\pi i\tau/T}\frac{w(\tau)}{|w(\tau)|},
              \qquad w(\tau)=\exp(\tau N)z(0)
\end{equation}
has smooth tangent field $2\pi i z/T+P_z Nz$ with the real
orthogonal projection. It traverses the first coordinate circle
$\Gamma_0$ in period $T$. Since $w'=Nw$,
\begin{equation}\label{eq:jordan-bound}
  \dist(z,\Gamma_0)^2=2(1-|z_1|)
          \le 2\,|w'|^2/|w|^2.
\end{equation}
Each component $w_j$ is a polynomial and $|w'_j|\le|w|$.
If its degree is $h\ge1$ with complex roots $\zeta_l$ counted
with multiplicity, logarithmic differentiation gives almost
everywhere
\[
 \frac{|w_j'|^2}{|w|^2}
 \le \min\left(1,\left(\sum_{l=1}^h
             \frac1{|\tau-\Re\zeta_l|}\right)^2\right)
 \le \sum_{l=1}^h\min\left(1,\frac{h^2}{|\tau-\Re\zeta_l|^2}\right).
\]
Translation by $\Re\zeta_l$ does not affect the integral, and
\[
 \int_{-\infty}^\infty\min(1,h^2/u^2)\dd u
     =2h+2\int_h^\infty h^2/u^2\dd u=4h .
\]
Thus the integral for this component is at most $4h^2$,
independently of its roots. Constant and zero components contribute
nothing. Summing over $j$ proves \eqref{eq:excursion} for
$\Gamma_0$.

A diffeomorphism carrying the parametrized circle to $\gamma$ has
bounded Lipschitz constant and preserves the estimate up to a
constant. The transported field is feasible with a strict margin
near $\Gamma$. Multiply it by a smooth positive factor equal to
one on a smaller neighborhood, equal to a sufficiently small
constant outside the first and between the two values elsewhere.
Convexity and the uniform ball about zero give interior velocities.
The positive lower bound of the factor preserves
\eqref{eq:excursion} under the time change.
\end{proof}

For example, take three complex coordinates in \eqref{eq:jordan}
and $z(0)$ proportional to $(b^2/2,-b,1)$ with $b>0$.
Then $w(\tau)$ is proportional to
$((\tau-b)^2/2,\tau-b,1)$, so
\begin{equation}\label{eq:delay}
     \dist(z(\tau),\Gamma_0)^2=\frac4{2+(\tau-b)^2}.
\end{equation}
The squared distance starts at $4/(2+b^2)$ and reaches $2$ at
$\tau=b$, however large $b$ is (Figure~\ref{fig:excursions}).
In particular there is no uniform time after which all trajectories
stay close to the circle. The squared distance has integral at most $2\sqrt2\pi$.
The distance itself has divergent integral.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.69cm,y=1.29cm,>=Latex,font=\small]
  \draw[black!17] (0,1)--(18,1) (0,2)--(18,2);
  \draw[->] (0,0)--(18.65,0) node[right] {$\tau$};
  \draw[->] (0,0)--(0,2.43);
  \node[rotate=90,anchor=center] at (-1.22,1.16)
       {$\dist(z,\Gamma_0)^2$};
  \foreach \i in {0,3,6,9,12,15,18}
    \draw (\i,0)--(\i,-.055) node[below] {$\i$};
  \foreach \i in {1,2}
    \draw (0,\i)--(-.09,\i) node[left] {$\i$};
  \draw[deepteal,very thick,domain=0:18,samples=181]
       plot (\x,{4/(2+(\x-3)*(\x-3))});
  \draw[burnt,very thick,dashed,domain=0:18,samples=181]
       plot (\x,{4/(2+(\x-9)*(\x-9))});
  \draw[linkblue,very thick,dash pattern=on 4pt off 2pt on 1pt off 2pt,domain=0:18,samples=181]
       plot (\x,{4/(2+(\x-15)*(\x-15))});
  \node[above,deepteal] at (3,2.03) {$b=3$};
  \node[above,burnt] at (9,2.03) {$b=9$};
  \node[above,linkblue] at (15,2.03) {$b=15$};
\end{tikzpicture}
\caption{Squared distance to $\Gamma_0$ in the time of
\eqref{eq:jordan}. The peak in \eqref{eq:delay} moves to
$\tau=b$ with its height and the integral bound unchanged.}\label{fig:excursions}
\end{figure}

\subsection{Realizing a mean, including a minimizing mean}
An additive error proportional to the distance in
\eqref{eq:excursion} might have divergent integral. At a minimizing
periodic path the first variation gives a primitive whose
subtraction leaves a quadratic error.

\begin{lemma}\label{lem:jet}
Let $\Gamma,W$ be as in \lem{lem:excursion} and put $l(p)=L_c(p,W(p))$.
For $\Gamma=\{p_*\}$ put $\bar l=L_c(p_*,0)$. In the periodic
case let $\bar l$ be the mean of $l$ along $\gamma$.
For each $\epsilon>0$ there is $K_\epsilon$ such that
\begin{equation}\label{eq:realMean}
      \int_0^t l(p(\tau))\dd\tau
                 \le K_\epsilon+(\bar l+\epsilon)t,\qquad p'=W(p).
\end{equation}
One can take $\epsilon=0$ when $\bar l=\mu(c)$, and also for a
point attaining $\nu(c)$ with $\bar l=\nu(c)$.
\end{lemma}

\begin{proof}
For a point we set $H=0$. For a periodic path we extend the periodic
primitive of $l(\gamma)-\bar l$ smoothly to $H$ on $S$, using
local transverse coordinates and cutoffs. In either case
$l-\bar l-dH(W)$ vanishes on $\Gamma$. By continuity near
$\Gamma$ and compactness away from it,
\[
    l-\bar l-dH(W)\le\epsilon+C_\epsilon\dist(\cdot,\Gamma)^2 .
\]
Integration using \eqref{eq:excursion} and boundedness of $H$
proves \eqref{eq:realMean}. For a point with $\bar l=\mu(c)$
we also have $\bar l=\nu(c)$ since $\mu(c)\le\nu(c)\le\bar l$.
At any minimizer of $L_c(p,0)$, Taylor's formula and the
quadratic zero of $W$ give $l-\nu(c)=O(\dist(\cdot,\Gamma)^2)$,
so the same argument gives zero error.

Suppose now that $\gamma$ is periodic with $\bar l=\mu(c)$.
In local coordinates $x$ on
$S$ write $L=L_c$, with velocity variable $v$. The action of
$L-\bar l$ has a minimum zero over closed paths of free period.
The uniform interior margin permits both variations of the path
and small changes of its period. Integration by parts
against variations supported in a coordinate interval gives
$(d/d\tau)L_v=L_x$ along $\gamma$. Consequently $L_v v-L$ is
constant there. Varying the duration by a factor $a$ gives
\[
  0=\left.\frac{d}{da}\right|_{a=1}
       \int_0^T a\{L(\gamma,\dot\gamma/a)-\bar l\}\dd\tau
    =\int_0^T (L-\bar l-L_v\dot\gamma)\dd\tau .
\]
Hence $L_v\dot\gamma=L-\bar l$ pointwise. This is exactly the
derivative of the primitive along $\gamma$. We can therefore
prescribe the full differential $dH=L_v$ on the curve. In
coordinates $(\theta,y)$ with $y=0$ on the curve, we add the
transverse linear term with coefficients given by $L_v$.
The local functions agree in value and first derivative on
the curve, so a partition of unity preserves both prescriptions.

Now $L(x,v)-\bar l-dH_x(v)$ vanishes along
$(\gamma,\dot\gamma)$. Its velocity derivative vanishes by the
prescription of $dH$. Its spatial derivative also vanishes, since
$D^2H\,\dot\gamma=(d/d\tau)L_v=L_x$ in these coordinates.
After setting $v=W(x)$ the error is therefore
$O(\dist(x,\Gamma)^2)$. A second application of \eqref{eq:excursion}
proves the assertion.
\end{proof}

In \thm{thm:steer} the strict inequalities allow a small loss in
the mean. The zero-error cases of \lem{lem:jet} are needed when
we aim at a prescribed positive rate at its threshold.

\begin{proof}[Proof of the upper bounds in \thm{thm:steer}]
For the asymptotic assertion set $\lambda=0$. If $n\ge6$ is
even and $c>c_\lambda$, we choose by \lem{lem:isotopy} an
unknotted smooth embedded periodic path with interior velocities
and mean below $-\lambda$. In dimension four we use the witness
in the statement. We take $W$ from \lem{lem:excursion} and
choose $\epsilon$ in \lem{lem:jet} small enough to keep the
mean bound strictly below $-\lambda$. At $c=c_\lambda$ with
$\lambda>0$ we use the stated minimizing witness directly and
take $\epsilon=0$.

In every dimension we can also take a point minimizing $L_c(p,0)$.
This gives mean $\nu(c)$ with $\epsilon=0$, sufficient when
$c>b_0$ for attraction or $c\ge b_\lambda$ for rate $\lambda>0$.

In each case, for some $\beta>0$ with $\beta\ge\lambda$, we have
$\int_0^\tau l(p(\xi))\dd\xi\le K-\beta\tau$.
Use the actual static command
\begin{equation}\label{eq:Wlaw}
      u(rp)=r^\alpha Y(s,p,W(p),c),\qquad u(0)=0 .
\end{equation}
By \lem{lem:lift}, $p'=W(p)$ exactly, and
$|(\log r)'-l(p)|\le K_1 r^{1/q}$. Choose the working ball so that
the error is at most $\beta/2$. Up to its first exit,
\[
    r(\tau)\le e^K r(0)e^{-\beta\tau/2}.
\]
Small starts never exit. The temporary loss of half the rate
allows the estimate
\[
 \int_0^\tau r(\xi)^{1/q}\dd\xi
       \le (2q/\beta)e^{K/q} r(0)^{1/q}.
\]
Integrating the logarithmic inequality again with this bound
gives rate $\beta$, including the case $\beta=\lambda>0$.

The command is smooth on the punctured ball and continuous at
zero. The bound $|\dot x|\le K_2r^\ell$ gives uniqueness from zero
by Gronwall's inequality, and smoothness gives uniqueness elsewhere.
Continuation gives all forward times, with $\tau\to\infty$ since
bounded $\tau$ keeps $r$ positive and bounded away from zero.
This proves asymptotic stability. Every smaller positive exponent
admits the same command on a sufficiently small neighborhood.
\end{proof}

The commands in \eqref{eq:Wlaw} have derivative $O(r^{\alpha-1})$
off zero. They are locally H\"older of order $\min(\alpha,1)$.
Indeed for a pair separated by at least half the larger radius
use the size bound, and otherwise integrate the derivative along
the segment. For $\alpha<1$ any higher H\"older order at zero
would violate the lower gain bound. Differentiability at zero when
$\alpha=1$ is a separate issue, as shown in \sect{sec:coupling}.

\subsection{Finite certificates for strict comparisons}\label{sec:certificates}
The path search in \corol{cor:finite} uses only the approximation
by smooth closed paths with interior velocities. The dimension
restrictions for embedding a path play no role.

\begin{proof}[Proof of \corol{cor:finite}]
In the first search we enumerate rational polynomials $h$ and
test strict positivity on $S$ of
\[
   (p-\nabla h)^\top B+\lambda-c|G^\top(p-\nabla h)|.
\]
If $c<c_\lambda$, \eqref{eq:dualc} supplies a smooth witness
with positive margin, so approximation in $C^1$ suffices.
Such approximation follows by extending smoothly to an annulus
by radial projection and cutting off to compact support.
Convolution with shrinking Gaussians converges with first
derivatives on $S$. Each convolution is entire in the complexified
variables, by integration over compact support, so Taylor
truncation on a box followed by rational coefficient approximation
suffices.

In the second search we enumerate positive rational $T$ and rational
vector polynomials $P$ on $[0,1]$ with $P(0)=P(1)$, testing that
$P$ never vanishes and that
\[
      \gamma(Ts)=P(s)/|P(s)|
\]
has interior velocities and mean less than $-\lambda$.
If $c>c_\lambda$, the slowing and smoothing argument at the start
of the proof of \lem{lem:isotopy} gives such strict margins
for a smooth closed path. Changing its period slightly preserves
both margins. We approximate the derivative of the reparametrized
path uniformly by rational polynomials, subtract their integrals
over $[0,1]$ to give zero mean, and integrate from a rational
approximation to the starting point. Projection to $S$ preserves
the two strict tests for sufficiently close approximations.

Both searches can enumerate candidates together with increasing
levels of subdivision and arithmetic precision. For the sphere we
use interval bounds on boxes in $[-1,1]^n$, discarding those for
which the enclosure of $|p|^2$ misses $1$. For a path we use
subintervals of $[0,1]$. We enclose square roots by rational
bisection and verify any margins needed for inverses or roots
before evaluating on a box. In the path test we sum the upper
bounds on the integrand times
interval lengths in the unit parameter. All expressions are
continuous at a strict witness, with denominators and the path
radicand bounded away from zero. The interval widths tend
uniformly to zero there by the elementary arithmetic rules, so
a finite level succeeds. A successful test proves the claimed
inequality by \eqref{eq:dualc} or \eqref{eq:muC}.
\end{proof}

\section{Odd dimension and caps with jumps}\label{sec:odd}

A closed path can have negative mean even when no strict inward
velocity is available along any ray. In odd dimension a continuous
stabilizing field must have such a velocity on every small sphere.
We prove the obstruction, then follow an optimal direction which
can depend on the radius.

\subsection{An inward radial vector on each sphere}
The point case of the homotopy obstruction to asymptotic stability
is classical \cite[Theorem~1 and the discussion following it]{Kvalheim}.
We give the argument for the forward uniqueness convention used here.

\begin{lemma}\label{lem:inward}
For odd $n$, if a continuous vector field $g$ with unique forward
solutions has an asymptotically stable equilibrium at zero, then
on every sufficiently small sphere there are $p\in S$ and
$\xi>0$ with $g(rp)=-\xi p$.
\end{lemma}

\begin{proof}
We fix a sphere in the basin whose positive trajectories stay
in a compact neighborhood in the domain. The forward maps
$\varphi_t$ are continuous jointly with time. Indeed, on bounded
time intervals equicontinuity of the trajectories follows from
boundedness of the field, and any subsequential limit solves the
same initial value problem by the integral equation. Uniqueness
identifies the limit. The convergence to zero is uniform on the
sphere by continuity, a finite cover and Lyapunov stability.
For $t>0$ the vector $(\varphi_t(rp)-rp)/t$ never vanishes,
since a returning point could not converge to zero. As $t\downarrow0$
it tends to $g(rp)$ uniformly by continuity of $g$. For large $t$
we have $|\varphi_t(rp)|<r$ uniformly, so this vector has strictly
negative inner product with $p$. Straight-line interpolation then
joins it to $-p$ through nonzero vectors.

In the absence of the asserted vector, straight-line interpolation
joins $g(rp)$ to $p$ without a zero. Normalization would give a
homotopy of the identity to the antipodal map on $S$. For
completeness, the integral of the pullback of the volume form
$\omega_p(v_1,\ldots,v_{n-1})=\det[p,v_1,\ldots,v_{n-1}]$ is
invariant under a smooth homotopy by Stokes' theorem. For a
continuous homotopy extend it to a neighborhood by radial projection
and by keeping the end values constant in time. Convolution and
normalization give a smooth approximation whose ends are joined to
the prescribed smooth ends by normalized straight segments. The two
original integrals differ by the factor $(-1)^n=-1$, a contradiction.
\end{proof}

For any nondecreasing cap let $d_-(r)=\lim_{a\uparrow r}d(a)$.
Continuity of the closed-loop field guarantees its value at $rp$
can be realized by a command of size at most $d_-(r)$, by taking
a subsequence along the ray from inside. This observation will
also be used in \sect{sec:realization}.

\subsection{Following a moving direction or a moving closed curve}
A gain surplus can be smaller than any prescribed power of the
radius. An additive error in radial drift could then destroy the
strict inequality. We compensate for the motion of an angular
coordinate system by solving one scalar equation. The correction
to the drift will be multiplicative. We include radial graphs
for the periodic case in \sect{sec:critical}.

\begin{lemma}\label{lem:moving}
Under \eqref{eq:leading} take variables $R>0$, $z\in S$ related to
the state by
\begin{equation}\label{eq:coordinates}
    r=R\exp h(R,p),\qquad p=\Psi_R(z).
\end{equation}
Suppose $h,\Psi$ are smooth for $R>0$, the $\Psi_R$ are
diffeomorphisms, $h,d_ph$ are bounded, and
$R\partial_R h,R\partial_R\Psi_R\to0$ uniformly.
Let $W$ be a smooth tangent vector field on $S$ satisfying
\eqref{eq:excursion} for a fixed set $\Gamma$.
Take smooth positive $\sigma_R(z)$ bounded above and away from
zero, and a smooth $c(r)>0$ with $r^\alpha c(r)^{1/q}\le d(r)$.
Suppose
\[
 v_0=D\Psi_R(z)\,\sigma_R(z)W(z)
\]
lies, together with $p,c(r)$, in a compact subset of the interior
domain of \lem{lem:lift}. Define
\begin{equation}\label{eq:surplus}
    J_R(p,v)= L(r^{1/q},p,v,c(r))-d_ph(R,p)v .
\end{equation}
If for all small $R$ and all $z$
\begin{equation}\label{eq:movingcond}
  J_R(p,v_0)\le -\eta(R)+K\dist(z,\Gamma)^2
\end{equation}
with continuous $\eta(R)>0$, there is a stabilizing continuous
static command, smooth off zero. It gives $z'=\sigma_R(z) W(z)$
and for constants $a_1,a_2>0$
\begin{equation}\label{eq:movingres}
     (\log R)'\le-a_1\eta(R)+a_2\dist(z,\Gamma)^2.
\end{equation}
\end{lemma}

\begin{proof}
At fixed $p$, $r$ increases with $R$ since
$1+R\partial_R h\to1$. Thus \eqref{eq:coordinates} gives smooth
coordinates near the puncture with $r$ comparable to $R$.
Indeed we recover $R$ at fixed $p$ and then set $z=\Psi_R^{-1}(p)$.
To realize $z'=\sigma_R(z)W(z)$ we need
$p'=v_0+R(\partial_R\Psi_R)(z)(\log R)'$. We therefore solve for
$\xi=(\log R)'$ in
\begin{equation}\label{eq:implicit}
 (1+R\partial_Rh)\xi=J_R(p,v_0+R(\partial_R\Psi_R)(z)\xi).
\end{equation}
Write $E_R=R(\partial_R\Psi_R)(z)$ and $v=v_0+E_R\xi$.
First enlarge the compact set in the hypothesis slightly within
the interior domain. By \lem{lem:lift} there is a common bound
$M$ on $|J_R|$ and $\|D_vJ_R\|$ there. Fix $|\xi|\le 2M+1$.
Since $E_R=o(1)$ uniformly, we can now take $R$ small enough
that all the shifted velocities remain in the enlarged set.
Both $v_0$ and $E_R$ are tangent at $p$. The right side of
\eqref{eq:implicit} divided by $1+R\partial_Rh$ maps this
interval into itself and has Lipschitz constant $o(1)$.
Since $W$ is smooth and tangent, the two
sides are smooth in $(R,z,\xi)$ for $R>0$. The derivative in
$\xi$ of the left side minus the right side is
\[
    1+R\partial_R h-D_vJ_R(p,v)[E_R]=1+o(1)
\]
uniformly. Thus the unique root in the interval is smooth in the
state by the implicit function theorem. The mean value theorem
between zero and this root gives $\xi=J_R(p,v_0)/(1+o(1))$.
The denominator lies between $1/2$ and $2$ for small $R$.
Thus \eqref{eq:movingcond} implies \eqref{eq:movingres} however
small $\eta(R)$ may be.

At this root we take $u=r^\alpha Y(r^{1/q},p,v,c(r))$ and set
$u(0)=0$. Then $p'=v$ and \eqref{eq:coordinates} gives
\[
 (1+R\partial_R h)(\log R)'=J_R(p,v)=(1+R\partial_R h)\xi .
\]
Thus $D\Psi_R(z)z'=v-E_R\xi=v_0$, so $z'=\sigma_R(z)W(z)$
exactly. The command has the asserted cap and regularity. The
uniqueness argument for \eqref{eq:Wlaw} applies.

The increasing time $\int_0^\tau\sigma_R(z)\dd\xi$ along the
trajectory has speed bounded below. Thus \eqref{eq:excursion}
bounds the integral of the last term in \eqref{eq:movingres}
uniformly. When we subtract this accumulated term from $\log R$,
the difference is decreasing, so $R\le K'R(0)$ and small starts
remain in the coordinate neighborhood for all forward time.
Again $\tau\to\infty$. A finite limit for the decreasing function
would keep $R$ in a compact positive interval, on which $\eta$
has a strictly positive minimum. This contradicts
\eqref{eq:movingres}. Hence $R\to0$.
\end{proof}

\subsection{The least command that cancels the velocity}
At $s=0$ let $\phi_q(y_0)=-G^{-1}B$. This is nonzero by
\eqref{eq:authority}. Inverting $F(s,p,y)=0$ near this solution
defines an analytic $y_0(s,p)$ for all small $s$, uniformly on
$S$. This branch has least norm among canceling commands.
Indeed, any competing normalized command of no larger norm
would remain bounded. Along a sequence $s\downarrow0$ a
subsequence would converge to the unique leading solution
at a limiting direction, contradicting local uniqueness.
We define
\begin{equation}\label{eq:d0}
       D(s)=\min_{p\in S}|y_0(s,p)|^q,\qquad D(0)=b_0 .
\end{equation}
We use a convergent Puiseux germ to mean a function of a positive
variable which is analytic at zero in some positive integer root
of that variable. By \lem{lem:selection} in Appendix~\ref{sec:choice},
$D$ and a minimizing direction $p_*(s)$ are convergent Puiseux
germs. In particular $s\,dp_*/ds\to0$, even if there are many
minimizers at zero.

\begin{theorem}\label{thm:odd}
In odd dimension under \eqref{eq:leading} and \eqref{eq:authority},
a nondecreasing vanishing cap works if and only if
\begin{equation}\label{eq:odd}
    d_-(r)>r^\alpha D(r^{1/q})^{1/q}
           \qquad\text{for all sufficiently small }r>0 .
\end{equation}
A successful cap permits a continuous static command smooth off
zero. At $C=b_0^{1/q}$ in \eqref{eq:ccap}, attainment is
equivalent to strict negativity of $D(s)-b_0$ for small positive
$s$, including the requirement that this germ be nonzero.
\end{theorem}

\begin{proof}
The index obstruction gives necessity at each radius. For
sufficiency we follow the minimizing direction as the radius
changes.

\step{Necessity.}
For $c$ near $b_0$ the velocity $v=0$ has a uniform interior
margin. We claim
\begin{equation}\label{eq:minStationary}
 L(s,p,0,D(s))\ge0\quad(p\in S),\qquad
 L(s,p_*(s),0,D(s))=0 .
\end{equation}
At $s=0$, $L_{b_0}(p,0)\ge0$ with equality precisely at the
minimizers in \eqref{eq:d0}. In a neighborhood of this compact
set $|y_0(s,p)|^q$ is close to $b_0$. At that gain the balancing
command gives the lower root by \lem{lem:lift} and continuity
from the leading root. Since $\partial_c L<0$, decreasing the gain
to $D(s)$ gives the inequality, with equality at $p_*(s)$.
Outside this neighborhood strict positivity at $s=0$ persists
by uniform convergence. If \eqref{eq:odd} fails at a sufficiently
small radius, each closed-loop velocity there has a representative
with $|y|^q\le (d_-(r)/r^\alpha)^q\le D(s)$. Now
\eqref{eq:minStationary} excludes the strict inward vector
of \lem{lem:inward}.

\step{Sufficiency.}
Assume \eqref{eq:odd}. There is a smooth $\epsilon(r)>0$
tending to zero such that
\begin{equation}\label{eq:minor}
    c(r)=D(r^{1/q})+\epsilon(r) \le (d_-(r)/r^\alpha)^q .
\end{equation}
Indeed, $(d_-(r)/r^\alpha)^q-D(r^{1/q})$ is positive and lower
semicontinuous. In the variable $-\log r$ we use a smooth
partition of unity subordinate to overlapping intervals of length two with
integer centers. On each closed interval we choose a positive constant
less than the minimum of the gap and of $r$ there. We combine
these constants with the partition. This also gives
$r\epsilon'(r)\to0$ using translates of fixed cutoffs.

We take $R=r$, $h=0$, $\sigma_R=1$ in \lem{lem:moving} and
choose a family of rotations $\Psi_R$ carrying $p_*(0)$ to
$p_*(s)$, smooth in the same root of $s$ near zero. One may
orthonormalize a frame starting with $p_*(s)$ near its limit.
Then $R\partial_R\Psi_R\to0$. For $W$ take the smooth tangent
field of \lem{lem:excursion} with pole $p_*(0)$. A small constant
speed factor preserves \eqref{eq:excursion} and gives a common
interior margin at gains near $b_0$.
By \eqref{eq:minStationary} the spatial derivative of
$L(s,p,0,D(s))$ vanishes at $p_*(s)$. Its second derivatives are
uniformly bounded. Since $v_0=O(|p-p_*(s)|^2)$, \lem{lem:lift}
and Taylor's formula give
\[
   L(s,p,v_0,c(r))\le K|p-p_*(s)|^2-\delta\epsilon(r)
\]
for some $\delta>0$. This is \eqref{eq:movingcond}, proving
sufficiency. At $C=b_0^{1/q}$ the cap is continuous and
\eqref{eq:odd} reduces to $D(s)<b_0$ for all small $s>0$.
\end{proof}

For the exact leading plant $D$ is constant. This proves the
remaining claims in \thm{thm:steer}(2). In particular a choice of
the value of $d$ at a jump cannot overcome an insufficient limit
from below. The obstruction is for all continuous closed-loop
fields with the specified solutions, including fields obtained
from a discontinuous command.

\section{An analytic test at the critical gain}\label{sec:critical}

At $c=c_0$ the lower bound in \eqref{eq:dualbound} permits
convergence driven entirely by the remainder. Even a remainder
that vanishes on a minimizing path can favor a small displacement
of that path. Under the hypotheses of \thm{thm:contact}, we
construct radial graphs of the form \eqref{eq:coordinates} for
which the weighted crossing speed $(1+R\partial_R h)(\log R)'$
satisfies \eqref{eq:barrier} for every admissible command.
If the lower bound is negative for all small $R$, we use
\lem{lem:moving} to follow one displaced minimizing component.

\subsection{A certificate at the leading order}
Assume \eqref{eq:leading} and \eqref{eq:authority}.
A smooth function $H$ on $S$ and a candidate $c_*>c_{\rm turn}$
give the following pointwise data. Put $N_H=p-\nabla H$, and set
\begin{align}
   A_H(p)&=N_H^\top B-c_*|G^\top N_H|,\label{eq:slack}\\
   v_H(p)&=P_p\left(B-
               c_*\,\frac{GG^\top N_H}{|G^\top N_H|}\right).
                        \label{eq:char}
\end{align}
Here $A_H$ is the minimum of $b-dH(V)$ at $s=0$ and $v_H$
is the angular velocity at its unique minimizer. It is interior
to $D_{c_*}$ since the derivative in $b$ of
$|G^{-1}(v+bp-B)|^2$ there is $-2c_*/|G^\top N_H|<0$.

\begin{definition}\label{def:contact}
We say that $H$ \emph{calibrates} the critical gain with
\emph{nondegenerate contact} if the following tests hold.
\begin{enumerate}
\item $A_H\ge0$. Its zero set is a nonempty finite disjoint union
of points and smooth embedded circles $\Gamma_i$. The function
$H$ is analytic near the zero set.
\item At each point of the zero set the Hessian of $A_H$
is positive definite on the normal space of its component in $S$.
\item $v_H$ vanishes on point components and is tangent and
nowhere zero on the circles.
\end{enumerate}
\end{definition}

These are tests on the leading data alone. Indeed, along the
resulting constant or periodic path
$L_{c_*}(p,v_H)=dH(v_H)$. Integration and \eqref{eq:dualc} give
$\mu(c_*)=0$, hence $c_*=c_0$. Locally the residual
\begin{equation}\label{eq:quadratic}
     L_{c_0}(p,v)-dH(v)
\end{equation}
has a positive definite Hessian in the variables transverse to
the graph of $v_H$ on each component. To see this, first use
coordinates $(p,v-v_H(p))$. The minimum in the second variable
is $A_H$ and the velocity Hessian is positive definite by
\eqref{eq:L}. The mixed derivatives at the minimum are zero
in these coordinates. This proves the assertion.

Besides a pure power, we allow a cap with a convergent Puiseux
correction. Write
\begin{equation}\label{eq:criticalcap}
   d(r)=r^\alpha c(r)^{1/q},\qquad
   c(r)=\widehat c(r^{1/N}),\qquad \widehat c(0)=c_0 ,
\end{equation}
where $\widehat c$ is real analytic and $N$ is a multiple of $q$.
The cap is increasing for small positive $r$. In the interior
velocity domain abbreviate
\[
       \mathcal L(r,p,v)=L(r^{1/q},p,v,c(r)).
\]
It extends analytically in $r^{1/N}$ at zero.

\begin{theorem}\label{thm:contact}
Let $n$ be even, $n\ge6$, or let $n=4$ and every circle in
Definition~\ref{def:contact} be unknotted. Under that definition
and \eqref{eq:criticalcap}, equations \eqref{eq:pointShoot}
and \eqref{eq:shoot} below determine finitely many real analytic
germs $\delta_i(t)$ with $\delta_i(0)=0$. Write
$\delta(t)=\min_i\delta_i(t)$ for $t>0$ small.
The cap works exactly when $\delta(t)<0$ for all small $t>0$.
An identically zero minimum precludes attraction.

If $\delta(t)=-D t^j+O(t^{j+1})$ with $D>0$, put
$\beta=\ell-1+j/N$. For some constants $k_1,k_2>0$,
every admissible trajectory staying in a sufficiently small ball
satisfies the lower bound below, and a single continuous static
command smooth off zero gives the upper bound from all small starts.
In physical time $T$ and for $r_0=r(0)>0$, the bounds are
\begin{equation}\label{eq:sharpPolynomial}
     k_1(r_0^{-\beta}+T)^{-1/\beta}
          \le r(T)\le k_2(r_0^{-\beta}+T)^{-1/\beta}.
\end{equation}
\end{theorem}

We prove this result by constructing the graphs first, then
estimating the speed at which trajectories cross them. The
variable $t$ in the analytic germs is $R^{1/N}$, where $R$
indexes the graphs. We use $T$ for physical time throughout the
proof.

\subsection{The graphs near point components}
We use \eqref{eq:coordinates} with $h(R,p)\to H(p)$ in $C^2(S)$.
We seek a small deformation of each component on which
\begin{equation}\label{eq:graphJ}
 J_R(p,v)=\mathcal L(R e^{h(R,p)},p,v)-d_ph(R,p)v
\end{equation}
has constant value $\delta_i(t)$ and vanishing first derivatives
in position and velocity. At a point with $v=0$ the velocity
equation gives $d_ph=\mathcal L_v$. The position equation at
fixed $R$ is $\mathcal L_p+r\mathcal L_r d_ph=0$, since the
graph has $d_p r=r\,d_ph$. We fix the value of $h$ at the
displaced point to be $H(p_i)$, where $p_i$ is the original
point. Thus in local analytic coordinates we hold
$\bar r=R e^{H(p_i)}$ fixed and solve
\begin{equation}\label{eq:pointShoot}
 \begin{split}
  0&=\mathcal L_p+\bar r\,\mathcal L_r\mathcal L_v
         \quad\text{at }(\bar r,p_i(t),0),\\
  \delta_i(t)&=\mathcal L(\bar r,p_i(t),0),\qquad p_i(0)=p_i.
 \end{split}
\end{equation}
Subscripts denote partial derivatives, with $r\mathcal L_r$
extended to zero using $r^{1/N}$. The equation is analytic in
$t,p$, and at zero its derivative in $p$ is the positive definite
Hessian of $L_{c_0}(p,0)$ by \eqref{eq:quadratic}. Thus $p_i(t)$
exists and is analytic by the implicit function theorem.
We prescribe
\[
 h(R,p_i(t))=H(p_i),\qquad
 d_ph(R,p_i(t))=\mathcal L_v(\bar r,p_i(t),0).
\]
These data agree with those of $H$ at $t=0$. We add to $H$
the affine correction with the required value and derivative,
multiplying the correction by a cutoff equal to one on a fixed
smaller chart. Then \eqref{eq:pointShoot} gives the desired
value and derivatives of \eqref{eq:graphJ} at $(p_i(t),0)$.

\subsection{The graphs near periodic components}
For a circle we must also match the position and the differential
after one turn. Let $\gamma(\theta)$ follow $v_H$ on $\Gamma_i$
with least period $P$. It is analytic by the differential equation.
We use analytic tube coordinates $(\theta,y)$ with $\theta\bmod P$
and $\gamma$ given by $y=0$. Here $y$ denotes transverse position,
independent of the command variable in \eqref{eq:leading}.

To obtain a periodic frame, we transport an orthonormal normal
frame along $\gamma$ with zero normal component of its derivative.
This is a linear analytic equation, since orthogonality determines
the components of the derivative along $\gamma$ and its unit
tangent. After one period the frame differs by a matrix in
$SO(n-2)$ by preservation of orientation. We write that matrix
as $\exp(PM)$ with $M$ skew by splitting it into rotations and
pairing negative unit eigenvalues. Multiplication of the frame
on the right by $\exp(-\theta M)$ gives a periodic frame.
Adding the framed normal vector to $\gamma$ and normalizing
gives a tube for small $|y|$ by local invertibility and compact
embeddedness.

Write a nearby velocity as $(a_1,a_1 w)$ in these coordinates,
so $\theta'=a_1>0$ and $dy/d\theta=w$. In this calculation
$u=r e^{-H(p)}$ denotes a scalar radius coordinate. We set
\begin{equation}\label{eq:Ftilde}
 \mathcal F(u,\theta,y,a_1,w)=
  \mathcal L(u e^{H(p)},p,(a_1,a_1w))
                  -dH_p(a_1,a_1w) ,\qquad p=p(\theta,y).
\end{equation}
At $u=0$ the value and the $(y,a_1,w)$ derivatives vanish at
$(0,1,0)$ and the Hessian in those variables is positive definite
by \eqref{eq:quadratic}.

We seek a periodic graph $y=Y(\theta)$. Write a dot for
$d/d\theta$ and take the local correction
\[
   g=h-H=k(\theta)+Z(\theta)^\top(y-Y(\theta))
\]
with periodic scalar $k$ and vector $Z$. At fixed $R$, a
displacement in $y$ changes the direction $p$ and also the
physical radius $r=R e^{H(p)+g}$. Figure~\ref{fig:contact}
shows one transverse coordinate in the tube. At $\theta=\theta_*$
write $Y_*=Y(\theta_*)=\zeta_* e$ for a unit vector $e$ in
the transverse coordinates and put $k_*=k(\theta_*)$. Along
$y=\zeta e$ the two heights in the right panel differ by
\[
 h(R,p)-H(p)=k_*+(\zeta-\zeta_*)Z(\theta_*)^\top e .
\]
The gap has no prescribed sign.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
  \begin{scope}
    \node at (2.78,3.10) {Direction in the tube};
    \draw[black!40,dotted] (0,-.44)--(0,2.52) (5.55,-.44)--(5.55,2.52);
    \draw[->] (0,-.44)--(5.94,-.44) node[right] {$\theta$};
    \node[below] at (0,-.44) {$0$};
    \node[below] at (5.55,-.44) {$P$};
    \draw[black!60,densely dotted] (3.40,-.44)--(3.40,2.52);
    \node[below] at (3.40,-.44) {$\theta_*$};
    \draw[black!75,dashed,thick] (0,.48)--(5.55,.48);
    \node[below] at (1.38,.46) {$\Gamma_i\colon y=0$};
    \draw[deepteal,very thick] (0,1.20)
       .. controls (.78,.70) and (1.64,.97) .. (2.35,1.44)
       .. controls (2.75,1.70) and (3.00,1.98) .. (3.40,1.98)
       .. controls (4.26,1.98) and (4.77,1.70) .. (5.55,1.20);
    \node[deepteal] at (1.30,1.82) {$y=Y(\theta)$};
    \draw[burnt,thick,->] (3.40,.59)--(3.40,1.86);
    \node[burnt,right] at (3.45,1.15) {$Y_*$};
    \draw[thick,fill=white] (3.40,.48) circle[radius=2.3pt];
    \fill[deepteal] (3.40,1.98) circle[radius=2.5pt];
  \end{scope}
  \begin{scope}[shift={(7.85,0)}]
    \node at (2.52,3.10) {Radial graph at $\theta=\theta_*$};
    \draw[->] (-.65,-.44)--(5.22,-.44) node[right] {$\zeta$};
    \draw[->] (0,-.44)--(0,2.54);
    \node[left] at (0,2.28) {$\log(r/R)$};
    \node[below] at (0,-.44) {$0$};
    \draw[black!60,densely dotted] (2.54,-.44)--(2.54,2.54);
    \node[below] at (2.54,-.44) {$\zeta_*$};
    \draw[black!75,dashed,thick,domain=-.55:4.85,samples=51]
        plot (\x,{.52+.14*\x+.075*\x*(3.8-\x)});
    \draw[deepteal,very thick,domain=-.55:4.85,samples=51]
        plot (\x,{.52+.14*\x+.075*\x*(3.8-\x)+.84+.13*(\x-2.54)});
    \draw[thick,fill=white] (0,.52) circle[radius=2.3pt];
    \fill[deepteal] (2.54,{.52+.14*2.54+.075*2.54*(3.8-2.54)+.84})
        circle[radius=2.5pt];
    \draw[burnt,thick,<->] (2.54,1.13)--(2.54,1.86);
    \node[burnt,right] at (2.56,1.52) {$k_*$};
    \node[deepteal,above] at (4.28,2.03) {$h(R,p)$};
    \node[below] at (4.12,.79) {$H(p)$};
  \end{scope}
\end{tikzpicture}
\caption{Displacement of a periodic contact at fixed $R$
(schematic), from the open to the filled dots.}
\label{fig:contact}
\end{figure}

In particular, $u=R e^g$ satisfies $d_y u=uZ^\top$ at fixed
$R,\theta$. In these coordinates \eqref{eq:graphJ} becomes
\[
 \mathcal F(u,\theta,y,a_1,w)
     -a_1\big(\dot k+\dot Z^\top(y-Y)+Z^\top(w-\dot Y)\big).
\]
At $y=Y$, $w=\dot Y$ its value is $\mathcal F-a_1\dot k$.
Before restricting to the graph we differentiate independently
in $a_1,w,y$ at fixed $R,\theta$. Evaluated on the graph the
derivatives are, respectively,
\[
 \mathcal F_{a_1}-\dot k,\qquad
 \mathcal F_w-a_1 Z,\qquad
 \mathcal F_y+u\mathcal F_u Z-a_1\dot Z .
\]
If these derivatives vanish and the value is constant along
the graph, the chain rule gives vanishing of the remaining
partial derivative in $\theta$. We impose $k(0)=0$ to fix
the radius label $R=r e^{-H(p)}$ at the point $(0,Y(0))$
where the graph meets the section $\theta=0$.
The constant value $\delta_i$ is free to enforce $k(P)=0$.
Thus we seek a solution of
\begin{equation}\label{eq:shoot}
 \begin{aligned}
   u&=R e^k,\qquad y=Y,\qquad
       \mathcal F-a_1\dot k=\delta_i ,
       &\mathcal F_{a_1}&=\dot k,\\
   \dot Y&=w,\qquad \mathcal F_w=a_1 Z,
       & a_1\dot Z&=\mathcal F_y+u\mathcal F_u Z,\\
   (Y,Z)(P)&=(Y,Z)(0),
       &k(P)&=k(0)=0 .
 \end{aligned}
\end{equation}
The term $u\mathcal F_u Z$ comes from varying the radius with
transverse position. This dependence on the accumulated action
also occurs in the Herglotz variational equation
\cite[Theorem~4]{Herglotz}.

\begin{lemma}\label{lem:shoot}
Equations \eqref{eq:shoot} have a locally unique solution analytic
in $t=R^{1/N}$ near the solution
$Y=Z=k=w=0$, $a_1=1$, $\delta_i=0$ at $t=0$.
\end{lemma}

\begin{proof}
We solve the value equation and the equations for
$\mathcal F_{a_1}$ and $\mathcal F_w$ for $(\dot k,a_1,w)$.
At the reference solution the value equation has derivative $-1$
in $\dot k$ and zero in $(a_1,w)$. The remaining velocity
block is the positive definite $(a_1,w)$ Hessian. Since
$u^{1/N}=t e^{k/N}$ and $u\mathcal F_u$ extends analytically in
$u^{1/N}$, the result is an analytic ordinary differential
equation for $(k,Y,Z)$ with parameters $t,\delta_i$. Over one
period it depends analytically on these and on the initial data.
One way to see this is to complexify the equation locally and use
successive integrations on short intervals with a common Lipschitz
bound. The uniformly convergent iterations are holomorphic in
the data, and finitely many intervals cover the reference solution.

With $k(0)=0$ fixed, the map whose zero we need is
\[
 (Y(0),Z(0),\delta_i)\longmapsto
 (Y(P)-Y(0),Z(P)-Z(0),k(P)).
\]
Both spaces have dimension $2(n-2)+1$. For a variation in the
kernel of its derivative at $t=0$, denote the variations of
$k,Y,Z,a_1,w,\delta_i$ by $\kappa,\eta,\zeta,A,W,D$.
The value equation gives $-\dot\kappa=D$. Since
$\kappa(0)=\kappa(P)=0$, both $\kappa$ and $D$ vanish. With
$Q(\theta)=D^2_{(y,a_1,w)}\mathcal F$ at the reference solution
the other equations give
\[
       \dot\eta=W,\qquad
       Q(\theta)
       \begin{pmatrix}\eta\\ A\\ W\end{pmatrix}
         =\begin{pmatrix}\dot\zeta\\0\\\zeta\end{pmatrix}.
\]
Pairing with $(\eta,A,W)$ gives
$\eta^\top\dot\zeta+\dot\eta^\top\zeta
=d(\eta^\top\zeta)/d\theta$. Its integral vanishes by periodicity.
Positivity gives $\eta=A=W=0$ and then $\zeta=0$.
The derivative is square and invertible. The analytic implicit
function theorem now proves the lemma, including periodicity
by uniqueness for the differential equation.
\end{proof}

With the solution of \lem{lem:shoot}, define the graph function
in the smaller tube by
\begin{equation}\label{eq:jetExtend}
       h(R,p)=H(p)+k(\theta)+Z(\theta)^\top(y-Y(\theta)).
\end{equation}
We extend the corrections by cutoffs supported in disjoint
larger tubes. Together with the point corrections this gives
$h\to H$ in $C^2$ and $R\partial_R h=O(t)$. On each displaced
graph, \eqref{eq:graphJ} has value $\delta_i$ and vanishing
first derivatives in position and velocity.

\subsection{Barriers, feedback and physical decay}
We now compare these local minima with all admissible velocities,
including velocities on the boundary of the leading projected
ellipsoid.

\begin{proof}[Proof of \thm{thm:contact}]
We first bound the crossing speed for all commands. We then
construct a command at a component of least speed and compare
the two estimates in physical time.

\step{Step 1. The lower estimate holds for all commands.}
Near the displaced graphs the Hessians in
\eqref{eq:quadratic} remain uniformly positive in the transverse
variables. Taylor's formula bounds
$J_R-\delta_i$ above and below by positive multiples of squared
distance to the graph in position and velocity. For a circle one
can use $|y-Y|^2+|a_1-a_1(\theta)|^2+|w-\dot Y|^2$ here,
where $a_1(\theta)$ denotes the chosen speed. All velocities in
these neighborhoods are in the interior domain of \lem{lem:lift}.
Consequently every command producing such a velocity satisfies
$b-d_ph(V)\ge J_R(p,V)\ge\delta_i(t)$.
For the actual velocities elsewhere,
$b-d_ph(V)$ has a uniform positive lower bound outside fixed
neighborhoods of the graphs. Otherwise compactness of the scaled
commands as $R\to0$ would give a leading zero away from the
specified components and their minimizing velocities, contradicting
\eqref{eq:slack}--\eqref{eq:char}. Consequently along every
admissible trajectory
\begin{equation}\label{eq:barrier}
  (1+R\partial_R h)(\log R)'=b-d_ph(V)\ge\delta(R^{1/N}).
\end{equation}
Each difference of two analytic germs vanishes identically or
has a fixed strict sign for small $t>0$. Thus a single index
realizes the minimum throughout a sufficiently small interval.
If $\delta\ge0$ there, $R$ cannot decrease near zero by
\eqref{eq:barrier}. This excludes convergence.

\step{Step 2. Tracking a minimizing component.}
Suppose $\delta(t)<0$ for all small $t>0$ and choose a component
giving this minimum. At $c=c_0$ take the smooth tangent field
$W$ of \lem{lem:excursion} for the original point or parametrized
curve $\Gamma_i$.
For a point use rotations carrying it to $p_i(t)$.
For a circle use a diffeomorphism $\Psi_R$ given in the tube by
$(\theta,y)\mapsto(\theta,y+\chi(y)Y(\theta))$ with a smooth
cutoff $\chi$ equal to one near zero, and the identity outside.
It is a diffeomorphism for small $t$ by the small $C^1$ norm
of the correction in each transverse disk. Choose $\sigma_R$
equal to $a_1(\theta)$ on the original circle, extended by a
cutoff toward one, or take $\sigma_R=1$ at a point target.
Then $\Psi_R\to I$ and $\sigma_R\to1$ in $C^1$, and
$R\partial_R\Psi_R\to0$. On the displaced component the prescribed $v_0$ of
\lem{lem:moving} is the minimizing velocity, namely zero for a
point or $(a_1,a_1\dot Y)$ in the tube coordinates for a circle.
It retains a uniform interior margin on all
of $S$ and its first spatial derivatives are uniformly bounded.
The quadratic upper estimate of Step 1 yields
\[
   J_R(\Psi_R(z),v_0)
       \le \delta(t)+K\dist(z,\Gamma_i)^2
\]
near the original component, and boundedness gives the same
inequality globally with a larger $K$. Apply \lem{lem:moving}
with $\eta(R)=-\delta(R^{1/N})$. This proves sufficiency, even
when the first nonzero correction occurs at arbitrarily high order.

\step{Step 3. Matching rates.}
In the negative case $\delta(0)=0$ and analyticity give a first
nonzero term $-D t^j$ with $D>0$ and integer $j\ge1$. By
\eqref{eq:barrier}, $(\log R)'\ge-K R^{j/N}$. Since
$\dd\tau/\dd T=r^{\ell-1}$ and $r$ is comparable to $R$, we have
\[
 \frac{d}{dT}\log R\ge-K'R^\beta,\qquad
 R(T)^{-\beta}\le R(0)^{-\beta}+\beta K'T .
\]
This gives the lower bound in \eqref{eq:sharpPolynomial}.
For the constructed command let $I(\tau)$ be the integral from
zero of the last term in \eqref{eq:movingres}. It is nonnegative
and bounded uniformly in the start. Put $U=R e^{-I}$.
Then $U$ is comparable to $R$ and
\[
  \frac{d}{dT}\log U
       \le -k r^{\ell-1}R^{j/N}\le -k' U^\beta .
\]
Integration of $d(U^{-\beta})/dT\ge\beta k'$ proves the upper
bound.
\end{proof}

The germs depend on the coordinates and on the calibration.
Their test for attainment is intrinsic, since we proved both
directions. So is the exponent in \eqref{eq:sharpPolynomial}.
If two choices gave different exponents, the faster upper bound
would contradict the slower universal lower bound as $T\to\infty$
from a fixed small start. The analytic sign test supplies no
uniform truncation order for detecting an identically zero germ.

The constructed command is locally H\"older of order
$\min(1,\alpha)$, and $C^1$ also at zero for $\alpha>1$.
Indeed $h,\Psi_R,\sigma_R$ are smooth in $R^{1/N}$ and angle
up to zero. Inverting $r^{1/N}=R^{1/N}e^{h/N}$ has a nonzero
derivative in $R^{1/N}$ there. Equation \eqref{eq:implicit} has
derivative one in its unknown at zero after moving the right
side to the left, so $u/r^\alpha$ is smooth in $r^{1/N}$ and
$p$. Consequently $\|Du\|=O(r^{\alpha-1})$ off zero, and the
two-point argument following \eqref{eq:Wlaw} applies.

\subsection{Persistence under changes to leading coefficients}
The hypotheses on the leading terms hold on open families. In
particular a calibration constructed for a single polynomial
provides a way to find the threshold of nearby polynomials for
which the original calibrated curve need no longer be optimal.

\begin{prop}\label{prop:open}
Let $B,G$ in \eqref{eq:leading} vary analytically in parameters
$e$ near zero. At $e=0$ assume the steering margin
\eqref{eq:authority}, a calibration as in Definition~\ref{def:contact}
and the dimension and knot conditions of \thm{thm:contact}.
For all sufficiently small $e$ the margin persists and there is
such a calibration at the new critical gain $c_0(e)$, with the
same knot condition and possibly fewer contact components.
The function $c_0(e)$ is the minimum of finitely many analytic
functions, one per original component.
\end{prop}

\begin{proof}
We use only the leading plant and treat $(e,c)$ near $(0,c_0)$ as
parameters in place of $t$ in the point and periodic equations,
using $\mathcal L=L_{c,e}$ independent of radius. Keep the
original $H$ in \eqref{eq:Ftilde}. The same invertible derivatives
give graphs, corrections to $H$, and critical values
$\Delta_i(e,c)$ analytic in the parameters. The bounds over all
commands in Step 1 of the proof of \thm{thm:contact} persist.
For a point, the derivative of $\Delta_i$ in $c$ at the reference
parameters is $\partial_c L_{c,0}(p_i,0)<0$ by stationarity.
For a circle, differentiate the first line of \eqref{eq:shoot}.
All spatial and velocity derivatives of $\mathcal F$ vanish at
the reference solution. The term from the periodic derivative
$\dot k$ integrates to zero, so
\[
    \partial_c\Delta_i(0,c_0)
       =\frac1P\int_0^P
            \left.\partial_c L_{c,0}(\gamma,\dot\gamma)
                                          \right|_{c=c_0}\dd\theta<0 .
\]
The implicit function theorem gives an analytic root
$c_i(e)$ of $\Delta_i(e,c_i(e))=0$ for each component. Since
each $\Delta_i$ decreases strictly in $c$ near its root, at
$c=\min_i c_i(e)$ all the corrected values are nonnegative
and at least one vanishes. The corrected function $H$ gives a
lower certificate at that
gain and a path of zero mean gives equality. Thus $c=c_0(e)$.
The positive quadratic bounds give a positive normal Hessian
after minimization over velocities, since squared distance in
position is bounded by squared distance in position and velocity.
The optimizing velocity is the one on the displaced graph. Its
speed, the knot condition and the steering margin persist by
the diffeomorphisms of Step 2 and continuity. This proves the claim.
\end{proof}

To apply \thm{thm:contact} at parameter $e$, one must use
$\widehat c(0)=c_0(e)$ in \eqref{eq:criticalcap}. The sign of
the resulting higher order correction still has to be determined.

\section{Coupled polynomial plants and sharp boundaries}\label{sec:coupling}

In the polynomial family \eqref{eq:plantPoly} an optimal
angular orbit spans the entire state space. Its mean cost at the critical
gain lies strictly between the least instantaneous radial cost
and the least cost at a stationary direction. Higher order terms
can affect attainability even when they
vanish on this orbit.
In \corol{cor:six} the two perturbations with $d_2=1/50$ and
$d_2=1/40$ both point outward on the orbit. We decide which
plant admits stabilization at $12r$ by estimating the cost of a
transverse displacement.

\subsection{A full-dimensional critical orbit}
We prescribe the orbit by its Fourier modes and construct a
polynomial that vanishes to second order along it. Take $n=2m$
with $m\ge3$, identify $\R^n=\C^m$, and write
$\omega_j=2j-1$. Set
\begin{equation}\label{eq:harmonics}
 \begin{split}
   \gamma(\theta)&=m^{-1/2}(e^{i\omega_j\theta})_{j=1}^m,\qquad
   Xp=(i\omega_jp_j)_{j=1}^m,\qquad z=\sqrt m\,p_1,\\
   \psi(p)&=|z|^2-1,\qquad
   U(p)=\psi(p)^2+\sum_{j=2}^m|\sqrt m\,p_j-z^{\omega_j}|^2 .
 \end{split}
\end{equation}
The first coordinate gives embeddedness. Independence of the
sines and cosines of the distinct frequencies gives full real
linear span. The zero set of $U$ is exactly the image $\Gamma$
of $\gamma$. The linearized equations for the residuals inside the squares
require $dz$ tangent to the unit circle and determine every other
coordinate variation from $dz$. Thus the Hessian of $U$ is
positive definite in the normal directions within $S$.

Choose orthonormal $a_1,a_2\in\R^m$ orthogonal to the all-ones
vector and an integer $L>2m$. For a small $\epsilon>0$ let
\begin{equation}\label{eq:Hpoly}
 H(p)=\frac{\epsilon\sqrt m}{2}
 \sum_{j=1}^m \big((a_1)_j\Re z^{2L}+(a_2)_j\Im z^{2L}\big)
                         (|p_j|^2-1/m).
\end{equation}
This even polynomial vanishes on $\Gamma$. There
\begin{equation}\label{eq:gradpoly}
  (\nabla H)_j=\epsilon e^{i\omega_j\theta}
       \big((a_1)_j\cos(2L\theta)+(a_2)_j\sin(2L\theta)\big).
\end{equation}
Indeed derivatives of the trigonometric factors in
\eqref{eq:Hpoly} have zero multipliers on $\Gamma$, and the
ambient gradient there is orthogonal to $p$. Its norm is
$\epsilon$ and it is orthogonal to $Xp$.

Put $c_*=4m$, $d_*=\sqrt{1+\epsilon^2}$ and take $G=I$. Define
\begin{equation}\label{eq:coupledB}
 \begin{split}
  \Omega&=Xp-(c_*/d_*)\nabla H,\\
  A&= U+dH(\Omega)+
        c_*\left(d_*+\frac{|\nabla H|^2-\epsilon^2}{2d_*}\right),
                   \qquad B=A p+\Omega .
 \end{split}
\end{equation}
At $\epsilon=0$ one has $\min A=c_*$ and
$\max|\Omega|=2m-1$, hence \eqref{eq:authority} holds for
sufficiently small $\epsilon>0$. Concavity of the square root
gives the certificate
\begin{equation}\label{eq:exSlack}
 A_H=A-dH(\Omega)-c_*\sqrt{1+|\nabla H|^2}
     = U+\frac{c_*}{2d_*}
                 \big(\sqrt{1+|\nabla H|^2}-d_*\big)^2 .
\end{equation}
On $\Gamma$, \eqref{eq:char} gives $v_H=Xp$. The nonnegative
residual in \eqref{eq:exSlack} gives $\mu(c_*)\ge0$, and
integration along this orbit gives $\mu(c_*)\le0$. Hence
$c_0=c_*$. The normal Hessian bound for $U$ verifies the
remaining requirement of Definition~\ref{def:contact}. At points of
$\Gamma$, $A=c_*/d_*<c_*$ and $|B|^2=c_*^2+|Xp|^2$.
Off $\Gamma$, \eqref{eq:exSlack} gives $|B|>c_*$. Consequently
\begin{equation}\label{eq:strictGap}
       \min_S A<c_0<\min_S|B|=b_0 .
\end{equation}
In particular a gain strictly between the last two thresholds
can stabilize even though it cannot give an inward vector on a
single stationary ray.

For $a=q=1$ take an odd integer $\ell>1$ at least the polynomial
degree of $B$ in real coordinates. For an integer $h\ge1$ and a
real number $d_2$ consider the plant
\begin{equation}\label{eq:plantPoly}
   \dot x=r^\ell\{B(p)+(r^{2h}\psi(p)+d_2r^{4h})p\}
                +r^{\ell-1}u .
\end{equation}
This is a polynomial at zero. The spherical gradient of an even
polynomial is the projection of its odd ambient gradient, so every
monomial of $B$ has odd degree. Multiplying a monomial of degree
$j$ by $r^\ell$ after substituting $p=x/r$ leaves the polynomial
factor $(x^\top x)^{(\ell-j)/2}$. The radial corrections have the
same property.

There are two coordinate-invariant distinctions from reductions
to smaller systems. For $x\ne0$ the velocity image of every open
command ball has interior in $\R^n$, whereas a common direction
and a radial component span at most two dimensions. Moreover
$f(0,u)=0$ for all small $u$. If an invertible smooth state change
fixing zero and a locally invertible smooth command change gave
independent positive-dimensional blocks, every block at its own
zero would have zero velocity for all nearby block commands.
At a nonzero state with just that block zero the full velocity
image would have empty interior. Both image properties persist
under such changes, giving a contradiction. The same argument
excludes even a block whose velocity depends on its own state and
all commands but is independent of the other states.

\subsection{A transverse perturbation and a differentiability gap}
First compare \eqref{eq:plantPoly} at $d_2=0$ with its exact
leading plant. Both agree at every radius over $\Gamma$. The
following calculation shows why their critical caps have different
behavior.

\begin{prop}\label{prop:shift}
For fixed $m,L,h$ and all sufficiently small $\epsilon>0$,
the infimum coefficient at exponent one in \eqref{eq:plantPoly}
is $c_*$. It is attained exactly for $d_2\le D_*$, with $D_*>0$
given by \eqref{eq:shiftcost}. The exponent $\beta$ in
\eqref{eq:sharpPolynomial} is $\ell-1+4h$ for $d_2<D_*$ and
$\ell-1+6h$ for $d_2=D_*$. The exact leading plant does not
attain the coefficient. For all these plants there is $\eta>0$ such that no
feedback differentiable at zero under the cap $(c_*+\eta)r$
stabilizes.
\end{prop}

\begin{proof}
We first calculate the cost of moving the orbit. At equality
we need the next coefficient. We then use the frequencies of
the command on $\Gamma$ to exclude differentiability at zero.

\step{Step 1. Displacement of the minimizing curve.}
Use \eqref{eq:shoot} and let $\rho=R^{2h}$. The effective
correction in $\mathcal F$ is
\[
       \rho e^{2h(H+k)}\psi+\rho^2 d_2 e^{4h(H+k)} .
\]
All equations are analytic in $\rho$. Since $H=\psi=0$ on
$\Gamma$ and the leading residual is stationary there, the
first variation of the value equation is
$-\partial_\rho\dot k=\partial_\rho\delta$ at $\rho=0$.
Integration over a period gives $\partial_\rho\delta=0$ and
then $k(0)=0$ gives $\partial_\rho k=0$. We use the variation
notation of \lem{lem:shoot} with parameter $\rho$. Write
$f_1(\theta)=\partial_y\psi(\theta,0)$ in
the tube and $P=2\pi$. The first variation satisfies
\begin{equation}\label{eq:linearShift}
   V_1=(\eta,A_1,\dot\eta),\qquad
   Q V_1=(\dot\zeta-f_1,0,\zeta)
\end{equation}
where $A_1$ is the variation of the speed. The term
$u\mathcal F_u Z$ has no linear contribution since $Z=0$ at
zero. Integrating \eqref{eq:linearShift} against $V_1$ gives
\begin{equation}\label{eq:shiftcost}
 D_*:=\frac1{2P}\int_0^P V_1^\top Q V_1\dd\theta
       =-\frac1{2P}\int_0^P f_1^\top\eta\dd\theta>0 .
\end{equation}
Indeed $d\psi$ is nonzero on $\Gamma$ as a covector on $S$,
since $0<|p_1|^2<1$, and annihilates its tangent.
If $V_1=0$, \eqref{eq:linearShift} would give $\zeta=0$
and then $f_1=0$.

In the leading residual the second-order displacement is paired
with the zero first derivative. Only the quadratic term
$\tfrac12 V_1^\top Q V_1$ contributes to the coefficient of
$\rho^2$. In the perturbation, $\psi=0$ on $\Gamma$, so the
derivative of $e^{2h(H+k)}$ contributes zero. The coefficient
of $\rho^2$ in $\mathcal F$ is therefore
$\tfrac12 V_1^\top Q V_1+f_1^\top\eta+d_2$.
Since the linear variation of $k$ is zero, the coefficient of
$\rho^2$ in $a_1\dot k$ integrates to zero. Thus
\begin{equation}\label{eq:shiftout}
      \delta=(d_2-D_*) R^{4h}+O(R^{6h}).
\end{equation}
The sign and the decay estimates follow from \thm{thm:contact}.
For the exact leading plant use \thm{thm:steer}.

\step{Step 2. Cancellation at $d_2=D_*$.}
The solution of \eqref{eq:shoot} is analytic also in $\epsilon$
and $d_2$ locally at $\epsilon=0$. In particular $D_*$ varies
analytically with $\epsilon$ by \eqref{eq:shiftout}. We compute
the cubic coefficient in $\rho$ at $\epsilon=0$. Use the tube
with $\theta=\arg p_1$ and transverse coordinates
$(e^{-i\omega_j\theta}p_j-1/\sqrt m)_{j=2}^m$.
The field $Xp$ then has coordinates $(1,0)$. At $\epsilon=0$,
$H=0$, $\Omega=Xp$ and the minimum in velocity of $\mathcal L$
is achieved at $Xp$. It equals $U+\rho\psi+d_2\rho^2$ at $r=R$,
independent of $\theta$. At the transverse minimum near zero,
the solution of \eqref{eq:shoot} thus has $Y$ constant in $\theta$,
$a_1=1$, $w=Z=k=0$. All equations follow from stationarity
and the value equation, so \lem{lem:shoot} identifies $\delta$
with the minimum just described.

At fixed $t_0=\psi$ the vector $(\sqrt m\,p_j)_{j=2}^m$ has norm
$\sqrt{m-1-t_0}$. Its closest point to the target vector
$(z^{\omega_j})_{j=2}^m$ on that sphere is the positive radial
rescaling of the target. Thus the minimum of $U$ at fixed
$t_0$ near zero is
\[
 g(t_0)=t_0^2+\left(\sqrt{\sum_{j=2}^m(1+t_0)^{\omega_j}}
                      -\sqrt{m-1-t_0}\right)^2
       =g_2 t_0^2+g_3 t_0^3+O(t_0^4).
\]
With $d=m-1$, $a_0=m^2-1=\sum_{j=2}^m\omega_j$ and
$b_0'=dm(4m+1)/6=\sum_{j=2}^m\binom{\omega_j}{2}$,
expansion of the square roots gives
\[
  g_2=1+\frac{m^4}{4d},\qquad
  g_3=\frac{m^2}{8d^2}(4d b_0'+1-a_0^2)>0 .
\]
Indeed the parenthesis is $1+d^2(5m^2-4m-3)/3$.
By $g'(t_0)+\rho=0$ the minimizing argument has the form
$t_0=s_1\rho+s_2\rho^2+O(\rho^3)$ with $2g_2s_1+1=0$.
In the cubic coefficient of $g(t_0)+\rho t_0$ the term
$(2g_2s_1+1)s_2$ thus vanishes, leaving $g_3s_1^3$. Hence
\[
  \delta=\left(d_2-\frac1{4g_2}\right)\rho^2
             -\frac{g_3}{8g_2^3}\rho^3+O(\rho^4).
\]
Consequently at $d_2=D_*(\epsilon)$ the cubic coefficient
remains strictly negative for all sufficiently small $\epsilon>0$.
This proves the claimed boundary and the order $6h$.

\step{Step 3. Differentiability at zero.}
For $\|M\|\le c_*$ consider the leading command $y=Mp$ and
the angular field $P_p(B+Mp)$. The derivative in $\tau$ of
$\log r-H(p)$ for this leading system is
$N_H^\top(B+Mp)\ge0$. If its integral vanished on an interval of
length $2\pi$, the path would lie on $\Gamma$ throughout and
equality in the support inequality would require
\begin{equation}\label{eq:linearTrace}
       M\gamma(\theta)=-c_*(\gamma(\theta)-\nabla H(\gamma(\theta)))/d_*
\end{equation}
on the entire curve, since the angular motion there is $Xp$.
This is impossible. The left side has frequencies of absolute
value at most $2m-1$, while the nonzero term
\eqref{eq:gradpoly} has frequencies of absolute value at least
$2L-(2m-1)>2m-1$.

Continuous dependence on $(M,p(0))$ and compactness now give a
strict positive uniform lower bound for the integral. It persists
for $\|M\|\le c_*+\eta$ with sufficiently small $\eta>0$.
For a differentiable command the scaled command equals
$Mp+o(1)$ uniformly at zero, with $M$ its derivative. On any
interval of length $2\pi$ in $\tau$ starting sufficiently near
zero the radius remains at most a constant times its initial
value since $|(\log r)'|$ is bounded. The angular solutions
converge uniformly on such intervals to those of the leading
linear command with the same starting direction, by Gronwall's
inequality for the smooth limiting field. The positive increment
of $\log r-H$ therefore persists. Along a nonzero solution
approaching zero, boundedness of $(\log r)'$ requires unbounded
$\tau$. Iterating the positive increment contradicts
$\log r-H\to-\infty$.
\end{proof}

At an attainable cap in \propos{prop:shift} the regularity
estimate following \thm{thm:contact} gives a locally Lipschitz
command despite the obstruction to differentiability. For
\eqref{eq:plantPoly} every vanishing cap gives $|\dot x|=o(r)$,
so physical exponential stabilization is impossible even if the
cap is enlarged.

\subsection{Certificates and a steering field in six dimensions}
We can bound the reduction $D_*$ in \eqref{eq:shiftout} without
solving for the displacement variation $\eta$ in \eqref{eq:linearShift}.
The bounds separate two plants whose first corrections on the
original orbit both point outward.

\begin{cor}\label{cor:six}
In \eqref{eq:plantPoly} take $m=3$, $L=7$, $\epsilon=10^{-6}$,
$\ell=35$, $h=1$. Then
\begin{equation}\label{eq:six}
  \frac1{50}<\frac{1}{4(89/8+3\epsilon^2/2)}
       \le D_*\le\frac{2}{89}<\frac1{40}.
\end{equation}
At the cap $12r$, the plant with $d_2=1/50$ admits stabilization
with $\beta=38$ in \eqref{eq:sharpPolynomial}. The plant with
$d_2=1/40$ admits no stabilization under this cap.
\end{cor}

\begin{proof}
We check the steering margin and then bound the minimum of the
second variation from both sides.

\step{Steering margin.}
The degrees in \eqref{eq:Hpoly} and \eqref{eq:coupledB} are at
most $16$ and $35$, respectively. On $S$ the vector
$(|p_j|^2-1/3)_j$ has norm at most one, and its first and
second derivatives have operator norms at most two. The vector
of coefficients in \eqref{eq:Hpoly} from $z^{14}$ and its
first two derivatives have bounds $3^7$ times $1,14,182$,
respectively. Thus the ambient first and second derivatives of
$H$ have bounds
\[
  \frac{\sqrt3}{2}\epsilon\,3^7\cdot16<\frac1{25},
   \qquad \frac{\sqrt3}{2}\epsilon\,3^7\cdot240<\frac12 .
\]
In particular $\max|\Omega|<6$ and $\min A>11$ in
\eqref{eq:coupledB}, so the leading and shooting arguments
apply. Smallness of $\epsilon$ for the extra cancellation in
Step 2 of \propos{prop:shift} is unnecessary here.

\step{A lower bound for every variation.}
For a smooth $P$-periodic variation $V=(Y_1,A_1,\dot Y_1)$
let $b$ be the mean first variation of $\psi$. Thus
\[
  b=\frac1P\int_0^P f_1^\top Y_1\dd\theta,\qquad
  \mathcal Q(V)=\frac1{2P}\int_0^P V^\top QV\dd\theta+b .
\]
Integration by parts in \eqref{eq:linearShift} gives
\[
  \mathcal Q(V)=-D_*+
        \frac1{2P}\int_0^P(V-V_1)^\top Q(V-V_1)\dd\theta .
\]
Thus the coefficient of $\rho^2$ in \eqref{eq:shiftout} is
$\min_V(\mathcal Q(V)+d_2)=d_2-D_*$, where $\rho=R^2$.
By \eqref{eq:exSlack} the leading residual for any velocity
is at least $U\ge g(\psi)$ near $\Gamma$, with $g$ from Step 2
of \propos{prop:shift}. Comparing quadratic terms gives
$\tfrac12 V^\top QV\ge g_2(f_1^\top Y_1)^2$, with $g_2=89/8$.
By Cauchy--Schwarz the mean square of $f_1^\top Y_1$ is at
least $b^2$, so
\[
     \mathcal Q(V)+d_2\ge g_2 b^2+b+d_2\ge d_2-\frac1{4g_2}
\]
for every variation. Hence $D_*\le1/(4g_2)=2/89$.

\step{An upper bound from one family.}
Consider the family $p(t_0,\theta)$ realizing
$g(t_0)$ by the positive radial rescaling in Step 2. Its velocity
is $Xp$, and $\psi=t_0$. Differentiating the three amplitudes
at zero gives $(1,-3/2,1/2)/(2\sqrt3)$, so
$|\partial_{t_0}p|<1$ there. Along this family let $G_1=|\nabla
H|^2$. If $D H$ denotes
the ambient gradient, then $G_1=|D H|^2-(p^\top D H)^2$.
At $t_0=0$, $p^\top D H=0$ and $G_1=\epsilon^2$. Thus
\[
 |\partial_{t_0}G_1|=2\big|\inner{D H}{D^2H\,\partial_{t_0}p}\big|
      \le 2\epsilon\|D^2H\|\,|\partial_{t_0}p|\le\epsilon
      \quad(t_0=0).
\]
Direct substitution into \eqref{eq:L} gives
\[
  L_{c_*}(p,Xp)-dH(Xp)=g(t_0)
      +\frac{c_*}{2d_*}\left(1-\sqrt{1+\epsilon^2-G_1}\right)^2 .
\]
The coefficient of $t_0^2$ in the squared correction, including
its prefactor, is $c_*(\partial_{t_0}G_1)^2/(8d_*)$ at zero.
Thus the transverse variation $V_0$ of this family has
$f_1^\top Y_1=1$ and
$\tfrac12 V_0^\top Q V_0\le M_2:=g_2+3\epsilon^2/2$.
For the trial variation $bV_0$ the mean is exactly $b$, so
\[
       d_2-D_*\le\mathcal Q(bV_0)+d_2\le M_2 b^2+b+d_2 .
\]
Taking $b=-1/(2M_2)$ gives $D_*\ge1/(4M_2)$ and proves
\eqref{eq:six}. Figure~\ref{fig:variations} compares the two
bounds as functions of the mean $b$. At $d_2=1/50$ the trial
already gives a negative coefficient. At $d_2=1/40$ the
coefficient is positive for every variation. The conclusions
follow from \eqref{eq:shiftout} and \thm{thm:contact}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.105cm,>=Latex,font=\small,
    trial/.style={deepteal,very thick},
    universal/.style={burnt,very thick,dash pattern=on 4pt off 2.5pt},
    guide/.style={thin,black!65},
    data/.style={black,fill=white,inner sep=1.5pt}]
  \newcommand{\boundaxes}{%
    \foreach \y/\lab in {10/0.01,20/0.02,30/0.03} {
      \draw[black!18] (0,\y)--(5.5,\y);
      \draw (0,\y)--(-.07,\y) node[left] {$\lab$};
    }
    \draw[->] (0,-5)--(0,33);
    \draw[->] (0,-5)--(5.8,-5) node[right] {$b$};
    \draw[semithick] (-.07,0) node[left] {$0$}--(5.5,0);
    \foreach \x/\lab in {.275/-0.09,1.925/-0.06,3.575/-0.03,5.225/0}
      \draw (\x,-5)--(\x,-5.65) node[below] {$\lab$};
  }
  \node[rotate=90] at (-1.38,13.5) {Bound on the $\rho^2$ coefficient};
  \begin{scope}
    \boundaxes
    \node at (2.75,42) {\textbf{Trial upper bound}};
    \node at (2.75,37)
      {$\mathcal Q(bV_0)+\tfrac1{50}\le \textcolor{deepteal}{M_2 b^2+b+\tfrac1{50}}$};
    \draw[guide,densely dotted] (5.225,-5)--(5.225,20);
    \draw[trial] (0,25.403125000) .. controls
        (1.833333333,-11.721875000) and (3.666666667,-11.763541667)
        .. (5.5,25.278125000);
    \coordinate (tmin) at (2.753089888,-2.471910112);
    \coordinate (tint) at (5.225,20);
    \draw[guide] (tmin)--(2.75309,7.8) node[above,data] {$b=-1/(2M_2)$};
    \draw[guide] (tint)--(4.63,20) node[left,data] {$1/50$};
    \fill[deepteal] (tmin) circle[radius=2pt];
    \draw[thick,fill=white] (tint) circle[radius=2.2pt];
    \node at (2.75,-13.4) {Vertex value $\tfrac1{50}-\tfrac1{4M_2}\approx-0.002472$};
  \end{scope}
  \begin{scope}[xshift=7.32cm]
    \boundaxes
    \node at (2.75,42) {\textbf{Universal lower bound}};
    \node at (2.75,37)
      {$\mathcal Q(V)+\tfrac1{40}\ge \textcolor{burnt}{g_2 b^2+b+\tfrac1{40}}$};
    \draw[guide,densely dotted] (5.225,-5)--(5.225,25);
    \draw[universal] (0,30.403125000) .. controls
        (1.833333333,-6.721875000) and (3.666666667,-6.763541667)
        .. (5.5,30.278125000);
    \coordinate (umin) at (2.753089888,2.528089888);
    \coordinate (uint) at (5.225,25);
    \draw[guide] (umin)--(2.75309,12.8) node[above,data] {$b=-1/(2g_2)$};
    \draw[guide] (uint)--(4.63,25) node[left,data] {$1/40$};
    \fill[burnt] (umin) circle[radius=2pt];
    \draw[thick,fill=white] (uint) circle[radius=2.2pt];
    \node at (2.75,-13.4) {Vertex value $\tfrac1{40}-\tfrac1{4g_2}\approx+0.002528$};
  \end{scope}
\end{tikzpicture}
\caption{Trial upper bound and universal lower bound in
\corol{cor:six}, with values at $b=0$ (open) and at the
vertices (filled).}\label{fig:variations}
\end{figure}

At $d_2=1/50$ the command of \thm{thm:contact} is locally
Lipschitz since $\alpha=1$. Step 3 of \propos{prop:shift}
applies at this specified $\epsilon$ as well. It uses the strict
steering margin and the nonzero high frequencies in
\eqref{eq:gradpoly}, independently of the cubic calculation.

\subsubsection*{An explicit controller for $d_2=1/50$}
We can use the trial curve directly in \lem{lem:moving}.
The resulting law requires only scalar root computations at
a given state and avoids solving \eqref{eq:shoot}. The criteria
for arbitrary caps and physical rates in Sections~\ref{sec:flat}
and~\ref{sec:physical} are independent of this calculation.

We first construct the angular field. On $\C^m$ put
\[
  T(w)_1=w_1,\qquad T(w)_j=w_j+m^{j-1}w_1^{\omega_j}
       \quad(j\ge2),\qquad D_b(w)_j=b^{\omega_j}w_j .
\]
The triangular diffeomorphism $T$ commutes with $D_b$.
For $w\in S$ take $\Psi(w)=D_bT(w)$ with $b>0$ chosen so
$|D_bT(w)|=1$. Strict increase from zero to infinity gives
a unique smooth choice, and the same construction with $T^{-1}$
gives the inverse. On the first coordinate circle $b=1/\sqrt m$,
so the image is \eqref{eq:harmonics}. In the six-dimensional
case let $\widetilde W$ be the image of the field
\eqref{eq:jordan} of period $2\pi$ under $\Psi$. With $v_*^2=35/3$
the field
\[
        W=\frac{2v_*^2}{v_*^2+|\widetilde W|^2}\,\widetilde W
\]
coincides with $\widetilde W$ on $\Gamma$, where $|Xp|=v_*$.
Everywhere $|W|\le v_*$, so $|W-\Omega|<12$. The diffeomorphism
and the smooth positive factor preserve smoothness and tangency.
Since $\Psi$ is Lipschitz and the factor has a positive minimum,
\eqref{eq:excursion} holds for $W$ and $\Gamma$. We use this
field before the displacement in \lem{lem:moving}.

We now specify the displacement along the trial family. Write
\[
 R=r e^{-H(p)},\quad \rho=R^2,\quad
 t_0=-\rho/(2M_2),\qquad M_2=89/8+3\epsilon^2/2.
\]
Let $M_R$ be the positive diagonal matrix on $\C^3$ with entries
$\sqrt3$ times the amplitudes of $p(t_0,\theta)$ used in
\corol{cor:six}. In \lem{lem:moving} take
\[
   \Psi_R(z)=M_R z/|M_R z|,\qquad \sigma_R=1,\qquad h(R,p)=H(p).
\]
This map carries $\gamma$ to the trial curve and commutes with
$\exp(\theta X)$. Thus $v_0=Xp$ there. Since $H=O(\rho)$ on
the trial curve, the pointwise bound $\tfrac12 V_0^\top Q V_0\le M_2$
in the proof of \corol{cor:six} gives
\[
 J_R(p,v_0)\le M_2 t_0^2+\rho t_0+d_2\rho^2+O(\rho^3)
     =\big(d_2-1/(4M_2)\big)\rho^2+O(\rho^3)
\]
there, uniformly in $\theta$. As a function of $z$ the leading
residual has zero first derivative on $\Gamma$. Hence for small
$\rho$ the additional error away from $\Gamma$ is bounded above
by $C(\rho D+D^2)$ with $D=\dist(z,\Gamma)$, by Taylor's formula.
Absorbing the mixed term into half the strict negative margin
and a multiple of $D^2$ proves \eqref{eq:movingcond} with
$\eta(R)$ a positive multiple of $R^4$.

More explicitly, compute $z=\Psi_R^{-1}(p)$ and put
\[
   E_R=R(\partial_R\Psi_R)(z),\quad
   w=v_0-\Omega,\quad a_2'=1+dH(E_R),\quad
   b_2'=A+r^2\psi+d_2r^4-dH(v_0).
\]
For $\xi$ take the smaller root of
\begin{equation}\label{eq:explicitLaw}
 (b_2'-a_2'\xi)^2+|w+\xi E_R|^2=144,\qquad
 u=r\big(w+\xi E_R-(b_2'-a_2'\xi)p\big).
\end{equation}
At $R=0$ the smaller root has $b_2'-a_2'\xi>0$ with a uniform
margin, since $|w|<12$ uniformly. The sign persists by compactness,
so this is precisely \eqref{eq:implicit} with the lower lift.
Since $w$ and $E_R$ are tangent at $p$, \eqref{eq:explicitLaw}
gives $|u|=12r$. Substituting the command in \eqref{eq:plantPoly}
yields
\[
 p'=v_0+\xi E_R,\qquad
 (\log r)'=dH(v_0)+\big(1+dH(E_R)\big)\xi .
\]
Thus $(\log R)'=\xi$ and $z'=W(z)$. With $\eta(R)$ of order
$R^4$, the integration in Step~3 of \thm{thm:contact} gives the
upper bound with $\beta=35-1+4=38$. The lower bound in
\corol{cor:six} gives its optimal order.

\subsection{Arbitrary caps when a curve minimizes the radial speed}\label{sec:flat}
A different specialization gives an exact test for caps with no
expansion in powers. Take $G=I$ and suppose the full normalized
plant in \eqref{eq:leading} has the form
\begin{equation}\label{eq:flat}
   F(s,p,y)=(A(p)+\chi(s))p+\Omega(p)+\phi_q(y),
       \quad \chi(0)=0,\quad \Omega(p)\in T_p S .
\end{equation}
Assume $a_0=\min_S A>\max_S|\Omega|$. Suppose the minimum set
contains an embedded periodic orbit $\Gamma$ of $\Omega$.

\begin{prop}\label{prop:flat}
For even $n\ge6$, and for $n=4$ if $\Gamma$ is unknotted,
a nondecreasing vanishing cap for \eqref{eq:flat} works exactly
when, for every sufficiently small $r>0$,
\begin{equation}\label{eq:flatcap}
      d_-(r)>r^\alpha(a_0+\chi(r^{1/q}))^{1/q}.
\end{equation}
\end{prop}

\begin{proof}
\step{Necessity.}
Suppose \eqref{eq:flatcap} fails at $r_*>0$. On the inside of
this sphere, $r_*/2<r<r_*$, the estimate
\[
 (\log r)'\ge a_0+\chi(r^{1/q})-d_-(r_*)^q/r^a
                    \ge -K_{r_*}(r_*-r)
\]
uses only monotonicity and a derivative bound for the smooth
right side on the closed annulus. A trajectory cannot enter from
$r_*$, by Gronwall's inequality on any putative interior interval
starting there. Arbitrarily small such radii preclude attraction.

\step{Sufficiency.}
Under \eqref{eq:flatcap} choose
$c(r)=a_0+\chi(r^{1/q})+\epsilon(r)$ as in \eqref{eq:minor}.
We use the smooth tangent field $W$ of \lem{lem:excursion} at
$c=a_0$ with $W=\Omega$ on $\Gamma$. The exact lower lift has value
\[
  A(p)+\chi(r^{1/q})-\sqrt{c(r)^2-|W(p)-\Omega(p)|^2}
      \le -\epsilon(r)+K\dist(p,\Gamma)^2.
\]
Indeed $A-a_0$ vanishes to second order there and $W-\Omega$
to at least first order, with uniform interior margin. Use
\lem{lem:moving} with $R=r$, $h=0$, $\Psi_R=I$ and $\sigma_R=1$.
\end{proof}

In odd dimensions a favorable orbit can coexist with an
obstruction to autonomous stabilization even at a gain strictly
above the variational threshold.
In \eqref{eq:harmonics} append one real coordinate $p_{2m+1}$,
add its square to $U$, and extend $X$ by zero. Put
$A=4m+U$, $\Omega=Xp$, $\chi=0$ and use $a=q=1$ with $\ell$
as in \eqref{eq:plantPoly}. The same orbit in the equator gives
$\mu(c)=4m-c$ for $c>c_{\rm turn}$, since that is the least
possible radial speed and it holds on the entire orbit. Yet
$b_0=\min\sqrt{A^2+|Xp|^2}>4m$ since $Xp$ never vanishes
on $U=0$. For $4m<c\le b_0$ every initial direction can be
steered to the orbit at a uniformly bounded cost and then
contract exponentially in $\tau$. By \thm{thm:odd} there is no
stabilizing continuous field with unique forward solutions.
This is a gap between trajectory optimization and autonomous
feedback in a polynomial plant.

\subsection{Physical exponential rates}\label{sec:physical}
The same criteria also apply when $\tau$ is physical time.
For example take even $n\ge4$, $a=\ell=1$, $G=I$ and any
odd $q$. Let the leading drift be $B(p)=(a_0I+D+K)p$,
where $D$ is symmetric nonnegative with a two-dimensional kernel
$E$, $K$ is skew and acts on $E$ by a nonzero rotation generator,
and $a_0>\|D+K\|$. Every higher weight term in
\eqref{eq:leading} is allowed to couple $E$ to $E^\perp$.
At each gain $c>c_{\rm turn}$, $b\ge a_0-c$ at the leading
order, and the great circle in $E$ achieves the bound with
$\phi_q(y)=-cp$. Thus $c_\lambda=a_0+\lambda$.
For every $\lambda>0$ the least physical rate-$\lambda$ gain
in the original command is $(a_0+\lambda)^{1/q}$ and is attained
by \thm{thm:steer}. For $\lambda=0$ use \thm{thm:contact} with
$H=0$, since $A_H=p^\top Dp$ has the required normal Hessian.
The exact leading plant fails at equality. Adding $-|x|^{2j}x$,
$j\ge1$, gives attainment by \propos{prop:flat} but no positive
physical exponential rate at that gain by \eqref{eq:dualbound}.

\section{Realizing velocity averages by static feedback}\label{sec:realization}

The preceding constructions use the geometry of an ellipsoid.
In \eqref{eq:Wlaw} the minimizing command depends smoothly on
the prescribed interior angular velocity. For a nonconvex velocity
set, even the pointwise minimum of radial growth per unit angle
may require a discontinuous choice of input. In \exmp{ex:split}
the optimizer switches between two coordinate axes in command
space. Interpolating the inputs can give outward velocities
throughout the transition. We give a condition under which every
trajectory crosses such transition regions quickly. It also permits
the realization of convex combinations of velocities in the sense
of stability.

\subsection{Separation and a test on annuli}
The two limits of the cap have different roles. Continuity of
the field restricts its value to the image of the smaller ball.
We require separation from zero on the larger ball so that
the same linear coordinate increases throughout a neighborhood.
Write
\begin{equation}\label{eq:balls}
 d_-(r)=\lim_{a\uparrow r}d(a),\qquad d_+(r)=\lim_{a\downarrow r}d(a),
 \qquad U_\pm(x)=\{v:|v|\le d_\pm(|x|)\}.
\end{equation}
At a nonzero point $x$, any continuous closed-loop field under the cap
takes its value in $f(x,U_-(x))$. Indeed, along points on the same ray
approaching $x$ from inside, a subsequence of the commands converges
to a member of $U_-(x)$. In the other direction, the graph of $U_+$
is closed on the punctured ball. We assume there that
\begin{equation}\label{eq:sep}
                 0\notin\co f(x,U_+(x)).
\end{equation}
Every point of this hull is a convex combination of at most
$n+1$ velocities. Indeed, among more than $n+1$ points there
is an affine dependence. By varying the weights along that
dependence until the first positive weight becomes zero we
reduce the number of terms. Thus the hull is compact and has
closed graph, by taking subsequences of the weights and inputs
and using local boundedness of $U_+$. Its point $v_*$ of least norm satisfies
$\inner{v_*}{v}\ge |v_*|^2$ on the hull, by differentiation along
segments. Hence a linear functional increases strictly along every
allowed velocity, locally uniformly in $x$. This functional can depend
on the neighborhood.

We use differential inclusions only to test stability. For a set-valued
map $\cH$ on the punctured ball, a solution means a locally absolutely
continuous path with $\dot x\in\cH(x)$ almost everywhere. Throughout
this section $\cH$ is upper semicontinuous with nonempty compact convex
values. Equivalently here it is locally bounded with closed graph.

\begin{definition}\label{def:entrance}
Fix $0<q_0<1$, $r_0>0$ and $r_j=q_0^j r_0$, $j\ge0$. We say that
$\cH$ satisfies the \emph{entrance condition} if there are bounds
$b_j\ge r_j$ tending to zero and times $0<T_j<\infty$ such that every
maximal forward solution starting at
$r_{j+1}\le |x(0)|\le r_j$ reaches $|x|=r_{j+1}/2$ by $T_j$,
with $|x|\le b_j$ up to that first hit. The bounds lie inside the domain
ball. The condition is \emph{uniform in scale} if $\sup_j b_j/r_j$ and
$\sup_j T_j$ are finite.
\end{definition}

When no sequence is specified, the condition asks for some $q_0,r_0$.
The extra factor $1/2$ gives room for approximation. The following
criterion uses only one intersection at each point. Other velocities in
$\cH(x)$ need not be available to the controller.

\begin{theorem}\label{thm:realize}
Under \eqref{eq:sep}, the following are equivalent locally at zero.
\begin{enumerate}
\item A static command under the cap gives a continuous closed-loop
field with unique forward solutions and local asymptotic stability.
\item Some $\cH$ satisfies the entrance condition and
\begin{equation}\label{eq:contact}
          \cH(x)\cap\co f(x,U_-(x))\ne\varnothing\qquad (x\ne0).
\end{equation}
\item A continuous static command under the cap, smooth off zero, gives
unique forward solutions and local asymptotic stability.
\end{enumerate}
The equivalence holds for local exponential stability with the uniform
condition in Definition~\ref{def:entrance}. If all solutions of a comparison
inclusion satisfying \eqref{eq:contact} obey
$|x(t)|\le M e^{-\lambda t}|x(0)|$ locally up to hitting zero,
every rate $0<\lambda'<\lambda$ can be realized in (3).
\end{theorem}

In particular, a continuous field with values in $\co f(x,U_-(x))$
and a locally asymptotically stable flow with forward uniqueness suffices. The main use below will be for a
specific set-valued $\cH$ determined by scalar minimization.

\subsection{Approximation of integrals on compact sets}
To realize the intersection in \eqref{eq:contact} we need
control of the error on every subinterval of a trajectory.
Let $D$ be a punctured open ball on which \eqref{eq:sep} holds.
We prove a version for $L(x,u)$ with values in $\R^k$, continuous
on $\{(x,u):x\in D,\ u\in U_+(x)\}$. We take $L=f$ here and
use a scalar cost in \sect{sec:rates}. A family of compact subsets of $D$ is locally
finite if a neighborhood of each point meets only finitely many members.

\begin{lemma}\label{lem:integrals}
Suppose $H$ on $D$ has nonempty compact values, is locally bounded, and
\[
             H(x)\cap\co L(x,U_-(x))\ne\varnothing .
\]
For any countable locally finite family $K_j\subset D$ of compact sets,
times $T_j>0$ and tolerances $\eps_j>0$, there is one smooth
$k:D\to\R^m$ with $|k(x)|\le d_-(|x|)$ having the following property.
On every segment $x:[0,T]\to K_j$, $T\le T_j$, of a solution of
$\dot x=f(x,k(x))$, there are piecewise constant $y(t),w(t)$ with
$|y(t)-x(t)|<\eps_j$ and $w(t)\in H(y(t))$ such that
\begin{equation}\label{eq:integrals}
 \left|\int_a^b \big(L(x(t),k(x(t)))-w(t)\big)\dd t\right|<\eps_j
                  \qquad (0\le a\le b\le T).
\end{equation}
\end{lemma}

\begin{proof}
We construct a periodic input in one linear coordinate of each small
box. We then bound the time spent near the faces and the number of
pieces on which one box supplies the entire input.

\step{Step 1. The weights in a spatial period.}
At a center $z\in D$, choose
$w_z=\sum_\nu \alpha_\nu L(z,v_\nu)\in H(z)$ with
$v_\nu\in U_-(z)$, positive weights and $\sum_\nu\alpha_\nu=1$.
By \eqref{eq:sep} and the closed graph and local boundedness of $U_+$,
there are $n$ linearly independent linear forms $\ell_1,\dots,\ell_n$
and a neighborhood $N$ of $z$ on which
\begin{equation}\label{eq:increase}
        \ell_i f(x,v)\ge \sigma>0\qquad (x\in N,\ v\in U_+(x),\ 1\le i\le n).
\end{equation}
Indeed the strictly separating forms at $z$ constitute a nonempty
open set. Write $\ell=\ell_1$, $a_\nu=\ell f(z,v_\nu)$.
We choose a step function $P$ of period one taking the values
$v_\nu$ on successive intervals. The length of interval $\nu$
and the resulting integral are, respectively,
\begin{equation}\label{eq:duty}
       \frac{\alpha_\nu a_\nu}{\sum_\mu \alpha_\mu a_\mu},
 \qquad
 \int_0^1\frac{L(z,P(t))-w_z}{\ell f(z,P(t))}\dd t=0 .
\end{equation}
Indeed, at frozen speeds, division of each length by $a_\nu$
gives a crossing time proportional to $\alpha_\nu$. For equal
weights and $a_2=2a_1$ the lengths are $1/3$ and $2/3$
(Figure~\ref{fig:boxes}, right).

For any $\eta>0$, we may first shrink the values toward zero and then
smooth $P$ near its finitely many jumps, using convex combinations in
the input ball. If $d_-(|z|)=0$, take $P=0$. The resulting smooth
periodic function $P_z$ takes values in $U_-(x)$ for all $x$ sufficiently
near $z$, by lower semicontinuity of $d_-$. By continuity and
\eqref{eq:increase}, for
\[
 Q_z(t)=\frac{L(z,P_z(t))-w_z}{\ell f(z,P_z(t))},
 \qquad \bar Q_z=\int_0^1 Q_z(t)\dd t,
\]
we can arrange $|\bar Q_z|$ so small, and then take $N$ so small, that
\begin{equation}\label{eq:local-residual}
 \left|L(x,P_z(t))-w_z
      -(Q_z(t)-\bar Q_z)\ell f(x,P_z(t))\right|<\eta
           \qquad (x\in N,\ t\in\R).
\end{equation}
At $z$ the residual is exactly $\bar Q_z\,\ell f(z,P_z(t))$. Let $S_z$
be a bounded periodic primitive of $Q_z-\bar Q_z$. On a time interval
$I$ where the command is $P_z(\ell(x)/\delta)$ inside $N$, the chain
rule for $\delta S_z(\ell(x)/\delta)$ gives
\begin{equation}\label{eq:piece}
 \left|\int_I (L(x,k(x))-w_z)\dd t\right|
             \le \eta |I|+2\delta\|S_z\|_\infty .
\end{equation}

\step{Step 2. Boxes and their faces.}
Take an open box $B_z$ with closure in $N$, defined by
$|\ell_i(x-z)|<a$ for all $i$. We can choose $\eta$ in
\eqref{eq:local-residual} and the box so that for each $K_j$ meeting
its closure,
\begin{equation}\label{eq:budget}
        \eta(1+T_j)<\eps_j/3,\qquad \operatorname{diam} B_z<\eps_j .
\end{equation}
Only finitely many tests meet a sufficiently small neighborhood of $z$.
Use a countable locally finite cover by such boxes $B_i$, with closures
also locally finite in $D$. For example, exhaust $D$ by compact sets
$E_h\subset\operatorname{int} E_{h+1}$ and cover each compact layer
$E_h\setminus\operatorname{int} E_{h-1}$ by finitely many boxes with
closures inside $\operatorname{int} E_{h+1}\setminus E_{h-2}$, taking
the first missing sets empty. Denote the resulting local data by
$z_i,N_i,\ell^{(i)},P_i,S_i,w_i$.

In $B_i$ take a smooth cutoff $0\le\chi_i\le1$ supported inside
$B_i$, equal to one except possibly where a defining coordinate is
within $\tau_i>0$ of a face. Call the latter part the collar. Set
\begin{equation}\label{eq:law}
 k(x)=\sum_i\chi_i(x)\prod_{l<i}(1-\chi_l(x))\,
                 P_i\big(\ell^{(i)}(x)/\delta_i\big).
\end{equation}
The sum is locally finite and the coefficients sum to at most one.
The remaining weight may be assigned to zero. Thus $k$ is smooth
and satisfies the cap. Outside all collars, the first box containing
$x$ supplies the entire command.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}
\draw[fill=linkblue!12,draw=linkblue,thick] (0,0)--(2.55,1.68)--(5.1,0)--(2.55,-1.68)--cycle;
\draw[fill=white,draw=linkblue,thin] ({2.55/7},0)--(2.55,1.44)--({5.1-2.55/7},0)--(2.55,-1.44)--cycle;
\draw[very thick,->] (-.28,.31) .. controls (1.4,.67) and (2.5,.26) .. (3.45,.1) .. controls (4.1,0) and (4.82,.15) .. (5.42,.27);
\draw[deepteal,thick,->] (1.84,-.22)--(2.93,.04);
\draw[deepteal,thick,->] (1.84,-.22)--(2.93,-.48);
\draw[deepteal,thick,->] (1.84,-.22)--(2.93,-.22);
\node[deepteal] at (2.6,-.8) {velocities};
\node[linkblue,anchor=east] (lab) at (1.05,1.25) {collar};
\draw[linkblue,->] (lab.east) -- (1.72,1);
\node at (2.58,.94) {$B_i$};
\draw[black!80,thick,->] (4.32,-1.57)--++(.56,.85)
      node[right,inner sep=1pt] {$\nabla\ell^{(i)}$};
\end{scope}
\begin{scope}[shift={(6.8,0)}]
\node at (2.48,1.38) {$\alpha_1=\alpha_2=1/2,\quad a_2=2a_1$};
\draw[fill=deepteal!22,draw=deepteal,thick] (0,.36) rectangle (1.65,.94);
\draw[fill=burnt!10,draw=burnt,thick,dashed] (1.65,.36) rectangle (4.95,.94);
\node at (.825,.65) {$v_1\ (1/3)$};
\node at (3.3,.65) {$v_2\ (2/3)$};
\node at (2.475,.04) {fraction of the spatial period};
\draw[fill=deepteal!22,draw=deepteal,thick] (0,-1.04) rectangle (2.475,-.46);
\draw[fill=burnt!10,draw=burnt,thick,dashed] (2.475,-1.04) rectangle (4.95,-.46);
\node at (1.2375,-.75) {$v_1\ (1/2)$};
\node at (3.7125,-.75) {$v_2\ (1/2)$};
\node at (2.475,-1.38) {fraction of the crossing time};
\end{scope}
\end{tikzpicture}
\caption{A transverse box and a crossing path (schematic, left),
with spatial and time fractions at frozen speeds before
smoothing (right).}\label{fig:boxes}
\end{figure}

\step{Step 3. Uniform estimates along paths.}
Fix $j$ and consider trajectories in $K_j$ for time at most $T_j$.
Their speeds are bounded by a common constant, since the admissible
graph over $K_j$ is contained in a compact set. Only finitely many
boxes meet $K_j$. Divide time into a bounded number of intervals so
short that whenever a path visits one of these boxes during an
interval it stays in the corresponding $N_i$ throughout that interval.
This follows from the positive distances of the box closures to the
complements of $N_i$.

On such an interval every defining coordinate of a visited box
increases at speed at least $\sigma_i$ by \eqref{eq:increase}.
The visit to the box is one interval, and the visit to its inner box
is also one interval. Each of the $2n$ face strips takes at most
$\tau_i/\sigma_i$ units of time to cross. The time in the
collar is thus at most $2n\tau_i/\sigma_i$. In particular the
number of pieces obtained by
cutting at all outer and inner faces is bounded by a constant $N_j'$
independent of the widths and periods. This is the reason for using
transverse faces in Figure~\ref{fig:boxes}.

On each piece choose $y=z_i,w=w_i$ for the first box containing the
path there. At division points choose any containing box. On the
collars the integrand in \eqref{eq:integrals} is bounded, independently
of widths and periods, by local boundedness and finiteness. Choose
the widths so that its integral in norm on their union is below
$\eps_j/3$. On the remaining pieces apply \eqref{eq:piece} and
\eqref{eq:budget}, taking
$2\delta_i\|S_i\|_\infty<\eps_j/(3(1+N_j'))$ for every relevant $i$.
Cutting down to any subinterval increases neither the total
length nor the number of pieces. The choices are simultaneous
for all $j$, since each closed box meets only finitely many tests.
This proves \eqref{eq:integrals}.
\end{proof}

\subsection{From approximation to stabilization}
We record the compactness argument that permits vanishing margins
of attraction as the initial states approach zero. It will also give
existence for the scalar comparison equation.

\begin{lemma}\label{lem:compact}
Let $\cH$ be upper semicontinuous with nonempty compact convex values
in $\R^n$. Suppose equi-Lipschitz paths $x_i$ in a compact subset of
its domain converge uniformly to $x$ on a compact time interval.
Suppose $|y_i-x_i|\to0$ uniformly, $w_i(t)\in\cH(y_i(t))$ almost
everywhere, and
\[
 \sup_{a\le b}\left|x_i(b)-x_i(a)-\int_a^b w_i(t)\dd t\right|\longrightarrow0
\]
for integrable $w_i$. Then $x$ solves $\dot x\in\cH(x)$.
Local solutions exist from every point of an open domain and can be
continued as long as they stay in a compact subset.
\end{lemma}

\begin{proof}
At a differentiability time $t$ of $x$, for each $\delta>0$ and
all large $i$ the values of $w_i$ almost everywhere on a fixed short
interval $[t,t+h]$ lie in $\cH(x(t))+\overline B_\delta(0)$, by
upper semicontinuity. This closed convex set contains their averages
and, on passing to the limit in the integral estimate,
$(x(t+h)-x(t))/h$. Letting $h$ and then $\delta$ tend to zero
gives $\dot x(t)\in\cH(x(t))$.
For existence, take Euler polygons on a closed ball inside the domain,
with any velocity in $\cH$ at the left endpoint of each mesh interval.
A common bound on the velocities gives a common positive time of stay.
A uniformly converging subsequence exists by compactness, and the
first assertion applies with $y_i$ given by the left endpoints.
A finite terminal time in a compact set gives a limit by the same
speed bound, so the solution extends. An explicit time dependence
is handled by appending the equation $\dot t=1$.
\end{proof}

\begin{proof}[Proof of \thm{thm:realize}]
\step{(1) $\Rightarrow$ (2).}
Take the singleton closed-loop field for $\cH$. The argument following
\eqref{eq:balls} gives \eqref{eq:contact}. For a continuous field with
forward uniqueness, solutions depend continuously on initial data over
compact intervals of existence. Indeed one can apply compactness up
to exit from a compact neighborhood of a reference arc. Every limit
agrees with the arc by uniqueness, which excludes early exit.
Attraction is uniform on a sufficiently small closed ball. For each
target radius use stability to choose a smaller ball from which
solutions remain inside that radius. Each starting point enters the
smaller ball at some finite time, as do all nearby starts at the same
time. A finite subcover gives a uniform bound. This yields $T_j$,
and stability gives $b_j\to0$. Under the exponential estimate we can
take
\begin{equation}\label{eq:exp-times}
          b_j=M r_j,\qquad T_j=T=\lambda^{-1}\log(2M/q_0).
\end{equation}

\step{(2) $\Rightarrow$ (3).}
Discard finitely many outer levels so that the compact sets
$K_j=\{r_{j+1}\le |x|\le 2b_j\}$ lie in $D$. They are locally finite
since $b_j\to0$. For a path starting with $r_{j+1}<|x(0)|\le r_j$, stop at the first
hit of either boundary of $K_j$ or at $T_j$, whichever comes first.
We claim that sufficiently small $\eps_j$ in \lem{lem:integrals} with
$L=f$, $H=\cH$ ensures a hit of the inner boundary by $T_j$.

Otherwise take failing stopped paths with tolerances tending to zero.
They have a common speed bound on $K_j$. On passing to a subsequence
the stopping times tend to $t_*\le T_j$ and the paths, extended
constantly after stopping, converge uniformly. The limit solves the
inclusion before $t_*$ by \lem{lem:compact}, hence up to $t_*$ by
continuity. It stays in $K_j$. If the stops are on the outer boundary,
the limit reaches $2b_j$ before visiting $r_{j+1}/2$. Otherwise
$t_*=T_j$ and the limit has still not visited $r_{j+1}/2$. Both
contradict Definition~\ref{def:entrance}, using continuation if
needed. This proves the claim.

Apply \lem{lem:integrals} once with all these tolerances. Starting at
any sufficiently small positive radius, successive hits now give
stability since $\sup_{i\ge j}2b_i\to0$, and convergence since each
finite list of hits takes finite time. The cap gives continuity at zero
on setting $k(0)=0$. A solution reaching zero, including by an
accumulation of hitting times, can be continued there. No solution
can leave zero, since a departure to a fixed positive radius would
pass through arbitrarily small positive radii in contradiction with
the stability bounds just proved. Off zero the field is locally
Lipschitz, so solutions are unique forward. Confinement in the domain
gives forward existence.

If $b_j\le B r_j$ and $T_j\le T$, an initial radius in
$(r_{j+1},r_j]$ yields
\[
 |x(t)|\le 2B r_j q_0^{\lfloor t/T\rfloor}
 \le 2Bq_0^{-2}\exp\!\left(-\frac{\log(1/q_0)}{T}t\right)|x(0)|.
\]
With \eqref{eq:exp-times} the rate tends to $\lambda$ as $q_0\downarrow0$.
This last choice applies to any comparison inclusion with the
asserted exponential bound, since its paths can be continued until
the required hit.

\step{(3) $\Rightarrow$ (1).}
The constructed law is in the class of (1).
\end{proof}

\subsection{A pointwise Lyapunov inequality}
The separation hypothesis also gives an ordinary feedback version
of a criterion usually associated with relaxed controls
\cite{Artstein}. The command we construct need not decrease the
given Lyapunov function at every point.

\begin{cor}\label{cor:clf}
Under \eqref{eq:sep}, local asymptotic stabilization in either
feedback class of \thm{thm:realize} is equivalent to existence
of a positive definite $C^1$ function $\cV$ near zero satisfying
\begin{equation}\label{eq:clf}
        m(x)=\min_{v\in U_-(x)}\inner{\nabla \cV(x)}{f(x,v)}<0
                               \qquad (x\ne0).
\end{equation}
Here $\cV(0)=0$ and $\cV(x)>0$ for $x\ne0$. The velocity set
$f(x,U_-(x))$ may be nonconvex.
\end{cor}

\begin{proof}
\step{Sufficiency.}
Suppose \eqref{eq:clf} holds. The function $m$ is upper
semicontinuous, since an input in the interior of the left-limit
ball stays feasible nearby, and the zero input is always feasible.
Boundary minimizers can be approached by interior inputs whenever
the ball has positive radius. Set
\[
 \cH(x)=\{v\in\co f(x,U_+(x)):\inner{\nabla \cV(x)}{v}\le m(x)\}.
\]
By the argument following \eqref{eq:sep} the hull has closed
graph and is locally bounded. Upper semicontinuity of $m$
preserves the closed graph on imposing the inequality. The
values of $\cH$ are compact and convex, and a minimizer in
\eqref{eq:clf} supplies a velocity in \eqref{eq:contact}. On any
small sphere $\cV$ has positive minimum,
so sufficiently small starts cannot exit it. On each compact annulus
$\cV$ decreases along inclusion paths at a rate bounded away from
zero by upper semicontinuity of $m$. These two facts give
Definition~\ref{def:entrance}, hence \thm{thm:realize} applies.

\step{Necessity.}
By \thm{thm:realize} we can select a stabilizing field $X$
of class $C^1$ off zero, with flow $\Phi_t$. On a sufficiently
small closed ball in its domain of attraction choose smooth
nonnegative functions $h_j$ supported away from zero, defined on
the whole domain, whose positive sets cover the punctured ball.
Put
\[
                 \cV_j(x)=\int_0^\infty h_j(\Phi_t(x))\dd t .
\]
Each $\cV_j$ vanishes near zero by stability and is $C^1$ on a
neighborhood of the closed ball. Indeed, fix a nonzero start and
stop the integral upon entry into an open neighborhood of zero
from which all trajectories miss the support of $h_j$. A stopping
time can be chosen before any hit of zero and held fixed for nearby
starts by continuous dependence. Up to this time the flow depends
$C^1$ on its initial condition by the variational equation off
zero. Thus $\inner{\nabla \cV_j}{X}=-h_j$, by shifting time in
the integral. Taking positive weights $a_j$ with
$\sum_j a_j\|\cV_j\|_{C^1}<\infty$ on the closed ball gives a positive
definite $\cV=\sum_j a_j \cV_j$ with $\inner{\nabla \cV}{X}<0$ off zero.
Now $X(x)\in f(x,U_-(x))$ by \eqref{eq:balls}, giving \eqref{eq:clf}.
\end{proof}

\subsection{Why the separation hypothesis matters}
The two feedback conventions can give distinct sharp gains even for
a polynomial plant which is continuously stabilizable without the cap.
The distinction here can be seen on one small circle.

\begin{example}\label{ex:winding}
Identify each of $z,u,v$ with a complex number, using the Euclidean
norm on the pair of commands. Consider
\begin{equation}\label{eq:winding}
      \dot z=u^2(|z|^2+v),\qquad |u|^2+|v|^2\le c^2|z|^4.
\end{equation}
Continuous feedback stabilizes exactly for $c>1$. If only the
closed-loop field must be continuous, every $c>0$ works.
\end{example}

\begin{proof}
A continuous planar field $F$ with a locally asymptotically stable
zero and unique forward solutions has winding number one on a small
positively oriented circle about zero. Indeed its flow $\Phi_t$
has $\Phi_t(z)-z\ne0$ there for $t>0$ by attraction. For large $t$
this displacement is homotopic through nonzero maps to $-z$ by
uniform attraction. As $t\downarrow0$, the displacement divided by
$t$ converges uniformly to $F(z)$, which has no zeros there.
Thus the winding numbers agree.

For $c\le1$, the factor $|z|^2+v$ has nonnegative real part. If the
field is nonzero on the circle, this factor has winding number zero
for continuous commands, and $u^2$ has even winding number. For
$c>1$ choose $\delta,\eps>0$ with $\delta^2+(1+\eps)^2\le c^2$.
Writing $r=|z|$, the law
$u=\delta r^2$, $v=-r^2-\eps r z$ gives $\dot z=-\eps\delta^2r^5 z$.

If continuity is required only of the field, for any $c>0$
we may take $v=0$ and
$u=c r^2\sqrt{-z/r}$ off zero, with any fixed choice of square root
and zero command at zero. Then $\dot z=-c^2r^5z$. Both fields are
locally Lipschitz and strictly radially contracting for $r>0$.
The zero command gives zero velocity in \eqref{eq:winding}, so
\eqref{eq:sep} fails.
\end{proof}

\section{A scalar criterion along the direction flow}\label{sec:directions}

We now eliminate the unknown inclusion from \thm{thm:realize} for
systems in which the control can change the speed of the direction
but preserves its oriented orbit. This condition has a simple planar
interpretation. All commands allowed by the cap must rotate the state
in the same sense, and the amount of rotation per unit time is free
to vary.

\subsection{The scalar equation at continuous radii and at jumps}
We first compare radii at equal values of a parameter along
the common directional orbit. Let $p=x/|x|$, $r=|x|$ and $s=\log
r$. Suppose $V$ is a nowhere
zero $C^1$ tangent field on $\sphere^{n-1}$, with flow $\phi_\tau$.
For small $r>0$ and $u\in U_+(rp)$ assume
\begin{equation}\label{eq:polar}
     f(rp,u)=r A(p,r,u)\big(V(p)+h(p,r,u)p\big),\qquad A>0.
\end{equation}
We use $C^1$ coefficients near this graph with $r>0$. They can be
obtained by projecting $f$ onto $V$ and $p$. In the plane take
$V(p)=Jp$ with $J$ rotation by $\pi/2$, reversing the orientation of
coordinates if needed. In that case $A$ is the angular speed.
In higher dimensions \eqref{eq:polar} is a restriction on the
tangential projection of the plant. Examples occur on every odd
sphere, with complex multiplication by $i$ giving one choice of $V$.

For a physical trajectory away from zero the change of time
$\dd\tau=A\dd t$ gives
\begin{equation}\label{eq:angular}
         p(\tau)=\phi_\tau p(0),\qquad
         \frac{ds}{d\tau}=h(p,e^s,u).
\end{equation}
All changes of time below are made on compact annuli before taking
limits. Define
\begin{equation}\label{eq:gh}
  g_{\rm lo}(p,s)=\min_{u\in U_+(e^s p)} h(p,e^s,u),\qquad
  g_{\rm hi}(p,s)=\min_{u\in U_-(e^s p)} h(p,e^s,u).
\end{equation}
The minimum over $U_+$ is at most the minimum over $U_-$. For a fixed initial
direction $p$ consider
\begin{equation}\label{eq:scalar}
  S'\in[g_{\rm lo}(\phi_\tau p,S),g_{\rm hi}(\phi_\tau p,S)],
       \qquad S(0)=s .
\end{equation}
We denote its solution by $S(\tau,p,s)$, up to exit from the domain.
At a continuous radius the interval reduces to one number.

\begin{lemma}\label{lem:order}
Equation \eqref{eq:scalar} has a unique forward solution, continuous
in the initial data on compact intervals of existence. Its value is
nondecreasing in $s$. For any physical path obeying
\eqref{eq:angular} under the cap, with the same initial direction and
log radius at least $s$,
\begin{equation}\label{eq:order}
                S(\tau,p,s)\le \log r(\tau)
\end{equation}
as long as both paths are defined off zero.
\end{lemma}

\begin{proof}
The lower endpoint is lower semicontinuous by compactness of the
right-limit balls and their closed graph. For the upper endpoint,
approximate a minimizer by a value strictly inside the left-limit
ball, or use zero if its radius is zero. Such a value stays feasible
nearby. This proves upper semicontinuity of the upper endpoint.
Existence follows from \lem{lem:compact}.

For $s_1>s_2$ in a compact log-radius interval, a control minimizing
at the lower endpoint for $s_2$ belongs to the left-limit ball at
$s_1$, by monotonicity of $d$. It remains admissible in the
right-limit balls between them. A bound $L$ on the derivative in
log radius therefore gives
\begin{equation}\label{eq:osl}
     g_{\rm hi}(p,s_1)-g_{\rm lo}(p,s_2)\le L(s_1-s_2).
\end{equation}
If $Z$ is another solution or the log radius of a physical path,
$Z'\ge g_{\rm lo}(\phi_\tau p,Z)$. The positive part of $S-Z$
has derivative at most $L(S-Z)_+$ almost everywhere. Integration
gives comparison and uniqueness. Continuous dependence follows
from \lem{lem:compact} on a compact neighborhood of the reference
arc, with the equation for $p$ adjoined, and uniqueness of every
subsequential limit.
\end{proof}

\subsection{The entrance test and the planar return}
By \lem{lem:order} it suffices to test the outer radius at each
scale. The comparison equation requires only the two values
in \eqref{eq:gh}, even if minimizers jump or are nonunique.

\begin{theorem}\label{thm:scalar}
Suppose \eqref{eq:polar} holds. Local asymptotic stabilization under
$d$ is possible if and only if, for some $r_j=q_0^jr_0$ with
$0<q_0<1$, there exist $b_j\to0$ and $L_j<\infty$ such that for
every $p$
\begin{equation}\label{eq:entrances}
 \exp S(\tau,p,\log r_j)\ \text{reaches }r_{j+1}/2
 \ \text{by }\tau=L_j,\quad
 \exp S(\tau,p,\log r_j)\le b_j
 \ \text{up to that hit}.
\end{equation}
If $0<a_0\le A\le a_1<\infty$ uniformly, local exponential
stabilization is equivalent to \eqref{eq:entrances} with bounded
$L_j$ and $b_j/r_j$. If $\sup\{|f(rp,u)|/r:|p|=1,\ u\in U_+(rp)\}\to0$ as
$r\downarrow0$, exponential stabilization is impossible. The equivalences hold for either feedback convention.
\end{theorem}

\begin{proof}
\step{Necessity.}
Suppose a stabilizing closed loop exists. By the
uniformity argument in \thm{thm:realize} the physical trajectories
starting at $r_j$ reach $r_{j+1}/2$ in uniformly bounded time for
each $j$, with excursion at most $b_j\to0$. The resulting angular
times are bounded by the physical time bound times the maximum of
$A$ over the corresponding compact annulus and right-limit balls.
By \eqref{eq:order} the comparison solution must reach the target
at least as early in angular time. It cannot cease to exist before
the hit while confined to this annulus. With an exponential estimate
and $A\le a_1$, \eqref{eq:exp-times} gives the uniform bounds.

\step{Sufficiency.}
Let $A_-(x)$ and $A_+(x)$ be the minimum and maximum of
$A$ over $U_+(x)$, respectively. On the punctured ball define
\begin{equation}\label{eq:polarH}
 \cH(rp)=\{r a(V(p)+g p): A_-(rp)\le a\le A_+(rp),\
         g_{\rm lo}(p,s)\le g\le g_{\rm hi}(p,s)\}.
\end{equation}
This set is convex. In the coordinates $(a,ag)$ the inequalities
are linear since $a>0$. It is compact and upper semicontinuous by
the endpoint properties and compactness of the right-limit graph
over compact sets. A minimizing command for $g_{\rm hi}$ gives
\eqref{eq:contact}. Moreover, $\inner{V(p)}{f(rp,u)}>0$ for all
admissible $u$, giving \eqref{eq:sep}.

Every solution of \eqref{eq:polarH} reparametrizes to
\eqref{eq:scalar} by the positive speed $a$ read from its tangential
component. By \lem{lem:order}, starts in $[r_{j+1},r_j]$ reach the
same lower level by $L_j$ without exceeding $b_j$. Physical time is
at most $L_j$ divided by the positive minimum of $A_-$ on the
annulus $[r_{j+1}/2,b_j]$. Thus \thm{thm:realize} applies, also
in its exponential version when $A\ge a_0$ and the bounds are
uniform in scale.

\step{The obstruction for $|f|=o(r)$.}
If $|f|/r\to0$ uniformly, then for every $\lambda>0$ we have
$\dot r\ge-\lambda r/2$ sufficiently near zero. A nonzero
solution staying there satisfies $r(t)\ge e^{-\lambda t/2}r(0)$,
incompatible with rate $\lambda$ for any finite overshoot.
\end{proof}

A bounded $h$ guarantees that finite amounts of angular time cannot
change the radius by an unbounded factor. In the plane this gives a
single scalar return test, including when $d$ has jumps.

\begin{cor}\label{cor:turn}
In the plane let $V(p)=Jp$ and $|h|\le B$. Fix any unit vector $p_0$
and write
\begin{equation}\label{eq:return}
       P(r)=\exp S(2\pi,p_0,\log r),\qquad
       D(r)=\log(P(r)/r).
\end{equation}
Asymptotic stabilization is equivalent to $D(r)<0$ for every sufficiently
small $r>0$. If $0<a_0\le A\le a_1<\infty$, exponential stabilization
is equivalent to $P^N(r)\le\gamma r$ for some integer $N\ge1$,
$0<\gamma<1$, and all sufficiently small $r>0$. Here $P^N$ denotes
iteration.
\end{cor}

\begin{proof}
A turn changes the radius by a factor between $e^{-2\pi B}$ and
$e^{2\pi B}$. Hence $P$ is defined near zero and is continuous and
nondecreasing by \lem{lem:order}.

\step{Necessity.}
If $P(r)\ge r$ at arbitrarily
small radii then the iterates from such radii cannot decrease below
their starting radius while they stay small. A stable attracting
physical path would bound the iterates from above by
\eqref{eq:order}. It has unbounded angular time, since bounded
angular time would keep the radius bounded away from zero. This is
a contradiction. Under an exponential estimate and the uniform
speed bounds, the time for $N$ turns is at least $2\pi N/a_1$.
Comparison gives $P^N(r)\le M\exp(-2\pi N\lambda/a_1)r$,
and the factor is strictly below one for large $N$.

\step{Sufficiency.}
If $P(r)<r$ near zero, iteration from any such radius decreases to
zero by continuity. From any initial phase, the first passage to
$p_0$ costs at most one turn. After this passage all return radii
are bounded above by the iterates starting at $e^{2\pi B}r$.
This gives \eqref{eq:entrances} with $b_j=e^{4\pi B}r_j$ and
finite times for each $j$. For the exponential claim assume
$P^N(r)\le\gamma r$. A block of $N$ turns costs at most a
factor $e^{2\pi NB}$ in radius and ends at a radius at most
$\gamma$ times its starting value. After the first
passage to $p_0$, any fixed number $k$ of blocks with
$\gamma^k e^{2\pi B}\le q_0/2$ suffices at every scale.
Thus \thm{thm:scalar} applies with uniform bounds.
\end{proof}

For continuous $d$ the solution used in \eqref{eq:return} is
obtained by writing $p(\theta)=(\cos\theta,\sin\theta)$ and solving
\begin{equation}\label{eq:preview}
    \frac{d\log r}{d\theta}=
    \min_{|u|\le d(r)}
       \frac{\inner{p(\theta)}{f(rp(\theta),u)}}
            {\inner{Jp(\theta)}{f(rp(\theta),u)}}.
\end{equation}
With jumps, the
interval in \eqref{eq:scalar} can include zero even though every
individual radius admits strict inward motion.

\begin{example}\label{ex:jumps}
Let $\dot x=Jx+(|x|^2-u)x$ in the plane. For $a_j=2^{-j}$ set
$d(r)=a_{j-1}^2$ on $[a_j,a_{j-1})$, $j\ge1$, and $d(0)=0$.
At each positive radius $u=d(r)$ points strictly inward in the radial
component. But at $r=a_j$ the upper endpoint in \eqref{eq:scalar}
is zero, so the constant radius solves the comparison equation there.
No stabilizer exists. Replacing each plateau by
$(1+\delta_j)a_{j-1}^2$, where $\delta_j>0$ tends monotonically to
zero, makes $g_{\rm hi}<0$ everywhere. The return then contracts
strictly. No uniform positive margin in the factors $1+\delta_j$ is
required.
\end{example}

\subsection{An optimal feedback with no continuous pointwise optimizer}
Even for a continuous power cap, the local choices in
\eqref{eq:clf} can be incompatible on one circle. The return
test allows a controlled loss during transitions between them.

\begin{example}\label{ex:split}
For $x,u\in\R^2$, $a>0$, $\delta\in\{-1,0,1\}$, consider
\begin{equation}\label{eq:split}
 \begin{gathered}
    \dot x=(1+u_1^4+u_2^4)
       \big[Jx+(a r^4-x_1^2u_1^4-x_2^2u_2^4+\delta r^6)x\big],
           \qquad |u|\le c\sqrt r .
 \end{gathered}
\end{equation}
The largest feasible power exponent is $1/2$. The infimal
coefficient satisfies $c_*^4=a/(1/2+1/\pi)$, and is attained
exactly for $\delta=-1$. For $2a<c^4<4a$, \eqref{eq:clf} holds
with $\cV(x)=|x|^2$, but no continuous command can even keep
$\dot{\cV}\le0$ everywhere near zero.
\end{example}

\begin{proof}
\step{Minimization and the critical cap.}
At $x_1^2=x_2^2=r^2/2>0$ the log drift in physical time is
$A(a r^4+\delta r^6-r^2(A-1)/2)$ with angular speed
$A=1+u_1^4+u_2^4$. For $c>0$ this is a strictly concave
quadratic graph on a nondegenerate interval of speeds, so the
velocity set is nonconvex. In angular time the common factor
cancels. For $z=u/(c\sqrt r)$ the maximum of
$z_1^4\cos^2\theta+z_2^4\sin^2\theta$ on $|z|\le1$ is
$m(\theta)=\max(\cos^2\theta,\sin^2\theta)$, since
$z_1^4+z_2^4\le1$. Its mean is $\bar m=1/2+1/\pi$.
For the minimizing radius in \eqref{eq:preview},
\[
            \frac{d r^{-4}}{d\theta}
                     =4(c^4m(\theta)-a)-4\delta r^2 .
\]
The sign of the change over a turn is the sign of $c^4\bar m-a$
when this is nonzero and the start is small. At equality the sign
is that of $-\delta$, including zero. An increase in $r^{-4}$
means contraction, so \corol{cor:turn} proves the threshold.
Any larger exponent gives outward drift for all small states,
and a smaller exponent permits any fixed coefficient here.

\step{A continuous command.}
For a direct law take $\chi$ smooth with values in $[0,1]$,
zero on $(-\infty,0]$ and one on $[1,\infty)$. Use
$z=(\chi(D/r^3),\chi(-D/r^3))$ with $D=\cos(2\theta)$.
At most one component is nonzero. From initial radius $s$ one has
$r=s(1+O(s^4))$ on a turn by the log drift bound $O(r^4)$.
The loss in the derivative of $r^{-4}$ is bounded and supported
where $|D|\le 2s^3$ for small $s$. This set has length $O(s^3)$
since all zeros are simple. Thus the change of $r^{-4}$ for this law is
$8\pi(c^4\bar m-a)-8\pi\delta s^2+O(s^3)$, positive in each
feasible case for small $s$. The same return argument gives
stability and attraction. The field is $O(r)$ and smooth off zero.

\step{Pointwise obstructions.}
Since $m\ge1/2$, we have \eqref{eq:clf} when $c^4>2a$.
If $c^4<4a$, nonpositive radial drift requires $|z_1|>|z_2|$
on the first positive axis and the opposite inequality on the
second, for small radii. At a crossing of the two magnitudes,
each fourth power is at most $1/4$ and the radial drift is
positive. The case $c=0$ gives strictly outward radial drift
near zero.

At the attained coefficient $c=c_*$, $\delta=-1$, even the
optimal drift is outward near a diagonal since $c_*^4<2a$.
To test pointwise minimization, write
$S_\theta(z)=z_1^4\cos^2\theta+z_2^4\sin^2\theta$. At equal
magnitudes $S_\theta(z)\le1/4$, whereas $m(\theta)\ge1/2$.
On the first positive axis $|z_1|\le|z_2|$ likewise gives
$S_\theta(z)\le1/4$, and on the second the reversed inequality
gives the same bound. Thus an angular minimizer must switch
the larger component without a tie. This excludes a continuous
choice. The same gaps apply for small $r$ in physical time, since
uniformly for $|z|\le1$,
\[
  r^{-4}\frac{d\log r}{dt}
   =(1+u_1^4+u_2^4)(a-c_*^4 S_\theta(z)-r^2)
   =a-c_*^4 S_\theta(z)+O(r^2).
\]
\end{proof}

\section{Directional growth at a critical gain}\label{sec:averages}

For a power cap the two minima in \eqref{eq:gh} often have a common
limit as the radius tends to zero. Its largest long-time average
determines the answer away from zero average. At zero average one
can need information about long transients, even when the first
correction is strictly dissipative in every direction.

\subsection{Strict average inequalities}
We first isolate the contribution of the limiting drift over
one long interval, uniformly in the direction at its start.
For a continuous function $g$ on the sphere let
\begin{equation}\label{eq:average}
 I_g(T,p)=\int_0^T g(\phi_\tau p)\dd\tau,\qquad
 \beta(g)=\inf_{T>0}\frac{1}{T}\max_p I_g(T,p).
\end{equation}
The infimum equals the limit as $T\to\infty$. Indeed the maximum
is subadditive in $T$, so division of $T$ into blocks of any fixed
length and a bounded remainder gives the upper limit inequality.
The lower limit inequality follows from the infimum.

\begin{prop}\label{prop:mean}
Assume \eqref{eq:polar} with bounded $h$ and suppose both extrema in
\eqref{eq:gh} at $s=\log r$ tend to $g(p)$ uniformly as $r\downarrow0$.
If $\beta(g)<0$ there is asymptotic stabilization. If $\beta(g)>0$
there is none. For $0<a_0\le A\le a_1<\infty$ there is exponential
stabilization exactly when $\beta(g)<0$. When both extrema equal $g$
at every small radius, $\beta(g)<0$ is also necessary for asymptotic
stabilization, irrespective of the speed.
\end{prop}

\begin{proof}
\step{Negative average.}
If $\beta(g)<0$, choose a block with maximum mean at most
$-2\delta<0$. Summing the blocks and bounding the remainder gives
$I_g(T,p)\le C-2\delta T$ for some $C,\delta>0$. Where
$g_{\rm hi}\le g+\delta$, the comparison solution satisfies
$S(T,p,s)\le s+C-\delta T$. A start sufficiently far below the
upper edge of this range stays in it. Thus \eqref{eq:entrances}
holds uniformly in scale.

\step{Positive average.}
If $0<\delta<\beta(g)$, there is a direction $p$ with
$I_g(T,p)\ge\delta T$ for all $T\ge0$. To see this, choose maximizers
for lengths $N\to\infty$ and start each segment anew at a minimum
of the cumulative integral of $g-\delta$ on $[0,N]$. The remaining
length tends to infinity since the remaining integral is at least
$(\beta(g)-\delta)N$ and $g$ is bounded. Any limit of these new
starting directions has the required property. At small radii every
physical path from $p$ has log growth at least $\delta T/2$ in
angular time while it stays small, since $g_{\rm lo}\ge g-\delta/2$.
Bounded $h$ precludes convergence to zero in bounded angular time.

\step{Necessity for exponential stabilization.}
With $A\le a_1$, a physical exponential estimate and
\eqref{eq:order} give
$S(T,p,s)-s\le\log M-\lambda T/a_1$. For each fixed $T$, letting
$s\to-\infty$ gives this inequality for $I_g(T,p)$ by uniform
convergence. Hence $\beta(g)<0$.

\step{Radius-independent minima.}
If the extrema equal $g$, log growth for the comparison
solution is exactly $I_g$. From \eqref{eq:entrances} at any one
level, each direction has a segment of length at most $L_j$ and
integral $\log(q_0/2)<0$. Concatenating such segments gives a uniform
negative average. Indeed each segment also has a positive lower
length bound by boundedness of $g$, and the unfinished segment costs
at most $L_j\|g\|_\infty$. Thus
$\beta(g)\le \log(q_0/2)/L_j<0$.
\end{proof}

For example, in \eqref{eq:polar} one may have
$A=r^{\ell-1} A_0(p,v)$ and $h=h_0(p,v)$ for $u=r^\alpha v$,
$|v|\le c$, $\alpha>0$, $\ell\ge1$, with $A_0>0$ and both functions
continuous. Then
\begin{equation}\label{eq:homogeneous}
     \beta\!\left(p\mapsto\min_{|v|\le c}h_0(p,v)\right)<0
\end{equation}
is exact. The left side is continuous and nonincreasing in $c$ on
any interval of validity, since $\beta$ is $1$-Lipschitz in the
uniform norm. Thus if the infimum of feasible coefficients is
positive and interior to the interval, it is not attained.
For $\ell>1$ the physical speed is $O(r^\ell)$,
so exponential stabilization is impossible under this cap.

\subsection{A past integral when the correction is dissipative}
At zero average, suppose the best drift is reduced by an amount
comparable to a fixed power of the radius. The inverse power of the
radius then satisfies two linear inequalities, as in the Bernoulli
substitution for a nonautonomous logistic equation (see, for example,
\cite{NK} for positive coefficients). To obtain estimates
uniform in the starting direction it is useful to hold the terminal
direction fixed.

\begin{theorem}\label{thm:past}
Under \eqref{eq:polar} with bounded $h$, suppose for small $r$ that
\begin{equation}\label{eq:correction}
 g(p)-C r^\eta\le g_{\rm lo}(p,\log r)
       \le g_{\rm hi}(p,\log r)\le g(p)-c_0 r^\eta,
      \qquad 0<c_0\le C,\quad \eta>0,
\end{equation}
where $g$ is continuous. Asymptotic stabilization is possible
precisely when, for every $p$,
\begin{equation}\label{eq:past}
 \int_0^\infty E_p(t)\dd t=\infty,\qquad
 E_p(t)=\exp\!\left(-\eta\int_{-t}^0 g(\phi_\sigma p)\dd\sigma\right).
\end{equation}
If one of these integrals is finite, no admissible closed loop
is even Lyapunov stable.
\end{theorem}

\begin{proof}
Put $Y=\exp(-\eta S)$ along \eqref{eq:scalar}. With the prime denoting
angular time differentiation,
\[
       \eta c_0\le Y'+\eta g(\phi_\tau p_{\rm in})Y\le\eta C .
\]
For terminal direction $p=\phi_T p_{\rm in}$, the factor carrying
a contribution at $\tau$ to time $T$ is $E_p(T-\tau)$.
Integrating the two inequalities gives
\begin{equation}\label{eq:variation}
  \eta c_0\int_0^T E_p(t)\dd t
    \le Y(T)-E_p(T)Y(0)\le \eta C\int_0^T E_p(t)\dd t.
\end{equation}

\step{Sufficiency.}
If \eqref{eq:past} holds, the partial integrals tend to infinity
uniformly. For each desired bound the open sets of directions on
which it has been exceeded increase with $T$ and cover the sphere.
The lower estimate in \eqref{eq:variation} thus guarantees an
arbitrarily small radius after a uniform angular time, as long as
the trajectory stays in the range of \eqref{eq:correction}.
To justify this restriction, first choose the time for a target
strictly inside that range. Before that time use bounded $h$ and
sufficiently small initial radii to prevent exit. At later times
the lower estimate excludes a first exit. Repeating the argument
for any smaller target gives stability and uniform attraction in
angular time, hence \eqref{eq:entrances}.

\step{Necessity.}
Fix a terminal direction $p$ with
$J_p=\int_0^\infty E_p(t)\dd t<\infty$. There are
$T_i\to\infty$ with $E_p(T_i)\to0$. For any physical path the upper
bound of \eqref{eq:variation} still holds with $Y=r^{-\eta}$,
because its log drift is at least $g-Cr^\eta$. Start at direction
$\phi_{-T_i}p$ and radius $E_p(T_i)^{1/(2\eta)}$. Under Lyapunov
stability these paths would remain arbitrarily small for large $i$
and would reach angular time $T_i$. Indeed at bounded angular time
bounded $h$ gives a positive lower radius bound for each path, and
then $A$ is bounded below on its compact annulus. But
\[
                  r(T_i)^{-\eta}\le E_p(T_i)^{1/2}+\eta C J_p .
\]
The radii at these angular times are bounded away from zero
although the initial radii tend to zero. This contradicts
Lyapunov stability.
\end{proof}

\subsection{A polynomial family with identical limiting averages}
The following family illustrates why the quantifier over terminal
directions in \eqref{eq:past} matters. We vary $\mu$ with the other
parameters fixed. At the critical gain all limiting averages vanish
and the optimal radial correction $-r^{2b}$ is unchanged.

\begin{example}\label{ex:four}
Write $x=(z_1,z_2)\in\C^2$, $R=|x|^2$, $y=|z_1|^2/R$ for $x\ne0$.
Take integers $L\ge2$, $b,q\ge1$, constants $a>0$, $\mu\ge0$, and
one real input. Consider
\begin{equation}\label{eq:four}
 \dot x=R^L\left(ix+\tfrac12\big(y(1-y)z_1,-y^2 z_2\big)
          +\big(a+\mu y(1-y)-R^b\big)x\right)-u^q x.
\end{equation}
The right side extends polynomially since $L\ge2$.
For $d(r)=c r^{2L/q}$ the infimal coefficient is $a^{1/q}$.
It is attained exactly when
\begin{equation}\label{eq:fourtest}
                         2b\mu\le1.
\end{equation}
The exponent $2L/q$ is the largest feasible power exponent with
some positive coefficient. No cap tending to zero permits exponential
stabilization.
\end{example}

\begin{proof}
The first two vector terms inside the parentheses in \eqref{eq:four}
are tangent to the sphere after division by $r$. Their sum never
vanishes, since the first is orthogonal to the second in the real
inner product. The angular clock has speed $R^L$, and differentiation
in that clock gives
\begin{equation}\label{eq:y}
           y'=y^2(1-y),\qquad
           \min (\log r)'=a-c^q+\mu y(1-y)-r^{2b}.
\end{equation}
The minimum is attained by $u=c r^{2L/q}$. For an interior orbit
\[
    \int_0^T y(1-y)\dd\tau=\log\frac{y(T)}{y(0)}
              \le\log(1+T),
\]
since $(1/y)'=-(1-y)$ and $y(T)\le1$. The endpoints have zero
integral. Thus the leading average is $a-c^q$ uniformly, giving
the strict alternatives by \propos{prop:mean}. At $c^q=a$,
$E_p(t)=(y(-t)/y(0))^{2b\mu}$ for $0<y(0)<1$. The identity for
$1/y$ bounds $1/y(-t)-1/y(0)$ between $(1-y(0))t$ and $t$.
At either endpoint $E_p=1$. Consequently \eqref{eq:past} holds
exactly under \eqref{eq:fourtest}. The minimizing law itself then
stabilizes, by \eqref{eq:variation}, and gives a polynomial field.

For a larger power exponent the leading average is $a$, and a
smaller one permits a law with $c^q>a$ at exponent $2L/q$.
For any vanishing cap, $|f|/r=O(r^{2L}+d(r)^q)\to0$.

In fact the minimizing law at $c^q=a$ gives convergence from each
fixed initial point even if \eqref{eq:fourtest} fails. For $y(0)>0$
the total forward integral of $\mu y(1-y)$ is bounded by
$\mu\log(1/y(0))$. Thus the radius stays bounded along this orbit
and \eqref{eq:variation} gives $Y(T)\ge 2bT\,y(0)^{2b\mu}$.
At $y(0)=0$ the log drift is $-r^{2b}$. These paths exist for all
angular times and bounded radius gives unbounded physical time.
The bound depending on $y(0)$ cannot replace Lyapunov stability.
\end{proof}

\section{Attaining a prescribed exponential rate}\label{sec:rates}

The objective $|x(t)|\le M e^{-\lambda t}|x(0)|$ with a specified
$\lambda>0$ depends on how much physical time a traversal takes.
In angular time the derivative of $\log r+\lambda t$ is
$h+\lambda/A$. Even the minimizing command can change when $\lambda$
changes.

Assume throughout this section that \eqref{eq:polar} holds with
$0<a_0\le A\le a_1$ and $|h|\le B$. For $\lambda>0$ define
$G_{\lambda,\rm lo}$ and $G_{\lambda,\rm hi}$ by \eqref{eq:gh}
with $h$ replaced by $h+\lambda/A$ and argument $r$ in place of
$s=\log r$. Thus the lower value uses $U_+$.
A continuous nonnegative nondecreasing function $e$ with $e(0)=0$
will be called a Dini modulus here if
\begin{equation}\label{eq:dini}
                    \int_0^{r_*} e(r)\,\frac{dr}{r}<\infty
\end{equation}
for some $r_*>0$.

\begin{theorem}\label{thm:rate}
Suppose there is a continuous $g_\lambda$ on the sphere such that,
uniformly in $p$ as $r\downarrow0$,
\begin{equation}\label{eq:rate-hypotheses}
 g_\lambda(p)-o(1)\le G_{\lambda,\rm lo}(p,r)
 \le G_{\lambda,\rm hi}(p,r)\le g_\lambda(p)+e(r)
\end{equation}
with a Dini modulus $e$. Rate $\lambda$ with some finite overshoot
$M$ is attainable under the cap if and only if
\begin{equation}\label{eq:bounded}
                K=\sup_{|p|=1,\,T\ge0} I_{g_\lambda}(T,p)<\infty .
\end{equation}
Necessity holds for continuous closed-loop fields with unique
forward solutions. Sufficiency holds with a continuous static
command smooth off zero and unique forward solutions.
\end{theorem}

\begin{proof}
\step{Necessity.}
For a trajectory starting at $r_0p$, write $\tau(t)$ for angular time.
On a fixed angular interval $[0,T]$, $r\le r_0 e^{BT}$. Thus the lower
bound in \eqref{eq:rate-hypotheses} gives, at $\tau(t)=T$,
\[
  I_{g_\lambda}(T,p)-o(1)\le \log(r(t)/r_0)+\lambda t\le\log M
\]
as $r_0\downarrow0$. This proves necessity for each $T,p$ with the
same bound.

\step{Sufficiency.}
We use \lem{lem:integrals} to make the excess over
the upper bound in \eqref{eq:rate-hypotheses} summable in physical
time. On the capped graph set
\begin{equation}\label{eq:cost}
  L(x,u)=\big(Ah+\lambda-A(g_\lambda(p)+e(r))\big)_+ .
\end{equation}
By \eqref{eq:rate-hypotheses}, zero belongs to $L(x,U_-(x))$, so
$H(x)=\{0\}$ suffices in the lemma. The separation condition
follows from $\inner{V(p)}{f(rp,u)}=rA|V(p)|^2>0$.
With $C=a_1 B$, take a sufficiently
small $R_0>0$, $R_i=2^{-i}R_0$, and use the compact sets
\[
          K_i=\{e^{-C}R_{i+1}\le |x|\le e^C R_i\},
          \qquad T_i=1,\qquad \eps_i=R_i .
\]
Since $|d\log r/dt|\le C$, on a unit interval starting with
$r(j)\in(R_{i+1},R_i]$ the trajectory stays in $K_i$ and
$\int_j^{j+1} L\dd t< R_i\le 2r(j)$. The same estimate holds for partial
intervals. The term $A g_\lambda(p)$ integrates in physical
time to $I_{g_\lambda}(\tau(t),p(0))$, bounded by $K$ over the
whole interval. We sum only the errors over the unit intervals.
As long as all integer starts through $t$ are at most $R_0$,
\eqref{eq:cost} gives
\begin{equation}\label{eq:bootstrap}
 \log\frac{r(t)}{r(0)}+\lambda t
       \le K+\sum_{j=0}^{\lfloor t\rfloor}
                  \big(2r(j)+a_1 e(e^C r(j))\big).
\end{equation}
The sum over $j\ge0$ of
$2z e^{-\lambda j}+a_1 e(e^C z e^{-\lambda j})$ tends to zero
as $z\downarrow0$. For the second term this follows by comparing
the tail with $a_1\lambda^{-1}\int_0^{e^C z}e(r)\dd r/r$.

Choose the initial radius small enough that
$z=e^{K+1}r(0)\le R_0$ and this sum is less than one. Induction
gives $r(t)\le z e^{-\lambda t}$. Indeed, given the
bound through time $j$, use \eqref{eq:bootstrap} on $[j,j+1)$ and
continuity at $j+1$. This proves the claimed rate with overshoot $e^{K+1}$.
The bound also gives continuation. The command is smooth off
zero and extends continuously by the cap, and the linear speed
bound ensures forward uniqueness at zero.
\end{proof}

For $d(r)=c r^\alpha$ suppose $A(p,r,r^\alpha v)$ and
$h(p,r,r^\alpha v)$ have continuous limits $A_0(p,v)$ and
$h_0(p,v)$, with uniform errors $O(r^\eta)$, $\eta>0$, on $|v|\le c$.
Then \eqref{eq:rate-hypotheses} holds with
\begin{equation}\label{eq:leading-rate}
    g_\lambda(p)=\min_{|v|\le c}
             \big(h_0(p,v)+\lambda/A_0(p,v)\big).
\end{equation}
If $\beta(g_0)<0$, the supremal exponential rate is the unique
positive zero of $\lambda\mapsto\beta(g_\lambda)$. Indeed, an
increase $\Delta>0$ in $\lambda$ increases the latter function by
between $\Delta/a_1$ and $\Delta/a_0$. A strictly negative average
gives \eqref{eq:bounded} by division into blocks, and a positive
one excludes it. At the zero, \eqref{eq:bounded} decides attainment.
On a periodic orbit of zero mean the integral is bounded uniformly
in the starting phase. Condition \eqref{eq:bounded} requires a bound
uniform over all directions.

\section{Gains that allow stops and reversals}\label{sec:reversals}

In the plane a large enough command may stop the angle or even
reverse its motion. Dividing by the angular speed of an arbitrary
trajectory then ceases to be legitimate. We give a criterion in
terms of the leading velocities under the cap. It is exact at every
positive prescribed rate, even in the presence of higher order terms.
At zero rate we will need a further test in certain critical cases.

\subsection{Two tests on the leading velocities}
We separate motion at a fixed angle from motion through a
full turn. To identify the velocities available in the limit,
let $\alpha,\eta,q>0$ and $\ell\ge1$. Assume, uniformly for bounded
$z\in\R^m$, that
\begin{equation}\label{eq:principals}
 r^{-\ell} f(rp(\theta),r^\alpha z)
   = F(\theta)+G(\theta)Q(z)+O(r^\eta).
\end{equation}
Here $F$ and the matrix $G$ are $C^1$ and periodic. The continuous
map $Q$ is positively homogeneous of degree $q$. Assume that the image
$K$ of the closed unit ball under $Q$ is convex and that
$Q$ has a continuous right inverse $S$ from $K$ to that ball.
This includes linear maps, scalar powers and componentwise squares.
For $d(r)=cr^\alpha$ put $w=c^q$. The leading control
$v=Q(z)$ ranges over $wK$ and has a lift $z=cS(v/w)$ if $w>0$.
At $w=0$ we take $z=0$.

Assume the free field rotates positively, writing
\begin{equation}\label{eq:Ab}
 F(\theta)+G(\theta)v
    = b(\theta,v)p(\theta)+A(\theta,v)Jp(\theta),\qquad
 A(\theta,0)>0 .
\end{equation}
In time $\dd\tau=r^{\ell-1}\dd t$, $\tau(0)=0$, the trajectories
satisfy $\theta'=A+O(r^\eta)$ and $(\log r)'=b+O(r^\eta)$.
For $\lambda>0$ we seek
\begin{equation}\label{eq:scaled-rate}
                r(t)\le M r(0)e^{-\lambda\tau(t)}
\end{equation}
with one $M\ge1$ for all small starts and $t\ge0$.
The bound $|f|\le C r^\ell$ prevents finite-time arrival at zero.
For a nonzero trajectory remaining small, $\tau\to\infty$ since
bounded $\tau$ would bound $\log r$ from below.
For $\ell=1$ we have $\tau=t$. For $\ell>1$ the speed bound
excludes any physical exponential rate.

For a choice of $\lambda\ge0$ define $B=b+\lambda$. A stationary
direction for the leading system has $A=0$, regardless of $B$.
We use the following tests, in the spirit of the angular optimization
for planar matrix families in \cite[(2.11), (2.14)--(2.17), (3.1)--(3.2)]{ZP}.

\begin{definition}\label{def:stops}
A sense $\sigma\in\{1,-1\}$ is available if at every $\theta$
some $v\in wK$ has $\sigma A(\theta,v)>0$. The \emph{weak test}
at $(w,\lambda)$ succeeds if one of the following holds.
\begin{enumerate}
\item Some $(\theta,v)$, $v\in wK$, satisfies $A=0$ and $B\le0$.
\item In the absence of such a pair, some available $\sigma$ satisfies
\begin{equation}\label{eq:senses}
 J_\sigma=\int_0^{2\pi}m_\sigma(\theta)\dd\theta\le0,\qquad
 m_\sigma(\theta)=
     \inf_{\substack{v\in wK\\\sigma A(\theta,v)>0}}
                   \frac{B(\theta,v)}{\sigma A(\theta,v)}.
\end{equation}
\end{enumerate}
The \emph{strict test} uses $B<0$ and $J_\sigma<0$ in place of the
weak inequalities, again testing the integral only if the first
alternative fails.
\end{definition}

The distinction between the two tests arises because zero mean
shifted growth can give \eqref{eq:scaled-rate} with a bounded
overshoot, while zero mean growth alone may give no attraction.

\begin{theorem}\label{thm:senses}
Under \eqref{eq:principals}--\eqref{eq:Ab} with the hypotheses on $Q,K,S$
and the cap $cr^\alpha$, the following statements hold.
\begin{enumerate}
\item For $\lambda>0$, \eqref{eq:scaled-rate} is attainable precisely
when the weak test at $(w,\lambda)$ succeeds.
\item At $\lambda=0$ the strict test suffices for asymptotic
stabilization and the weak test is necessary. The strict test is
equivalent to the existence of some positive rate in
\eqref{eq:scaled-rate}.
\item If the remainder in \eqref{eq:principals} vanishes, or equals
$+r^\eta p(\theta)$, asymptotic stabilization is equivalent to the
strict test at zero. If it equals $-r^\eta p(\theta)$, asymptotic
stabilization is equivalent to the weak test at zero.
\end{enumerate}
These statements hold for both feedback conventions. In (1) and
for a strict test in (2) the command can be smooth off zero.
\end{theorem}

\subsection{A periodic obstruction to inward motion}
To prove necessity we will integrate an inequality valid also on
parts of a trajectory traversed in the opposite sense.

\begin{lemma}\label{lem:slopes}
If $B>0$ wherever $A=0$, every available $m_\sigma$ is continuous
and the infimum defining it is attained with $\sigma A$ uniformly bounded away
from zero. For every admissible pair,
\begin{equation}\label{eq:support}
                  B\ge m_\sigma(\theta)\sigma A,
\end{equation}
with strict inequality for $\sigma A\le0$. If the weak test fails
there is a $2\pi$-periodic $C^1$ function $P$ and a $\delta>0$ with
\begin{equation}\label{eq:potential}
           B(\theta,v)-P'(\theta)A(\theta,v)\ge\delta
            \quad\text{for all }\theta,\ v\in wK .
\end{equation}
If only $B\ge0$ at $A=0$ is assumed, the integrals in
\eqref{eq:senses} still exist, possibly with value $-\infty$.
\end{lemma}

\begin{proof}
By compactness, availability gives a positive lower bound for
$\max_v\sigma A$ and hence a uniform upper bound for the infimum
of the quotient. When $B>0$ on $A=0$, the quotient tends uniformly
to $+\infty$ as $\sigma A\downarrow0$ wherever such speeds occur.
This proves the speed margin. Convergence of subsequences of
minimizers and testing a fixed minimizer at nearby angles prove
continuity. These arguments are uniform under small constant
changes of $B$.

For $\sigma A<0$, let $(A_*,B_*)$ be the values at a
minimizing control with $\sigma A_*>0$. Mix the two controls
in the convex set $wK$ to obtain zero speed. By affinity the
corresponding value of $B$ satisfies
\[
 \frac{\sigma A_* B-\sigma A B_*}{\sigma A_*-\sigma A}>0 .
\]
Since $B_*=m_\sigma\sigma A_*$, this gives the strict
inequality in \eqref{eq:support}. At $A=0$ it holds by
hypothesis.

When $B\ge0$ at $A=0$, the minima for $B+\eps$
decrease as $\eps\downarrow0$ to the infima for $B$, by testing
each admissible positive speed. Monotone convergence after subtraction
from a common upper bound proves the integral assertion.

To construct $P$ when the weak test fails, decrease $B$ to $B-\rho$ with
$\rho>0$ small enough that positivity at zero speed and positivity
of every available integral persist. Denote the new slopes by
$\widetilde m_\sigma$. The positive sense is always available.
If both senses are available, $\widetilde m_+$ and
$-\widetilde m_-$ have integrals of opposite signs. Take for $P'$
a constant convex combination with zero integral. By
\eqref{eq:support} this gives \eqref{eq:potential} with
$\delta=\rho$.

Otherwise there is $\theta_0$ at which all $A\ge0$. With $d_0$
the circular distance to $\theta_0$, we have $(-A)_+\le C d_0$
uniformly. Choose
\[
       P'=\widetilde m_+-\frac{c_\eps}{\eps+d_0},
              \qquad \int_0^{2\pi}P'\dd\theta=0.
\]
Then $c_\eps>0$ tends to zero since $\int(\eps+d_0)^{-1}\dd\theta$
diverges. In fact
\[
 B-P'A\ge \rho+\frac{c_\eps A}{\eps+d_0}
        \ge \rho-Cc_\eps .
\]
Thus $\delta=\rho/2$ works for small $\eps$.
In both cases integration gives the required periodic $P$.
\end{proof}

\subsection{Realizing the limiting rate}
At a stationary direction the remainder of \eqref{eq:principals} can
destroy invariance of the ray. We use a curve depending on $r$ to
bound the total forward advance of the angle.

\begin{proof}[Proof of \thm{thm:senses}]
\step{(1) Positive rate.}
If the weak test fails then, by \lem{lem:slopes}, for small $r$
\[
        \big(\log r+\lambda\tau-P(\theta)\big)'\ge\delta/2 .
\]
An estimate \eqref{eq:scaled-rate} from a sufficiently small
nonzero initial point would keep $r$ small forever. The inequality
contradicts that estimate since $P$ is bounded and $\tau$ is unbounded.

For sufficiency, we construct a continuous effective control
$v(r,\theta)\in wK$. After lifting it we can smooth the normalized
command $z$ on the punctured ball so that $|z|\le c$ and the resulting
error in $Q(z)$ is at most $r^\eta$. Indeed, by uniform continuity
of $Q$ on the command ball, one can prescribe a sufficiently small
approximation tolerance on each compact annulus. Take a locally
finite smooth partition of unity subordinate to neighborhoods on
which the oscillation of the lift is below the applicable tolerances.
An average of sampled values stays in the ball and has the desired
accuracy. The resulting $u=r^\alpha z$ extends continuously by
zero. The field is locally Lipschitz off zero and $O(r^\ell)$ at
zero, so forward solutions are unique.

In both alternatives we shall obtain, up to first exit from a
fixed small ball, an inequality
\begin{equation}\label{eq:rate2}
      \log(r/r(0))+\lambda\tau
                  \le C_0+C_1\int_0^\tau r(s)^\xi\dd s
\end{equation}
with $\xi>0$ and $C_0,C_1\ge0$ independent of the initial point.
It implies \eqref{eq:scaled-rate} with $M=e^{C_0+1}$. Indeed, up
to the first equality $r=M r(0)e^{-\lambda\tau}$ the last term is
at most $C_1(Mr(0))^\xi/(\lambda\xi)<1$ for small initial radii.
This excludes equality and exit, and gives continuation.

\step{Case 1. A stationary direction.}
Suppose $A(\theta_*,v_*)=0$, $B(\theta_*,v_*)\le0$.
Let $d_*$ denote circular distance to $\theta_*$. For sufficiently
large $N$, the law
\begin{equation}\label{eq:kink}
             v_0(\theta)=(1-N d_*)_+v_*
\end{equation}
satisfies $A(\theta,v_0)\ge c_0d_*$ for some $c_0>0$.
Indeed, $A(\theta,v_*)\ge-L d_*$, whereas $\min_\theta
A(\theta,0)>0$, and $A$ is affine in $v$. By Lipschitz continuity
$B(\theta,v_0)\le C A(\theta,v_0)$ for some $C\ge0$.

Choose $0<\xi<\eta$ so that
\[
       D_*=\partial_\theta A(\theta_*,v_*)-\xi b(\theta_*,v_*)\ne0,
             \qquad \epsilon_*=-\sgn D_* .
\]
This is possible since $b(\theta_*,v_*)\le-\lambda<0$.
Replace $d_*$ in \eqref{eq:kink} by $(d_*-2r^\xi)_+$.
The change in $v$ is $O(r^\xi)$, and after smoothing we still have
\begin{equation}\label{eq:nearstop}
              (\log r)'+\lambda\le C\theta'+O(r^\xi).
\end{equation}
On each lifted graph $\theta=\theta_*+2\pi j+\epsilon_* r^\xi$,
$j\in\mathbb Z$, the effective control after smoothing is
$v_*+O(r^\eta)$. There
\[
  \big(\theta-\theta_*-2\pi j-\epsilon_* r^\xi\big)'
       =\epsilon_* D_* r^\xi+o(r^\xi)<0 .
\]
No path crosses such a graph upwards. The first graph above the
starting angle bounds $\theta(\tau)-\theta(0)$ by $2\pi+2$ for
$r<1$. Integration of \eqref{eq:nearstop} proves \eqref{eq:rate2}.

\step{Case 2. A full turn.}
In the absence of a stationary pair with $B\le0$, choose an
available $\sigma$ with $J_\sigma\le0$. By
\lem{lem:slopes} we may choose a continuous effective control with
$\sigma A\ge c_1>0$ and $0\le B-m_\sigma\sigma A\le r^\eta$.
For this, take a smooth partition on the punctured ball and average
locally constant minimizing controls sampled at the centers of the
neighborhoods. Both inequalities hold locally with half the speed
margin and the indicated tolerance by continuity, and pass to
convex combinations by affinity. After lifting and smoothing,
$\sigma\theta'\ge c_1/2$ and
\[
              (\log r)'+\lambda\le m_\sigma(\theta)\sigma\theta'
                                                +O(r^\eta).
\]
Each full turn contributes $J_\sigma\le0$ to the integral of the
first term, and a partial turn contributes at most
$2\pi\|m_\sigma\|_\infty$. This proves \eqref{eq:rate2} with
$\xi=\eta$.

\step{(2) Strict and weak tests at zero rate.}
The obstruction \eqref{eq:potential} for $\lambda=0$ excludes
asymptotic stability when the weak test fails. A strict stationary
inequality persists on adding a small positive constant to $b$.
For a strict integral with no strict stationary inequality,
$b\ge0$ at $A=0$. The monotone limit in \lem{lem:slopes}
then gives the same conclusion. Thus a strict test implies a positive
rate by (1). Conversely, a weak test at $\lambda>0$ implies a
strict test at zero. A stationary inequality improves strictly,
and in the integral alternative each quotient decreases by at least
$\lambda/\max |A|$. If a strict stationary inequality holds
at zero, the first alternative already suffices.

\step{(3) Exact, outward and inward radial remainders.}
If the strict test fails at zero, then for each $\eps>0$ the weak
test fails with $B=b+\eps$, by the same quotient comparison.
Take $P_\eps$ from \lem{lem:slopes}. For $0<\eps\le1$ its derivative
is bounded above uniformly by testing $v=0$ in \eqref{eq:potential}.
Periodicity therefore bounds its oscillation by a common constant
$C_2$. With no remainder or with the outward radial remainder,
\[
               \log(r/r(0))\ge -C_2-\eps\tau .
\]
Letting $\eps\downarrow0$ at fixed $\tau$ excludes convergence
of any small nonzero trajectory staying in the ball.

For the inward remainder, necessity of the weak test follows
from (2). Suppose it succeeds at zero.
At a stationary direction use \eqref{eq:kink} without modifying it,
and lift it exactly. The effective field is locally Lipschitz off
zero, since only $Q(z)$ enters the field. The ray $\theta_*$ is
invariant, so the net advance is at most $2\pi$. In the integral
alternative take the smooth effective law from Case~2 with
tolerance $r^\eta/2$ and lift exactly. In both cases the same
integration now gives
\[
             \log(r/r(0))\le C_3-\tfrac12\int_0^\tau r(s)^\eta\dd s.
\]
This proves stability. If the integral diverges, then $r\to0$.
If it converges, bounded $(\log r)'$ implies $r\to0$ as well,
since each visit above a fixed positive radius costs a fixed
positive amount of integral on the next unit interval.
\end{proof}

\subsection{The asymptotic boundary in the absence of a stationary optimum}
The leading test may give $J_\sigma=0$ with $b>0$ at every
$A=0$. We can then recover a scalar return test using the full
plant, even when some controls reverse the direction. Write
\[
        r^{-\ell} f(rp,r^\alpha z)=b_r(\theta,z)p+A_r(\theta,z)Jp .
\]
The subscript denotes the actual radius.

\begin{prop}\label{prop:reverse-return}
Suppose \eqref{eq:principals}--\eqref{eq:Ab} hold as in
\thm{thm:senses}, $b>0$ wherever $A=0$, and $J_\sigma=0$ for
some available sense at $\lambda=0$. Put
\begin{equation}\label{eq:rev-return}
 M_r(\theta)=\inf_{\substack{|z|\le c\\ \sigma A_r(\theta,z)>0}}
                 \frac{b_r(\theta,z)}{\sigma A_r(\theta,z)},
 \qquad \frac{d\log r}{d\varphi}=M_r(\sigma\varphi),\qquad r(0)=s .
\end{equation}
Asymptotic stabilization under $cr^\alpha$ is possible if and only if
$r(2\pi)<s$ for all small $s>0$. A continuous command smooth off
zero suffices.
\end{prop}

\begin{proof}
As in \lem{lem:slopes}, the minimum has a uniform speed margin for
small $r$, and $M_r\to m_\sigma$ uniformly, by compactness and
\eqref{eq:principals}. On positive compact annuli $M_r$ is locally
Lipschitz in $(r,\theta)$. Indeed, a minimizer remains a competitor
nearby with at least half the speed margin, where the derivatives
of the quotient are bounded. By strictness in \eqref{eq:support}
there exists $\gamma>0$ such that for all sufficiently small $r$,
\begin{equation}\label{eq:revineq}
 b_r(\theta,z)\ge (M_r(\theta)-\delta)\sigma A_r(\theta,z)
          \quad (|z|\le c,\ 0\le\delta\le\gamma).
\end{equation}
For $\sigma A_r>0$ this follows from the infimum. Otherwise the
residual at $\delta=0$ is bounded away from zero by compactness
and the strict leading inequality. The leading velocity sets are
convex and exclude zero, so \eqref{eq:sep} holds for small $r$.

\step{Sufficiency.}
If the return contracts, take $\cH$ to be the convex hull of
the physical velocities attaining the minimum in \eqref{eq:rev-return}.
It is upper semicontinuous with compact convex values, by the
speed margin and continuity of the minimum. It satisfies
\eqref{eq:contact}. The equality
$b_r=M_r(\theta)\sigma A_r$ and the positive speed margin
persist under convex combinations of the velocities at fixed
$(r,\theta)$. All solutions therefore obey \eqref{eq:rev-return}
in the increasing angle $\varphi=\sigma\theta$. The bounded
quotient and the positive minimum speed on each compact annulus
give the entrance condition by the iteration argument of
\corol{cor:turn}. Apply \thm{thm:realize}.

\step{Necessity.}
Suppose $r(2\pi)\ge s$ along a sequence $s\downarrow0$.
Subtract a constant $\delta\in[0,\gamma]$ from the right side
of the scalar equation. At $\delta=\gamma$ the log displacement
tends to $J_\sigma-2\pi\gamma<0$ by uniform convergence and the
bounded change of $\log r$ over a turn. Thus for each sufficiently
small $s$ of the sequence there is a $\delta$ giving a periodic
log radius $L(\varphi)$ with $L(0)=\log s$, by continuous dependence.
On this graph \eqref{eq:revineq} gives
$(\log r-L(\sigma\theta))'\ge0$ for every command. Crossing into
the interior is impossible. In a compact collar the derivative
is bounded below by $-C|\log r-L(\sigma\theta)|$, by comparing
at fixed $z$ and using the uniform local Lipschitz bounds on
$b_r,A_r$. Integrating the resulting inequality for the negative
part proves the assertion. The bounded change of $\log r$ over a turn implies that
these closed curves shrink to zero with $s$. Thus there are
arbitrarily small starts from which attraction is impossible.
\end{proof}

\subsection{The sharp coefficient at an analytic unstable focus}
A planar linearization with nonreal eigenvalues and positive real
part gives a distinguished gain exponent. In this case the strict
and weak tests differ at exactly one positive coefficient.

\begin{theorem}\label{thm:focus}
Let $f$ be real analytic with $D_x f(0,0)=T$ having eigenvalues
$a\pm i\omega$, $a,\omega>0$. Suppose
$f(0,u)=Q(u)+O(|u|^{q+1})$ where $Q\ne0$ is homogeneous of degree
$q\ge1$ with the convexity and lifting properties in
\sect{sec:reversals}. Orient the plane so $\det(p,Tp)>0$.
Apply Definition~\ref{def:stops} with $F=Tp$, $G=I$.
For every $\lambda\ge0$ there is a finite $w_\lambda>0$ such that
the weak test succeeds exactly for $w\ge w_\lambda$, the strict
test exactly for $w>w_\lambda$.

The largest feasible power exponent is $1/q$ for asymptotic
stabilization and for every prescribed exponential rate. At this
exponent, with $w=c^q$, rate $\lambda>0$ is attainable exactly for
$w\ge w_\lambda$. Some exponential rate is attainable exactly for
$w>w_0$. Asymptotic stabilization has infimal coefficient
$w_0^{1/q}$. At equality \propos{prop:reverse-return} decides it
if there is no weak stationary inequality. For the exact plant
$Tx+Q(u)$ equality is excluded, and adding $-|x|^{2j}x$ gives
attainment for every integer $j\ge1$.
\end{theorem}

\begin{proof}
We locate the least successful gain for the weak test and
show that it is the infimum for the strict test.

\step{Step 1. A minimum for the weak test.}
Taylor expansion gives \eqref{eq:principals} with $\ell=1$,
$\alpha=\eta=1/q$. At $w=0$ there is only the positive sense and
its integral is $2\pi(a+\lambda)/\omega>0$. Indeed the real
linear flow of $T+\lambda I$ is conjugate to a rotation at
frequency $\omega$ times scalar dilation at rate $a+\lambda$.
A full turn takes $2\pi/\omega$.
Write $T_\lambda=T+\lambda I$. For any nonzero $v\in K$ and
$p=-T_\lambda^{-1}v/|T_\lambda^{-1}v|$, the control
$v/|T_\lambda^{-1}v|$ cancels $T_\lambda p$, giving a weak
stationary inequality at finite $w$.
Failure of the weak test is open in $w$ because
\eqref{eq:potential} remains strict for nearby $w$ and excludes
both alternatives by integration or evaluation at $A=0$.
The successful set increases with $w$, by inclusion of control
sets. Hence it has a positive minimum $w_\lambda$.

\step{Step 2. Openness of the strict test at positive $w$.}
In the integral case, $J_\sigma$ remains negative when we add
a small $\eps>0$ to $B$. As in Case~2 of \thm{thm:senses},
averaging local minimizing controls with a partition on the
circle gives a continuous law with a speed margin and strictly
negative integral of $B/(\sigma A)$. Both properties persist under
a small reduction of the controls by a common factor. If instead
there is a strict stationary inequality, multiply \eqref{eq:kink} by
$1-\eps$. Its angular speed is positive, bounded above near
$\theta_*$ by $C(d_*+\eps)$, and $B$ stays strictly negative
there. Outside this neighborhood the speeds are bounded below.
Thus the integral of $B/A$ for this law tends to $-\infty$ as
$\eps\downarrow0$. This again proves strict success at slightly
smaller $w$.

\step{Step 3. Strict success above $w_\lambda$.}
At $w_\lambda$ the strict test fails by Step~2. At a weak
stationary inequality with equality, the
control is $v_*=-T_\lambda p_*$. For $p$ rotated slightly
positively from $p_*$ take
\[
 v=t v_*,\qquad t=\frac{\det(p,T_\lambda p)}{\det(p,T_\lambda p_*)}
 \longrightarrow 1,\qquad
 T_\lambda p+v=
 \frac{\det(T_\lambda p,T_\lambda p_*)}{\det(p,T_\lambda p_*)}\,p .
\]
The denominator is positive and the numerator of the radial
coefficient is negative since $\det T_\lambda>0$. This control
is feasible under any prescribed enlargement for $p$ sufficiently
close to $p_*$.

Otherwise $B>0$ at $A=0$, and some integral is zero.
At each angle the quotient for a minimizing $v$ is a ratio of
affine functions along the line $t v$. In the positive sense
it improves strictly on the free quotient on a nonempty open
arc, since the free integral is positive. Hence increasing $t$
slightly above one strictly improves it on that arc.
In the negative sense the line from zero to a minimizing $v$
crosses $A=0$ at a point with $B>0$. On the negative-speed
side $B/(-A)$ decreases strictly with $t$, being a constant
plus a positive multiple of $1/(-A)$. In either case the enlarged
minimum decreases strictly on an arc while it cannot increase
elsewhere. If a strict stationary inequality appears, it already
suffices. This proves the asserted thresholds.

Since $\ell=1$, the rate in \thm{thm:senses} is a physical
rate. Parts (1) and (2) of that theorem give the rate and
infimal gain assertions. At $w=w_0$, absence of a weak
stationary inequality implies $b>0$ at $A=0$ and $J_\sigma=0$
for an available sense. Thus \propos{prop:reverse-return}
applies. For the two specified remainders use part (3) of
\thm{thm:senses}. For $\alpha>1/q$ and $c>0$ we have
$cr^\alpha=o(r^{1/q})$. The cap eventually lies below every fixed
positive balanced cap and hence cannot work. For $0<\alpha<1/q$
and $c>0$, the cap $cr^\alpha$ eventually dominates each fixed
balanced cap.
\end{proof}

\section{A change of regularity at the optimal gain}\label{sec:osc}

The two alternatives in Definition~\ref{def:stops} can require
different regularity of an optimal command. For a single input
we can locate the transition exactly. Consider
\begin{equation}\label{eq:osc}
        \dot x=(aI+\omega J)x+e_1u^q,\qquad |u|\le c|x|^{1/q},
        \qquad a,\omega>0,\quad e_1=(1,0),
\end{equation}
where $q$ is a positive odd integer. For $\lambda\ge0$ put
$k=a+\lambda$, $R=\sqrt{k^2+\omega^2}$ and $w=c^q$.
In the notation of \eqref{eq:Ab}, with scalar $v=u^q/r$,
\[
          A=\omega-v\sin\theta,\qquad B=k+v\cos\theta .
\]

\subsection{Computing the least gain}
The negative sense is unavailable at $\theta=0$. To compute the
positive-sense integral, for $0\le w<R$ put
\begin{equation}\label{eq:switch}
 \begin{aligned}
 D(\theta)&=\omega\cos\theta+k\sin\theta,&
 v_*(\theta)&=-w\sgn D(\theta),\\
 m_w(\theta)&=\frac{k+v_*\cos\theta}{\omega-v_*\sin\theta},&
 H(w)&=\int_0^{2\pi}m_w(\theta)\dd\theta .
 \end{aligned}
\end{equation}
We take $\sgn 0=0$.

\begin{prop}\label{prop:osc}
For \eqref{eq:osc} the thresholds in \thm{thm:focus} are
\begin{equation}\label{eq:root}
       w_\lambda=
       \begin{cases}
       \text{the unique zero of }H\text{ in }(0,R),&k<\omega,\\
       R,& k\ge\omega .
       \end{cases}
\end{equation}
Thus asymptotic stabilization and existence of some exponential
rate are each equivalent to $c^q>w_0$. For $\lambda>0$,
rate $\lambda$ is attainable exactly when $c^q\ge w_\lambda$.
\end{prop}

\begin{proof}
At $A=0$ the conditions $v\sin\theta=\omega$ and
$v\cos\theta\le-k$ require $|v|\ge R$, with equality possible.
For $w<R$, $A_*=\omega-v_*\sin\theta\ge\omega(1-w/R)$.
Indeed, on $D>0$ one has $\sin\theta\ge-\omega/R$ and the other
arc follows by symmetry. For all $|v|\le w$,
\begin{equation}\label{eq:residual}
      E(\theta,v):=B-m_w(\theta)A
             =\frac{D(\theta)(v-v_*(\theta))}{A_*}\ge0 .
\end{equation}
At the zeros of $D$ every velocity has $A>0$ and the quotient
is independent of $v$. Hence $m_w$ is continuous and equals the
positive-sense minimum. The integral $H$ is continuous and strictly
decreasing since increasing $w$ strictly improves the quotient
where $D\ne0$. Also $H(0)=2\pi k/\omega$.

Let $\theta=\arctan(k/\omega)-\pi/2+t$ and $z=w/R$. For
$0<t<\pi$ we have
\begin{equation}\label{eq:half}
 m_w=\frac{k(1-z\cos t)-\omega z\sin t}
            {\omega(1-z\cos t)+k z\sin t},
\end{equation}
with the same expression on the next half-turn by periodicity.
This is between $-\omega/k$ and $k/\omega$. At $z=1$ it equals
\[
           -2\frac{d}{dt}
             \log\big(\omega\sin(t/2)+k\cos(t/2)\big).
\]
Thus $H(R-)=4\log(k/\omega)$ by dominated convergence, proving
\eqref{eq:root}. The conclusions follow from \thm{thm:focus}.
\end{proof}

One instance with a change of angular sign available to the controller
has $\omega=1$, $k=3/4$ and $w_\lambda=\sqrt5/2>1$. To verify the
value, let $U(t)=\omega(1-z\cos t)+kz\sin t$. The numerator of
\eqref{eq:half} is $k-U'(t)$. With $y=\tan(t/2)$ we obtain
\begin{equation}\label{eq:quadrature}
 \frac{H(w)}4=k\int_0^\infty
    \frac{\dd y}{\omega(1+z)y^2+2kzy+\omega(1-z)}
                 -\operatorname{arctanh}z .
\end{equation}
For $w>\omega$ the integral equals
$\operatorname{arctanh}(d/(kz))/d$ with $d=\sqrt{w^2-\omega^2}$,
by partial fractions. At the stated parameters $z=2/\sqrt5$,
$d=1/2$. Writing $g=(1+\sqrt5)/2$ gives
$\operatorname{arctanh}(d/(kz))=2\log g$ and
$\operatorname{arctanh}z=3\log g$, hence $H(w)=0$.

\subsection{Regularity at equality}
When $k<\omega$, the two extreme controls minimize the quotient
on adjacent arcs. A continuous command can approximate this
choice by using transition zones that shrink with the radius.
We measure Hölder or Lipschitz regularity by a two-point estimate
throughout a neighborhood of zero.

\begin{theorem}\label{thm:regularity}
Let $\lambda>0$ and $w=w_\lambda$ in \eqref{eq:osc}.
If $k\ge\omega$, rate $\lambda$ is attained with a locally
$1/q$-Hölder command and a locally Lipschitz closed-loop field.
If $k<\omega$, rate $\lambda$ is attainable with a command
smooth off zero and locally Hölder of any given order below
$1/q$. It is unattainable with a locally $1/q$-Hölder command
or a locally Lipschitz closed-loop field.
\end{theorem}

\begin{proof}
\step{Stationary optimum, $k\ge\omega$.}
We use \eqref{eq:kink} at a cancelling direction.
The leading system is exact. Its ray is invariant and
$B\le C A$, so $\log(r/r(0))+\lambda t\le2\pi C$.
The map $x\mapsto r v_0(\theta)$ is Lipschitz. Indeed the angular
function is Lipschitz and bounded, and the smaller of two radii
times the distance of the unit directions is at most twice the
distance of the states. Taking the signed $q$th root gives the
stated regularity.

\step{Rotating optimum, $k<\omega$. Construction.}
Write $\alpha=1/q$ and fix a desired order $0<\nu<\alpha$.
Choose $\xi>0$ so small that $\nu\le\alpha/(1+\xi)$.
Let $\chi$ be smooth, odd, nondecreasing
and equal to $\sgn$ outside $(-1,1)$. Set
\begin{equation}\label{eq:saturation}
       u=-w^{1/q} r^{1/q}\chi\big(D(\theta)/r^\xi\big).
\end{equation}
The effective control lies between $0$ and $v_*$, hence has the
same positive speed margin. By \eqref{eq:residual}, $E\le C r^\xi$.
Since $H(w)=0$, $m_w$ has a bounded periodic primitive $P$ and
every admissible trajectory satisfies
\begin{equation}\label{eq:integratedE}
 \log(r/r(0))+\lambda t
       = P(\theta(t))-P(\theta(0))+\int_0^t E(\theta(s),v(s))\dd s .
\end{equation}
The estimate \eqref{eq:rate2} proves the asserted rate for
\eqref{eq:saturation}. The gradient of the command is
$O(r^{\alpha-1-\xi})$, since $\chi'(D/r^\xi)$ vanishes for
$|D|>r^\xi$. For two states of maximum
radius $r$ and separation $d_0\ge r^{1+\xi}$ the size bound
gives a difference $O(d_0^{\alpha/(1+\xi)})$. If $d_0<r^{1+\xi}$
their segment stays at comparable radii near zero. The gradient
bound times $d_0$ gives the same estimate since
\[
 d_0 r^{\alpha-1-\xi}
 =d_0^{\alpha/(1+\xi)}
   (d_0/r^{1+\xi})^{1-\alpha/(1+\xi)} .
\]
This proves the two-point bound of order $\nu$.

\step{Rotating optimum, $k<\omega$. Obstruction.}
On each trajectory satisfying the rate estimate
the nonnegative residual $E$ is integrable by \eqref{eq:integratedE}.
The angular speed is positive on the compact zero set of $E$,
including all velocities at $D=0$. Consequently there are constants
$C_4,\delta>0$ with
\begin{equation}\label{eq:res-speed}
                    A+C_4 E\ge\delta
\end{equation}
everywhere. Suppose either of the two stronger regularity conditions
holds. Then $v(t)$ is uniformly continuous on any such nonzero
trajectory. Indeed, on intervals $[t,t+1]$, $r(s)/r(t)$ is bounded
above and away from zero, and $x(s)/r(t)$ is uniformly Lipschitz
in $s$ by \eqref{eq:osc}. An $\alpha$-Hölder command gives a
uniform Hölder bound for $u(x(s))/r(t)^\alpha$ there. A Lipschitz
field gives a uniform Lipschitz bound for $u(x(s))^q/r(t)$ using
the first component of \eqref{eq:osc}. Dividing by the corresponding
radius factor gives uniform continuity of $v$ in either case.

Since $\theta$ has bounded speed, $E$ is uniformly continuous.
A nonnegative integrable uniformly continuous function tends to
zero, by considering disjoint intervals about any sequence of
peaks. Thus eventually $A\ge\delta/2$ by \eqref{eq:res-speed}.
The traces of $v$ on successive full turns, parametrized by
angle from $0$ to $2\pi$, are then equicontinuous. A uniformly
convergent subsequence has a continuous limit with $E=0$
everywhere. This is impossible since \eqref{eq:residual}
requires opposite one-sided values at each zero of $D$.
\end{proof}

\subsection{How far can the cap fall below the critical power?}
A small deficit in the normalized gain can be compatible with the
same rate. The critical integrability condition is identical for a
rotating optimum and a stationary one.

\begin{cor}\label{cor:dini}
Suppose $\lambda>0$ in \eqref{eq:osc}, put $w=w_\lambda$ and
replace the cap by
\[
        d(r)=\big(r(w-e(r))\big)^{1/q},
\]
where $e$ is continuous, nonnegative, nondecreasing and tends to
zero. Assume $d$ is nondecreasing near zero. Rate $\lambda$ is
attainable if and only if \eqref{eq:dini} holds.
\end{cor}

\begin{proof}
If $e$ vanishes at a positive radius, monotonicity gives
$e=0$ at all smaller radii and \thm{thm:regularity} applies.
We may therefore assume $e(r)>0$ for small $r>0$.

\step{Sufficiency.}
Choose a smooth nonnegative density $\zeta$ of integral one
supported inside $(1,2)$. Then $h(r)=\int_1^2 e(tr)\zeta(t)\dd t$
is nondecreasing and smooth for $r>0$ by changing variables to
$tr$, and $e(r)\le h(r)\le e(2r)$.
When $k<\omega$, replace $w^{1/q}$ in \eqref{eq:saturation}
by $(w-h(r))^{1/q}$. By \eqref{eq:residual},
$E\le C(r^\xi+h(r))$. Integration in \eqref{eq:integratedE}
gives \eqref{eq:rate2} with $r^\xi+h(r)$ in the integral.

When $k\ge\omega$, choose a cancelling pair $\theta_*,v_*$ with
$|v_*|=w=R$. Modify \eqref{eq:kink} by taking
\[
 v=(1-h(r)/w)\big(1-N(d_*-2Lh(r))_+\big)_+ v_*,
                   \qquad L>\omega/(wk).
\]
Use the signed $q$th root of $rv$ as the command. The field is
locally Lipschitz off zero and $O(r)$ at zero. The change from
\eqref{eq:kink} is $O(h)$, so $B\le C A+C' h$ with $C,C'\ge0$.
On the graph $\theta=\theta_*+2\pi j-Lh(r)$,
\[
      A=(\omega/w-Lk)h(r)+O(h(r)^2)<0,\qquad
      d(\log r)/dt=-\lambda+O(h(r))<0 ,
\]
since $\partial_\theta A(\theta_*,v_*)=-v_*\cos\theta_*=k$.
The right side of the graph equation is nondecreasing along the
trajectory there, hence no upward crossing is possible.
The net angular advance is bounded, and we obtain
\eqref{eq:rate2} with $h(r)$ in place of $r^\xi$.

Both estimates give the rate by the same first-exit argument.
Indeed up to the first equality $r=M r(0)e^{-\lambda t}$ the
integral of $h$ is at most
$\lambda^{-1}\int_0^{2Mr(0)} e(s)\dd s/s$, which tends to zero.

\step{Necessity.}
We first give an estimate for a constant deficit $\eps>0$.
For some $\beta>0$ and all sufficiently small $\eps$ there are
periodic $C^1$ functions $P_\eps$ with
\begin{equation}\label{eq:perturbed-slopes}
  B-P_\eps' A\ge\beta\eps \quad (|v|\le w-\eps),
        \qquad \|P_\eps-P_0\|_\infty=O(\sqrt\eps)
\end{equation}
for a fixed bounded $P_0$. To construct them, put
$k_\eps=k-\beta\eps$, $R_\eps=(k_\eps^2+\omega^2)^{1/2}$,
$z_\eps=(w-\eps)/R_\eps$ and use \eqref{eq:switch} with
$k_\eps,w-\eps$ in place of $k,w$. Denote the resulting slopes
and integrals by $m_\eps^*,H_\eps^*$.

We claim $H_\eps^*\ge0$ if $\beta$ is sufficiently small.
For $k<\omega$ the integral is smooth in $k,w$ near the root
by \eqref{eq:half}, with strictly negative derivative in $w$.
Indeed the derivative of \eqref{eq:half} in $z$ is
$-R^2\sin t/U(t)^2$. For $k\ge\omega$ we have $w=R$.
Taking $0<\beta<1/2$ gives $1-z_\eps\ge\eps/(2R)$.
Integrating the same derivative over $\pi/4\le t\le3\pi/4$,
where its magnitude is bounded below uniformly, gives
\[
 H_\eps^*\ge 4\log(k_\eps/\omega)+c_1\eps
                 \ge -C_1\beta\eps+c_1\eps
\]
with $c_1>0$ independent of $\beta$. This proves the claim.

Let $\chi_0$ be a smooth periodic density of integral one supported
near $\theta=0$, where every $|v|\le w$ gives $A>0$. Use
$P_\eps'=m_\eps^*-H_\eps^*\chi_0$ and $P_\eps(0)=0$.
The inequality in \eqref{eq:perturbed-slopes} follows from
\eqref{eq:residual} for the shifted parameters. For the convergence
assertion take the corresponding limiting slope, defined off the
two switches by \eqref{eq:switch}, and its integral to define $P_0$
in the same way. The slopes are uniformly bounded by
\eqref{eq:half}. Outside intervals of size $O(\sqrt\eps)$ about
the two limiting switches the sign choice is unchanged since the
switches move by $O(\eps)$. There the denominator in
\eqref{eq:half} is at least $c_2\sqrt\eps$ for some $c_2>0$,
by the sine term. At fixed $\theta$ both numerator and denominator
change by $O(\eps)$, so the quotient changes by $O(\sqrt\eps)$.
This gives the claimed bound by integration, including the
correction with $\chi_0$.

On a small nonzero trajectory satisfying the rate estimate we have
$r(t)\ge r(0)e^{-(a+w)t}$. Thus the deficit is at least
$l(t)=e(r(0)e^{-(a+w)t})$, a nonincreasing function tending to zero.
Divide time into the consecutive intervals where
$\eps<l(t)\le 2\eps$ for dyadic $\eps$. Use
\eqref{eq:perturbed-slopes} on each interval. In the endpoint
terms we can replace $P_\eps$ by $P_0$ at total cost bounded by a
constant times $\sum_\eps\sqrt\eps<\infty$. The remaining endpoints
telescope. Hence
\[
      \log(r(t)/r(0))+\lambda t
          \ge -C_2+\frac{\beta}{2}\int_0^t l(s)\dd s .
\]
The left side is bounded above by $\log M$. Hence
\[
 \frac1{a+w}\int_0^{r(0)} e(s)\,\frac{\dd s}{s}
       =\int_0^\infty l(t)\dd t<\infty ,
\]
as required in \eqref{eq:dini}.
For example $e(r)=|\log r|^{-s}$ with $s>0$ gives a nondecreasing
cap near zero, and the criterion is $s>1$.
\end{proof}

\section{Sharp powers for analytic planar systems}\label{sec:analytic}

For the focus in \thm{thm:focus}, the free return expands
radii by a factor bounded away from one. We turn to systems
for which the uncontrolled return may differ
from the initial radius by a term of arbitrarily high order.
The useful angles for the input may themselves shrink to isolated
directions. We will compute the relevant order from an integral on
the uncontrolled orbit, and decide the exact power boundary by a
convergent expansion of the controlled return.

\subsection{Radial coordinates along the free motion}
We first express radial loss relative to a free orbit and
bound it using the two limits of the cap. Let $F,G_1,\ldots,G_m$
be real analytic planar fields near zero.
Consider
\begin{equation}\label{eq:channels}
       f(x,u)=F(x)+\sum_{j=1}^m u_j^q G_j(x),
       \qquad q\in\mathbb N,\qquad q\ge2\ \text{or}\ m=1.
\end{equation}
Write $p=p(\theta)=(\cos\theta,\sin\theta)$. Suppose, for integers
$\ell\ge1$ and $b\ge0$, that
\begin{equation}\label{eq:jets}
 \begin{aligned}
 F(rp)&=r^\ell\big(a(\theta,r)p+\omega(\theta,r)Jp\big),
                     &\omega(\theta,0)&>0,\\
 G_j(rp)&=r^b\big(a_j(\theta,r)p+\omega_j(\theta,r)Jp\big),
                     &\Delta&=b-\ell ,
 \end{aligned}
\end{equation}
with all coefficients analytic across $r=0$. Thus $b$ can be the
least order of the input fields. We first work under
\begin{equation}\label{eq:smallact}
                 r^\Delta d_+(r)^q\longrightarrow0 .
\end{equation}
This is automatic for every cap in the question if $b\ge\ell$.
It implies \eqref{eq:polar} with $A$ bounded above and below by
positive constants times $r^{\ell-1}$ and $h$ bounded. We write
$D_d(s)$ for the log return \eqref{eq:return} starting at
$sp(0)$. Here and in Sections~\ref{sec:budgets} and~\ref{sec:windows},
$s>0$ denotes an initial \emph{radius}.

The free log drift is $h_0=a/\omega$. Use indices $i$ for the pairs
$(a_j,\omega_j)$, their negatives if $q$ is odd, and the zero pair.
For the pair $(a_i,\omega_i)$ define
\begin{equation}\label{eq:scores}
     B_i=\frac{h_0\omega_i-a_i}{\omega},\qquad
     \Gamma_i=\frac{\omega_i}{\omega}.
\end{equation}
At fixed $(\theta,r)$ and command bound $d_\diamond(r)$, with
$\diamond=-$ or $+$, the minimum log drift per unit angle is
\begin{equation}\label{eq:vertices}
          h_0-z\max_i\frac{B_i}{1+z \Gamma_i},\qquad
                         z=r^\Delta d_\diamond(r)^q .
\end{equation}
Indeed for $|v|\le1$ we have $\sum_j|v_j|^q\le1$ in the cases of
\eqref{eq:channels}. Consequently the convex hull of
$(v_1^q,\ldots,v_m^q)$ is the convex hull of zero and the allowed
signed coordinate vectors. Each of these is attained. On a convex
combination of velocities a radial-to-angular ratio is a weighted
average of the ratios, with weights proportional to the positive
angular speeds times the original weights. Evaluation at the
vertices gives \eqref{eq:vertices}. This use of a convex hull
computes a minimum even when the input image is nonconvex.

Let $R(\theta,y)$ be the radius of the free solution starting at $y$,
so
\begin{equation}\label{eq:free}
 \begin{gathered}
  R_\theta=R h_0(\theta,R),\qquad R(0,y)=y,\qquad
  \Psi(\theta,y)=R(\theta,y)/y,\\
  \psi(\theta)=\Psi(\theta,0),\qquad
  D_{\rm f}(y)=\log\Psi(2\pi,y).
 \end{gathered}
\end{equation}
These functions are analytic near $[0,2\pi]\times\{0\}$ in their
respective variables, with $\psi(\theta)=
\exp\int_0^\theta h_0(t,0)\dd t>0$. Here and below the analytic
dependence of local flows follows by complexifying the analytic
right side. On a smaller polydisk the Picard integral operator on
a short straight time segment maps a closed sup-norm ball to
itself and contracts by the time length times a derivative bound.
Its holomorphic iterates converge locally uniformly in the initial
time, final time and initial value. Finitely many compositions cover
a compact solution arc. In \eqref{eq:free} division by $y$ is
removable since $R(\theta,0)=0$.

To measure the contribution of the command, use $r=R(\theta,y)$
as a change of radial variable. Since $R_y(\theta,0)=\psi(\theta)>0$,
we may define, near $y=0$, the functions
\begin{equation}\label{eq:W}
   W_i(\theta,y)=\frac{\Psi(\theta,y)}{R_y(\theta,y)}
                   B_i(\theta,R(\theta,y)),\qquad
   W(\theta,y)=\max_i W_i(\theta,y)\ge0.
\end{equation}
The inequality uses the zero pair. In this coordinate the free motion
has $y'=0$. The actual path of \eqref{eq:scalar} expressed as a
radius will be denoted $r_s(\theta)=R(\theta,y_s(\theta))$ with
$y_s(0)=s$. Its log loss in the new coordinate is
$Z_s=\log(s/y_s(2\pi))$.

\begin{lemma}\label{lem:estimate}
Under \eqref{eq:channels}--\eqref{eq:smallact}, $y_s$ is
nonincreasing, $r_s(\theta)/s\to\psi(\theta)$ uniformly, and
\begin{align}
  D_d(s)&=D_{\rm f}(s)-(1+O(s))Z_s,\label{eq:dd}\\
  (1-o(1))s^\Delta J_-(s)&\le Z_s\le(1+o(1))s^\Delta J_+(s),
                    \label{eq:sandwich}\\
  J_\pm(s)&=\int_0^{2\pi}\psi(\theta)^\Delta W(\theta,s)
                           d_\pm(r_s(\theta))^q\dd\theta .\label{eq:Jpm}
\end{align}
The estimates are uniform over caps with a common majorant satisfying
\eqref{eq:smallact}.
\end{lemma}

\begin{proof}
By the chain rule and \eqref{eq:vertices}, $-(\log y_s)'$ lies
between the two quantities
\begin{equation}\label{eq:loss}
   z_\pm\max_i\frac{W_i(\theta,y_s)}{1+z_\pm \Gamma_i(\theta,r_s)},
             \qquad z_\pm=r_s^\Delta d_\pm(r_s)^q .
\end{equation}
The smaller ball gives the lower bound. Both quantities are
nonnegative. Bounded $h$ first gives $c_1s\le r_s\le c_2s$ on a
turn for constants $0<c_1<c_2$. Hence $z_\pm=o(1)$ uniformly and
$Z_s=o(1)$. Thus $y_s/s\to1$ and $r_s/s\to\psi$ uniformly.
Also
\[
       D_d(s)=D_{\rm f}(y_s(2\pi))-Z_s,\qquad
       |y_s(\theta)-s|\le s Z_s .
\]
Analyticity of $D_{\rm f}$ gives \eqref{eq:dd}.

The maximum in \eqref{eq:loss} is $(1+o(1))W(\theta,y_s)$
uniformly, because the zero branch
is available and all denominators tend uniformly to one. The maximum
of finitely many analytic functions is uniformly Lipschitz in $y$
on the compact strip. Replacing $W(\theta,y_s)$ by $W(\theta,s)$ in
the integrals of \eqref{eq:loss} costs at most
$C s Z_s\sup_\theta z_+=o(1)Z_s$. Moving this error to the
side containing $Z_s$ and using
$r_s^\Delta=s^\Delta\psi^\Delta(1+o(1))$ gives
\eqref{eq:sandwich}. We keep $r_s(\theta)$ as the argument of
$d_\pm$ throughout, since even a small displacement can cross
a jump.
\end{proof}

\subsection{Angular intervals of an analytic maximum}
To integrate \eqref{eq:W}, we use \lem{lem:graphs} in
Appendix~\ref{sec:choice} to order the endpoints of the intervals
on which each branch wins. The endpoints are analytic in a root
of the small parameter. We include the interval length before
expanding so that even intervals shrinking to a point contribute
with their correct mass.

\begin{construction}\label{con:measure}
Use \lem{lem:graphs} on \eqref{eq:W}. For interval $j$ interpolate
affinely between its endpoints by $\theta=\theta_j(t,z)$,
$0\le z\le1$, $t=s^{1/N}$. Multiply the winning analytic branch of
$W(\theta_j(t,z),s)$ by $\partial_z\theta_j(t,z)$, the length of the
interval. Omit an identically zero product. For each remaining
interval the product is
\begin{equation}\label{eq:cells}
     s^{\nu_j}\big(b_j(z)+O(s^{1/N})\big),\qquad
       \nu_j\in N^{-1}\mathbb Z_{\ge0},\qquad b_j\ge0,\quad b_j\not\equiv0.
\end{equation}
Indeed the product is analytic in $(t,z)$ on a neighborhood of
$\{0\}\times[0,1]$. Its first coefficient that is nonzero as a
function of $z$ is analytic and nonnegative by the sign for $t>0$.
The remainder is uniform in $z$.

If any interval remains, put $\nu=\min_j\nu_j$. Define a positive
finite measure $\mu$ and constants $C_\sigma$ for real $\sigma$ by
\begin{equation}\label{eq:mu}
  \int v\dd\mu=
  \sum_{\nu_j=\nu}\int_0^1 v(\theta_j(0,z)) b_j(z)\dd z,
       \qquad C_\sigma=\int\psi^\sigma\dd\mu>0.
\end{equation}
\end{construction}

For every continuous $v$ on the interval, the formula for $\mu$ gives
\begin{equation}\label{eq:weak}
   \int v\dd\mu_s\longrightarrow\int v\dd\mu,\qquad
   \dd\mu_s=s^{-\nu} W(\theta,s)\dd\theta .
\end{equation}
In particular $\nu$ is the order of the integral of $W$ and $\mu$
is independent of the partition. A collapsing interval of order
$\nu$ contributes a point mass. For bounded varying integrands we
will use \eqref{eq:cells} on $0\le z\le1$ before passing to upper
or lower limits.

\subsection{The power threshold and the exact return at equality}
We now compare $d(r)=c r^\alpha$ with the free displacement.
A nonzero interval is one retained in \eqref{eq:cells}, with
$b_j\not\equiv0$, even if its limiting length is zero.
All statements for a positive $c$ refer to a bound on some
neighborhood, which may depend on $c$. The exponential criterion
for $\Delta\ge0$ applies whether the free return is outward,
inward or the identity.

\begin{theorem}\label{thm:powers}
Assume \eqref{eq:channels} and \eqref{eq:jets}, and that
Construction~\ref{con:measure} has a nonzero interval.
For $\alpha,c>0$ with $\rho=\Delta+\alpha q>0$,
\begin{equation}\label{eq:powerlaw}
        D_d(s)=D_{\rm f}(s)-c^q C_\rho\,s^{\rho+\nu}(1+o(1)).
\end{equation}
If $\rho$ is rational, $D_d$ is a convergent Puiseux germ.

Suppose the free displacement is outward,
\begin{equation}\label{eq:outward}
         D_{\rm f}(s)=A_*s^k+O(s^{k+1}),\qquad A_*>0,\quad
         k\in\mathbb Z_{\ge0}.
\end{equation}
When $k>\nu+\max(\Delta,0)$, set
\begin{equation}\label{eq:critical}
   \alpha_* =\frac{k-\nu-\Delta}{q},\qquad
   \rho_*=k-\nu,\qquad c_*=(A_*/C_{\rho_*})^{1/q}.
\end{equation}
Every $\alpha<\alpha_*$ with $\alpha>0$ works for every $c>0$.
No $\alpha>\alpha_*$ works. At $\alpha=\alpha_*$ the infimal
coefficient is $c_*$. It is attained exactly when $D_d$ for
$d(r)=c_*r^{\alpha_*}$ has a negative first nonzero Puiseux
coefficient. The identically zero germ excludes attainment.

For $\Delta\ge0$ and $k\le\nu+\Delta$ no vanishing cap works
in \eqref{eq:outward}. For $\Delta\ge0$ local exponential stabilization
under any vanishing cap is equivalent to
$\ell=1$ and $D_{\rm f}(0)<0$.
\end{theorem}

\begin{proof}
We first estimate the loss to leading order. To decide equality
we then follow the exact minimizing branches through their
switches before comparing the powers and coefficients.

\step{Step 1. Leading loss.}
For the power law, $d_\pm(r_s)^q=c^q s^{\alpha q}
\psi^{\alpha q}(1+o(1))$ uniformly. Equations
\eqref{eq:sandwich} and \eqref{eq:weak} give
$Z_s=c^q C_\rho s^{\rho+\nu}(1+o(1))$ and \eqref{eq:dd} gives
\eqref{eq:powerlaw}.

\step{Step 2. Convergence for rational $\rho$.}
For a positive rational $\rho$ we first substitute
$r=w^M$ for an integer $M$ clearing its denominator, so each of
the finitely many log drift branches in \eqref{eq:vertices} is
analytic in $(\theta,w)$. Apply \lem{lem:graphs} to the branches
and make the additional root substitution furnished by that lemma.
Writing the final variable as $v=r^{1/H}$, the equation on each
interval between graphs is
\[
              v'=v F_i(\theta,v)/H
\]
for one analytic log drift $F_i$. Along the solution, at every
moving endpoint $\theta=\gamma_j(v)$ the derivative of
$\theta-\gamma_j(v(\theta))$ is $1+O(v)$, uniformly on the turn.
Thus each interior graph is crossed once, in the order of the
partition. More explicitly, the difference has opposite signs at
$0$ and $2\pi$ and is strictly increasing. At a crossing we
compare all graphs at the same positive
$v$, where their order is fixed.

Each passage is analytic in the initial value of $v$. Indeed solve
the analytic branch equation from the previous endpoint, and solve
$\theta-\gamma_j(v(\theta))=0$ for the next angle by the implicit
function theorem. At zero initial radius the derivative in $\theta$
is one. This also applies if consecutive limiting endpoints coincide,
since the branch flow exists for both small positive and small
negative durations. The finite composition gives $v_{\rm out}$
analytic in $v_{\rm in}=s^{1/H}$, with $v_{\rm out}/v_{\rm in}$
extending to a positive value at zero by the bounded log drift.
Hence $H\log(v_{\rm out}/v_{\rm in})$ is analytic in $s^{1/H}$.

\step{Step 3. Comparison with an outward free return.}
Under \eqref{eq:critical} we have $\rho_*>0$ and
$\rho+\nu-k=q(\alpha-\alpha_*)$. For $\rho>0$ the negative
term in \eqref{eq:powerlaw} dominates when $\alpha<\alpha_*$,
and the free term dominates when $\alpha>\alpha_*$. At
$\alpha=\alpha_*$ the coefficient of $s^k$ is
$A_*-c^q C_{\rho_*}$. If it vanishes, $\rho_*=k-\nu$ is rational.
Step~2 and \corol{cor:turn} then give the sign test, including
failure for an identically zero return displacement. If a smaller
exponent falls outside $\rho>0$,
its cap contains any fixed power law at $\alpha_*$ with $c>c_*$
on a smaller ball. This proves all the threshold assertions.

\step{Step 4. Arbitrary vanishing caps for $\Delta\ge0$.}
By \eqref{eq:weak} the integral of $W$ is $O(s^\nu)$ and
$d_+(r_s)=o(1)$ uniformly. Hence \eqref{eq:sandwich} yields
$Z_s=o(s^{\nu+\Delta})$ for every vanishing cap. When
$k\le\nu+\Delta$ the displacement in \eqref{eq:dd} stays
positive. The limiting angular drift is always
$h_0(\theta,0)$, with integral $D_{\rm f}(0)$. If $\ell=1$ apply
\propos{prop:mean}. If $\ell>1$ use $|f|/r=O(r^{\ell-1})$.
\end{proof}

For completeness, in the regime \eqref{eq:smallact} an inward
free return works with zero input. If $W$ vanishes identically,
\eqref{eq:loss} gives the free return for the comparison solution
under every such cap. If $D_{\rm f}\equiv0$ and $W$ is nonzero,
every such cap positive at all small positive radii works.
Indeed, $Z_s=0$ would imply $y_s\equiv s$, whereas $W(\theta,s)>0$
on an open interval by \eqref{eq:weak}. On that interval the
left-limit budget is positive and \eqref{eq:loss} gives strict loss.
A nondecreasing cap which vanishes at a positive radius is zero near
zero. Together these observations cover the remaining free germs
when $\Delta\ge0$.

\section{Which lower and upper gain ratios are possible?}\label{sec:budgets}

A nondecreasing cap can have a small ratio to the critical power at
some radii and a much larger one at others. The free motion visits
several radii during a turn. The question is how far the ratio can
fall while the total radial loss still suffices for attraction.

We keep \eqref{eq:channels}--\eqref{eq:jets} with $\Delta\ge0$,
assume $W$ is nonzero, and impose \eqref{eq:outward} with
$k>\nu+\Delta$. Use $\alpha=\alpha_*$ and $\rho=\rho_*$ from
\eqref{eq:critical}. In this section $L,U$ denote the extended
limits
\begin{equation}\label{eq:LU}
      L=\liminf_{r\downarrow0}\frac{d(r)}{r^\alpha},
      \qquad U=\limsup_{r\downarrow0}\frac{d(r)}{r^\alpha}.
\end{equation}

\subsection{The attainable pairs}
To decide whether at least one cap works, we bound the loss
on a turn passing near a radius of small gain. For finite $U$
consider the largest permitted profile around a
single radius where the ratio is $L$. Measuring radius in units
of that radius, monotonicity bounds the ratio from above on its
inner side by $L z^{-\alpha}$. Accordingly put
\begin{equation}\label{eq:BU}
 m_{L,U}(z)=
 \begin{cases}
  \min\{U,Lz^{-\alpha}\},&0<z\le1,\\
  U,&z>1,
 \end{cases}
 \qquad
 \mathcal B(L,U)=\inf_{t>0}\int\psi^\rho
                    m_{L,U}(t\psi)^q\dd\mu .
\end{equation}
The parameter $t$ is the ratio of the starting radius of a turn to
the radius under consideration. The convention at $z=1$ matters
when $\mu$ has atoms.

For $U=\infty$ an interval of subleading order in \eqref{eq:cells}
can contribute at order $s^k$. We need the largest limiting radial
factor on all intervals where this is possible. Define
\begin{equation}\label{eq:M}
  M_* =\max_{j:\,\nu_j<k-\Delta}\ \max_{0\le z\le1}
                     \psi(\theta_j(0,z)),\qquad
  \mathcal B(L,\infty)=L^q M_*^{\alpha q} C_\Delta .
\end{equation}
The maximum includes the leading intervals since $\nu<k-\Delta$.
The value $M_*$ is independent of the partition, since it equals
\begin{equation}\label{eq:Mintrinsic}
    \inf\left\{v>0:
      \int_{\{\psi>v\}} W(\theta,s)\dd\theta=O(s^{k-\Delta})\right\}.
\end{equation}
Indeed, if $v>M_*$, for small $s$ only intervals of order at least
$k-\Delta$ meet $\{\psi>v\}$. If $v<M_*$, a subinterval in $z$ of
one of the indicated indices maps into $\{\psi>v\}$ for small $s$.
The integral of its $b_j$ is positive, since a nonzero nonnegative
analytic function is positive on some part of every open interval.
This proves \eqref{eq:Mintrinsic}.

\begin{theorem}\label{thm:budgets}
For $0\le L\le U\le\infty$ under the assumptions of this section,
there exists a stabilizing cap with limits \eqref{eq:LU} if and only if
\begin{equation}\label{eq:feasible}
                         \mathcal B(L,U)\ge A_* ,
\end{equation}
where $\mathcal B(\infty,\infty)=\infty$. Every cap with these
limits permits stabilization if and only if $L>c_*$. All affirmative
constructions allow continuous static feedback smooth off the origin.
The impossibility statements hold even if only the closed-loop field
is required to be continuous with unique forward solutions.
\end{theorem}

In particular, among all stabilizing caps the smallest possible lower
ratio is $(A_*/C_\Delta)^{1/q} M_*^{-\alpha}$. Indeed the necessary
estimate for \eqref{eq:M} below holds for every upper ratio.
When $L=U=c_*$ some caps work and some fail, regardless of the
answer for the exact power in \thm{thm:powers}.

\subsection{Proof of necessity}
We prove the necessary bound on the pair first for finite $U$,
then derive the constraint on $L$ that holds for all $U$.
Suppose a cap stabilizes. By \corol{cor:turn} and \eqref{eq:dd}
we need
\begin{equation}\label{eq:required}
                   \liminf_{s\downarrow0} Z_s/s^k\ge A_* .
\end{equation}
For $L<\infty$, take $R_i\downarrow0$ with
$d(R_i)/R_i^\alpha\to L$ and first take $s=tR_i$ for a fixed $t>0$.

\step{Finite upper ratio.}
For $U<\infty$ write $\kappa_\pm(r)=d_\pm(r)/r^\alpha$. Passing to a
one-sided limit preserves the eventual upper bound $U+\eps$ for
every $\eps>0$. By \lem{lem:estimate}, since
$k=\rho+\nu$ and $r_s/s\to\psi$ uniformly,
\begin{equation}\label{eq:scaled}
 \int\psi^\rho \kappa_-(r_s)^q\dd\mu_s-o(1)
   \le \frac{Z_s}{s^k}\le
 \int\psi^\rho \kappa_+(r_s)^q\dd\mu_s+o(1).
\end{equation}
If $\theta_i\to\theta$ then $r_s(\theta_i)/R_i\to t\psi(\theta)$.
Where $t\psi(\theta)<1$, we have $d_+(r_s(\theta_i))\le d(R_i)$
eventually. Thus the upper limit of $\kappa_+(r_s(\theta_i))$ is
at most $m_{L,U}(t\psi(\theta))$ except that at argument $1$ we
only have the bound $U$. Denote this modified function by $m^+$.
Using \eqref{eq:cells} in the upper bound of \eqref{eq:scaled} gives
\[
       A_*\le \int\psi^\rho m^+(t\psi)^q\dd\mu.
\]
In detail, the intervals of order larger than $\nu$ contribute $o(1)$.
On each leading interval use $\theta_i=\theta_j(s^{1/N},z)$ for
fixed $z$ and take the upper limit under the integral using the
uniform bound. This proves the inequality for every $t>0$. Now let
$t'$ increase strictly to $t$ in that inequality. At every
$\theta$ with $t\psi(\theta)=1$ the argument $t'\psi(\theta)$
approaches one from below, so the limiting value of $m^+$ is
$L$, even on an atom of $\mu$. Bounded convergence gives
the integral with $m_{L,U}$ in \eqref{eq:BU}. Taking the infimum
proves \eqref{eq:feasible}.

\step{Any upper ratio.}
For $0<t<1/M_*$, all the intervals with $\nu_j<k-\Delta$
satisfy $r_s(\theta)<R_i$ for large $i$, uniformly by
\eqref{eq:cells} and the convergence of $r_s/s$. The other intervals
contribute only $o(s^k)$ to $s^\Delta J_+(s)$ since their total
$W$ integral is $O(s^{k-\Delta})$ and $d_+(r_s)=o(1)$.
Hence \eqref{eq:sandwich} and \eqref{eq:weak} imply
\[
      A_*\le\limsup_i Z_{tR_i}/(tR_i)^k
             \le L^q t^{-\alpha q}C_\Delta .
\]
Letting $t\uparrow1/M_*$ proves the asserted bound also for $U=\infty$.
If $L=\infty$ the cap dominates every fixed multiple of $r^\alpha$
near zero, so stabilization is immediate from \thm{thm:powers}.
For instance $d(r)=r^{\alpha/2}$ realizes $L=U=\infty$.

\subsection{Construction for strict inequality}
We realize the required lower ratio by placing widely separated
plateaus in a larger cap. We may assume $0<L<\infty$, since $L=0$ is impossible by
\eqref{eq:M} and the preceding bound. Fix
$0<m_0<\min\psi$ and $M_0>\max\psi$. By \lem{lem:estimate} every
small comparison turn stays in
\begin{equation}\label{eq:band}
                    m_0s<r_s(\theta)<M_0s.
\end{equation}
Choose $R_i\downarrow0$, with the spacing specified below, and define
a nondecreasing cap by
\begin{equation}\label{eq:plateau}
     d_0(r)=\min\big(\{d_{\rm base}(r)\}
                   \cup\{L R_i^\alpha:R_i\ge r\}\big),\qquad r>0 .
\end{equation}
It is left continuous and tends to zero. The intervals where the
base cap is reduced will be so far apart that a turn meets at most
one of them.

\step{Finite upper ratio.}
Set $d_{\rm base}(r)=U r^\alpha$ and choose the radii so that
$R_{i+1}/R_i\to0$. The intervals
are $[(L/U)^{1/\alpha}R_i,R_i]$ for all sufficiently large $i$,
with no change if $L=U$. Thus \eqref{eq:LU} holds. To bound $Z_s$
from below along a sequence $s\downarrow0$, pass to a subsequence
on which \eqref{eq:band} misses all changed intervals or meets
one with $s/R_i\to t\in(0,\infty)$. In the first case the lower
bound of \eqref{eq:scaled} tends to $U^q C_\rho$. In the second,
throughout the turn $\kappa_-(r_s)=m_{L,U}(r_s/R_i)$. Since
$m_{L,U}$ is lower semicontinuous, Fatou's lemma in the
coordinates \eqref{eq:cells} gives a lower limit at least
$\int\psi^\rho m_{L,U}(t\psi)^q\dd\mu$. Thus
$\liminf Z_s/s^k\ge\mathcal B(L,U)$. Under strict inequality in
\eqref{eq:feasible}, \eqref{eq:dd} gives a negative return
displacement for all small $s$.

\step{Infinite upper ratio.}
Choose $0<p<\alpha$ so small that
\begin{equation}\label{eq:strong}
           pq+\Delta+\nu_j<k\qquad\text{for every }\nu_j<k-\Delta .
\end{equation}
Here $p$ denotes an exponent. Use $d_{\rm base}(r)=r^p$ and
$R_{i+1}/R_i^{\alpha/p}\to0$. The changed intervals are now
$[L^{1/p}R_i^{\alpha/p}, R_i]$ for all large $i$.
The lower ratio is $L$ and the upper ratio is infinite.
If \eqref{eq:band} misses all these intervals, then
$Z_s/s^k\to\infty$ by \eqref{eq:sandwich} and \eqref{eq:strong}.
Otherwise pass to a subsequence with $R_i/s\to v\in[0,\infty]$
for the interval met.

If $v<M_*$, there is an index with $\nu_j<k-\Delta$ and a compact
subinterval in $z$ of positive $b_j$ integral on which
$\psi(\theta_j(0,z))>v$. Along it $r_s>R_i$ for small $s$,
so $d_{0,-}(r_s)=r_s^p$. The lower bound in \eqref{eq:sandwich}
is at least a positive constant times $s^{\Delta+pq+\nu_j}$,
giving $Z_s/s^k\to\infty$. If $v\ge M_*$, throughout the turn
\[
  d_{0,-}(r_s)\ge\min\{(m_0s)^p,L R_i^\alpha\}
                 \ge s^\alpha(L M_*^\alpha-o(1)).
\]
Thus $\liminf Z_s/s^k\ge L^q M_*^{\alpha q} C_\Delta$ by
\eqref{eq:weak}. Strict inequality in \eqref{eq:feasible} again
suffices.

\subsection{Closed boundary and the universal quantifier}
At equality in \eqref{eq:feasible} a vanishing relative enlargement
of \eqref{eq:plateau} suffices. For every integer $n\ge1$ the cap
$d_n=(1+1/n)d_0$ gives strictly negative log return near zero.
Indeed the two preceding arguments apply with the estimates for the
loss multiplied by $(1+1/n)^q$, including the base $r^p$ in the
unbounded case. Choose $t_n\downarrow0$ strictly so that $d_n$
gives negative log return for $0<s\le t_n$. Define
\begin{equation}\label{eq:enlarge}
        d(r)=(1+1/n)d_0(r)
        \qquad (m_0 t_{n+1}\le r<m_0t_n).
\end{equation}
Use $2d_0$ above these intervals. The multiplier is nondecreasing
in $r$ and tends to one at zero, so both ratios are unchanged.
The common majorant $2d_0$ allows \eqref{eq:band} to hold uniformly
after reducing $t_1$ and the subsequent $t_n$ if necessary.

For $t_{n+1}\le s\le t_n$ both turns for $d$ and $d_n$ stay
strictly above $m_0t_{n+1}$. There $d\ge d_n$, including the
one-sided limits. By the positive-part argument for \eqref{eq:order}
after \eqref{eq:osl}, the solution for $d$ is bounded above by that
for $d_n$. Indeed, at ordered log radii $s_1>s_2$ in this range the
left ball for $d$ at $s_1$ contains the right ball for $d_n$ at $s_2$.
Thus \eqref{eq:enlarge} gives a strictly negative return for all
small initial radii. This proves existence on the closed boundary.

\step{When every cap works.}
If $L>c_*$, every cap with these limits eventually dominates
$c r^\alpha$ for some $c_*<c<L$. If $L\le c_*$, we construct a
cap with these limits that fails at a sequence of starting radii.
For this, choose $0<L_i<c_*$
tending to $L$, and finite $U_i\ge L_i$ tending to $U$.
Take $s_i\downarrow0$ so small that the pure law bound $L_i r^\alpha$
has positive comparison displacement at $s_i$, its turn lies in
\eqref{eq:band}, and
\[
   2M_0s_i<m_0s_{i-1},\qquad
   U_i(2M_0s_i)^\alpha<L_{i-1}(m_0s_{i-1})^\alpha\quad(i\ge2).
\]
This is possible by \thm{thm:powers}. Use $d(r)=L_i r^\alpha$
on $[m_0s_i,2M_0s_i)$ and on each intervening interval
$[2M_0s_i,m_0s_{i-1})$ put
\[
           d(r)=\max\{U_i(2M_0s_i)^\alpha,L_{i-1}r^\alpha\}.
\]
The result is nondecreasing and tends to zero. The ratios on the
intervening intervals lie between $L_{i-1}$ and
$\max\{U_i,L_{i-1}\}$, attaining the latter at the left endpoint.
Thus the limits are \eqref{eq:LU}. Each selected turn remains
unchanged by uniqueness, so \corol{cor:turn} excludes stabilization.
This completes the proof of \thm{thm:budgets}.

\section{Polynomial tests of the gain boundaries}\label{sec:windows}

We first compute the constant-power boundary in a family where
the input is useful only near a shrinking set of angles. We then
vary the shape of the orbit to separate the lower and upper ratios
in \thm{thm:budgets}. All the examples in this section have a
rotating linear part with purely imaginary eigenvalues and admit
asymptotic stabilization without a prescribed cap.

\subsection{A fractional exponent and a change of attainment}
The coefficient of the input power changes sign across the
boundary of a narrowing angular region. Write $r=|x|$. For integers $h\ge1$,
$K\ge h+3$, positive even $q$, and $a>0$, $\gamma\ge0$, consider
\begin{equation}\label{eq:window}
 \dot x=Jx+
  \big[a r^{2K}+\{x_2^{2h}(r^2+\gamma x_2^2)-r^{2h+4}\}u^q\big]x .
\end{equation}
The angular speed is one. In the direction $p(\theta)$ define
$B_\gamma(\theta)=\sin^{2h}\theta(1+\gamma\sin^2\theta)$.
Only $B_\gamma(\theta)<r^2$ permits the input to decrease the log
drift. At the power cap $c r^\alpha$ the minimum is
\begin{equation}\label{eq:windowdrift}
          a r^{2K}-c^q r^{2h+2+\alpha q}
                                  (r^2-B_\gamma(\theta))_+ .
\end{equation}

\begin{prop}\label{prop:window}
For \eqref{eq:window} the critical exponent and coefficient are
\begin{equation}\label{eq:wincritical}
      \alpha_* =\frac{2K-2h-4-1/h}{q},\qquad
      c_*^q=\frac{2\pi a}{4 I_0},\qquad I_0=\frac{2h}{2h+1}.
\end{equation}
The exact cap $c_*r^{\alpha_*}$ permits stabilization if and only if
$\gamma\le h/3$. In every case the coefficient is independent of
$\gamma$.
\end{prop}

\begin{proof}
\step{The integral at fixed radius.}
First hold the radius at $s$. With $\delta=s^{2/h}$, substitution
$\sin\theta=s^{1/h}t$ on a quadrant gives
\begin{equation}\label{eq:window-int}
 \begin{aligned}
 Q(s)&=\int_0^{2\pi}(s^2-B_\gamma(\theta))_+\dd\theta
            =4s^{2+1/h} I(\delta),\\
 I(\delta)&=\int_0^{T(\delta)}
       \frac{1-t^{2h}(1+\gamma\delta t^2)}{\sqrt{1-\delta t^2}}\dd t,
       \qquad T^{2h}(1+\gamma\delta T^2)=1,\quad T(0)=1 .
 \end{aligned}
\end{equation}
The positive endpoint is analytic with $T'(0)=-\gamma/(2h)$.
The numerator vanishes at the endpoint. Expanding the integrand
at zero and taking account of the upper limit gives
\begin{equation}\label{eq:coefficients}
 \begin{aligned}
 I(\delta)&=I_0+ I_1\delta+ I_2\delta^2+O(\delta^3),\\
 I_1&=\tfrac12\left(\tfrac13-\tfrac{1}{2h+3}\right)
                -\tfrac{\gamma}{2h+3}
             =\frac{h/3-\gamma}{2h+3},\\
 I_2&=\frac{3h}{20(2h+5)}-\frac{\gamma}{2(2h+5)}
                              +\frac{\gamma^2}{4h}.
 \end{aligned}
\end{equation}
Indeed, write $F(t,\delta)$ for the integrand in
\eqref{eq:window-int}. Since $F(T(\delta),\delta)=0$, the
derivative $I'(\delta)$ is the integral of $F_\delta$ up to
$T(\delta)$. Thus
\[
 I_2=\int_0^1\left(\tfrac38 t^4(1-t^{2h})
                      -\tfrac\gamma2 t^{2h+4}\right)\dd t
       +\tfrac12 F_\delta(1,0)T'(0),
       \qquad F_\delta(1,0)=-\gamma .
\] At $\gamma=h/3$ it equals
$h(1/36-1/(60(2h+5)))>0$.

\step{The moving radius.}
For the actual return take $\alpha=\alpha_*$ and fix $c>0$.
On a turn $s/2\le r_s\le2s$ for small $s$, since the drift in
\eqref{eq:windowdrift} tends uniformly to zero. The negative term
is supported where $|\sin\theta|\le(2s)^{1/h}$, of length
$O(s^{1/h})$, and is $O(s^{2K-1/h})$. The absolute log change
on every partial turn is therefore $O(s^{2K})$, giving
$r_s=s(1+O(s^{2K}))$. Replacing $r_s$ by $s$ in the free term
costs $O(s^{4K})$ in the integral. In the negative term the
pointwise error is $O(s^{4K-1/h})$ by the Lipschitz bound of the
positive part, on the same set of length $O(s^{1/h})$. Hence
\begin{equation}\label{eq:win-return}
 D_d(s)=s^{2K}\big(2\pi a-4c^q I(s^{2/h})\big)+O(s^{4K}).
\end{equation}
As $2K>4/h$, the first nonzero sign after the leading cancellation
is negative precisely for $\gamma\le h/3$, including equality by
the sign of $I_2$. This proves the assertions by \corol{cor:turn}
and comparison with the strict alternatives at $\alpha_*$.

\step{A feedback at each feasible coefficient.}
At exponent $\alpha_*$ the controller can smooth the switch
within the useful interval. Let $\chi$ be smooth with values
in $[0,1]$, zero on $(-\infty,0]$ and one on $[1,\infty)$. Set
\begin{equation}\label{eq:win-law}
        u=c r^{\alpha_*}
               \chi\!\left(\frac{r^2-B_\gamma(\theta)}
                                  {r^{2+\sigma}}\right),
                         \qquad \sigma>4/h .
\end{equation}
The change in log drift at a fixed state is $O(r^{2K-1/h+\sigma})$
on the useful set and zero elsewhere. The preceding partial-turn
estimate applies to this law as well, so the extra error in
\eqref{eq:win-return} is $O(s^{2K+\sigma})$. It preserves every
strict sign used for stabilization. The law is continuous at zero,
smooth elsewhere, and the field is $O(r)$, giving forward uniqueness.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
\begin{scope}[x=5.3cm,y=10.4cm]
\fill[deepteal!12] plot[domain=-.6:.6,samples=101] (\x,{sin(deg(\x))^2}) -- (.6,.34)--(-.6,.34)--cycle;
\draw[very thick,deepteal] plot[domain=-.6:.6,samples=101] (\x,{sin(deg(\x))^2});
\draw[->] (-.64,0)--(.69,0) node[below] {$\theta$};
\draw[->] (-.62,0)--(-.62,.38) node[above] {$r$};
\draw[burnt,line width=1.1pt] (-.52359878,.25)--(.52359878,.25);
\draw[burnt,line width=1.1pt,dashed] (-.25268026,.0625)--(.25268026,.0625);
\draw[dotted] (-.62,.25) node[left] {$1/4$}--(-.52359878,.25);
\draw[dotted] (-.62,.0625) node[left] {$1/16$}--(-.25268026,.0625);
\node at (0,.297) {active region};
\node[anchor=west,deepteal,inner sep=1pt] (edge) at (.55,.129) {$r=\sin^2\theta$};
\draw[->,deepteal] (edge.west)--(.47,{sin(deg(.47))^2});
\node[below] at (0,0) {$0$};
\node[below] at (-.523599,0) {$-\pi/6$};
\node[below] at (.523599,0) {$\pi/6$};
\draw[densely dotted] (-.523599,0)--(-.523599,.25);
\draw[densely dotted] (.523599,0)--(.523599,.25);
\end{scope}
\begin{scope}[shift={(5.2,0)},x=4.4cm,y=3.2cm]
\fill[deepteal!12] (0,0)--plot[domain=0:1,samples=81] (\x,{1-\x^4})--cycle;
\draw[->] (0,0)--(1.26,0) node[below] {$t$};
\draw[->] (0,0)--(0,1.21) node[above] {normalized depth};
\draw[deepteal,very thick] plot[domain=0:1,samples=81] (\x,{1-\x^4});
\draw[deepteal,very thick] (1,0)--(1.17,0);
\node[left] at (0,1) {$1$};
\node[below] at (0,0) {$0$};
\node[below] at (1,0) {$1$};
\node at (.425,.5) {$(1-t^4)_+$};
\node[anchor=west] at (.76,.92) {$t=\dfrac{\sin\theta}{\sqrt r}$};
\end{scope}
\end{tikzpicture}
\caption{Active angular intervals at $r=1/4$ (solid) and
$r=1/16$ (dashed), and normalized depth for $h=2$, $\gamma=0$.}
\label{fig:window}
\end{figure}

For $h=2$ and $\gamma=0$ the active region in
Figure~\ref{fig:window} is $r>\sin^2\theta$. On a positive
quadrant the depth divided by $r^2$ is
$(1-t^4)_+$, with $t=\sin\theta/\sqrt r$. The Jacobian enters
only when integrating in \eqref{eq:window-int}. In general,
width of order $r^{1/h}$ and depth of order $r^2$ contribute
the factor $r^{2+1/h}$. Balancing
$2h+2+\alpha q+2+1/h=2K$ explains the term $-1/h$ in the
numerator of \eqref{eq:wincritical}.

\subsection{Varying the radius along a turn}
The width calculation determines the effect of a power cap.
For an arbitrary monotone cap it also matters at which radii
the effective angles occur. Take $\kappa>1$, a positive integer $K$, and
\begin{equation}\label{eq:ellipse}
     A_\kappa=\begin{pmatrix}0&-\kappa\\1/\kappa&0\end{pmatrix},
       \qquad F(x)=A_\kappa x+a r^{2K} x,\qquad a>0.
\end{equation}
From the initial ray $p(0)$ the linear solution of unit initial
length is $(\cos t,\kappa^{-1}\sin t)$. Thus
\begin{equation}\label{eq:ellipse-data}
 \begin{aligned}
 \psi(\theta)&=(\cos^2\theta+\kappa^2\sin^2\theta)^{-1/2},\qquad
 \omega(\theta)=\kappa\sin^2\theta+\kappa^{-1}\cos^2\theta,\\
 k&=2K,\qquad A_*=a\int_0^{2\pi}\psi^{2K}\frac{\dd\theta}{\omega}.
 \end{aligned}
\end{equation}
Indeed the tangential speed is unchanged by the radial drift.
After dividing the radius by $\psi$, the derivative of the log of
this quotient in angle is $a r^{2K}/\omega$. Integration gives
\eqref{eq:ellipse-data}.

We first use an input that acts throughout the turn. The
variation of the radius then allows a lower ratio strictly
below $c_*$ for each fixed finite upper ratio $U>c_*$.

\begin{example}\label{ex:ellipse}
For $K=1$ and $f=F-u^q x$ with integer $q\ge1$ one has
$\Delta=\nu=0$, $\dd\mu=\dd\theta/\omega$, $\alpha=2/q$,
$c_*^q=a$. At the critical coefficient $u=c_*r^{2/q}$ cancels
the nonlinear term $a r^2 x$. The remaining field $A_\kappa x$
has
\[
    \frac{d\log r}{dt}=(\kappa^{-1}-\kappa)\sin\theta\cos\theta .
\]
The radius varies along each ellipse and returns to its initial
value after one turn. The least possible lower ratio over
arbitrary stabilizing caps satisfies
\[
        L_{\min}^q=a\,\frac{1+\kappa^{-2}}{2},
\]
by \eqref{eq:M}, since $M_*=1$ and the time average of the squared
radius on the unit-start ellipse is $(1+\kappa^{-2})/2$.
Even for each fixed finite $U>c_*$ there are attainable $L<c_*$.
Indeed, $m_{c_*,U}(z)>c_*$ except at $z=1$, and every
level set of $\psi$ has $\mu$-measure zero. Thus the integral in \eqref{eq:BU}
is strictly greater than $A_*$ at each $t$. It is lower
semicontinuous in $t$ by Fatou's lemma and equals $U^q C_\rho$
for $t$ sufficiently small or large. Its infimum is strictly
greater than $A_*$. The same holds for $L$ slightly below $c_*$
by lower semicontinuity jointly in $L,t$ on the resulting compact
range, with the constant tails uniform for $L$ near $c_*$.
\end{example}

The next example separates every finite upper ratio from an
unbounded one. In the free system \eqref{eq:ellipse}, the direction
where an input helps most at leading order is now a direction of
least radius. A weaker input is available at the largest radii.

\begin{example}\label{ex:infinite}
Take $K>h+2$ for a positive integer $h$ and add to
\eqref{eq:ellipse} the two channels
\begin{equation}\label{eq:two}
    f(x,u)=F(x)+\big[(x_1^{2h}-r^{2h+2})u_1^q
                     -r^{2h+4}u_2^q\big]x,\qquad q\ge2\ \text{even}.
\end{equation}
Here $\Delta=2h$ and $\nu=2+1/h$. Every finite $U$ requires
$L\ge c_*$, while $U=\infty$ admits exactly
$L\ge c_*\kappa^{-\alpha_*}$, including equality.
\end{example}

\begin{proof}
Both channels are radial. In \eqref{eq:W}, apart from a positive
analytic factor $\Psi/(R_y\omega)$ with $R_y$ referring to the free
radius in \eqref{eq:free}, the score at current radius $r$ is
\[
                     \max\{r^2-\cos^{2h}\theta,\ r^4\}.
\]
On a free turn, $r/s\to\psi>0$ uniformly. The first term is
positive on intervals of length $O(s^{1/h})$ near the two vertical
directions and at least a fixed multiple of $s^2$ on smaller
intervals of comparable length. The integral of the second term
is $O(s^4)$. Thus \eqref{eq:cells} gives $\nu=2+1/h$ and
$\mu$ is supported where $\psi=1/\kappa$. For finite $U$,
taking $t=\kappa$ in \eqref{eq:BU} gives the infimum $L^q C_\rho$.
For $U=\infty$, since $4<2K-2h$, the $r^4$ term on every fixed
open interval gives $M_*=1$ by \eqref{eq:Mintrinsic}.
As $C_\rho=\kappa^{-\alpha_*q}C_\Delta$, \thm{thm:budgets}
gives exactly the stated pairs.
\end{proof}

\section{Scope of the criteria}\label{sec:limits}

In \eqref{eq:leading} the strict margin \eqref{eq:authority}
ensures uniform access to all sufficiently small angular velocities.
For odd $n\ge3$, \thm{thm:odd} decides asymptotic
stabilization for every nondecreasing vanishing cap.
The stationary threshold $b_\lambda$ suffices for a prescribed
positive rate in $\tau$, but we do not prove that it is necessary
for a radius-dependent command when $c_\lambda<b_\lambda$.

For even $n\ge6$, the closed-path formula determines the power
threshold. Under Definition~\ref{def:contact}, \thm{thm:contact}
decides critical attainment at zero leading mean, and \propos{prop:flat}
covers arbitrary
caps for a class with a common radial minimum along an orbit.
General monotone caps in even dimension and the case of
degenerate contact with general analytic corrections remain open. Attainment of a
positive limiting rate without a stationary or embedded periodic
minimizer is also unresolved here. In dimension four the path
construction for a circle requires
an unknotted witness. In \thm{thm:contact} the hypothesis applies
to every circle in Definition~\ref{def:contact}. The general
threshold in that dimension
remains open, since \lem{lem:isotopy} does not handle knots.

The scalar comparison in \eqref{eq:scalar} uses the common
oriented direction flow of \eqref{eq:polar}. Outside that setting,
\thm{thm:realize} applies under \eqref{eq:sep} but still requires
a suitable comparison inclusion. Without separation,
\exmp{ex:winding} shows that continuity of the command itself
can affect the answer.

For \eqref{eq:channels} with $b\ge\ell$, the scalar criterion covers
every nondecreasing vanishing cap. The two quantifiers in
\thm{thm:budgets} give different
answers at $L=U=c_*$. At this pair there are both successful
and unsuccessful caps, so the limits alone cannot decide a
given cap. The Puiseux test decides the sign as
a statement about analytic germs. It supplies no uniform stopping
rule for recognizing an identically zero displacement by computing
coefficients. For $b<\ell$, large caps may allow stops or reversals
in angle. The power comparison in \thm{thm:powers} covers such
larger caps when a smaller law in the rotating regime suffices.
For the balanced powers of \thm{thm:focus} the infimum and all
positive-rate questions are determined by leading data. In the
remaining case of a stationary direction with zero radial speed at
$w_0$, we have no general asymptotic attainment test for arbitrary
analytic higher order terms. A classification for general analytic
systems without the directional hypotheses remains open.

\medskip
\begin{samepage}
\noindent\textbf{Use of artificial intelligence.}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.
\par\end{samepage}

\appendix
\section{Analytic choices with one small parameter}\label{sec:choice}

Two uses of analyticity require control of ties, even when a
minimum at zero is degenerate. We first order finitely many
functions on an interval, as used in \sect{sec:analytic}. The same
root argument will then give the minimizing direction in
\eqref{eq:d0}.

\begin{lemma}\label{lem:graphs}
For a finite family of real analytic functions of $(\theta,y)$
near $[0,2\pi]\times\{0\}$ there is an integer $N\ge1$ and a finite
ordered partition of $[0,2\pi]$ with endpoints analytic in
$t=y^{1/N}$, for all small $y>0$, such that the ordering of the
functions on each open interval is fixed. Distinct endpoints for
$t>0$ may have the same limit at zero.
\end{lemma}

\begin{proof}
Identical functions are tied everywhere. For every other pair
we divide its difference by the largest power of $y$ that
divides it. The resulting function on $y=0$ is not identically
zero, so there are only finitely many zeros
on the closed interval. Near any such zero $\theta_*$ complexify
the difference $H$ and enclose $\theta_*$ in a small complex disk
containing no other zero at $y=0$. For small complex $y$ there are
no boundary zeros and the number $m_*$ inside, with multiplicity,
is fixed. Their power sums of degrees $j=1,\ldots,m_*$ are the
holomorphic functions
\[
        \frac{1}{2\pi i}\int_{\partial\mathrm{disk}}
            z^j\frac{\partial_z H(z,y)}{H(z,y)}\dd z .
\]
Newton's identities give a monic polynomial in $z$ with holomorphic
coefficients and exactly these roots.

Let $P$ denote this polynomial and $Q=P/\gcd(P,\partial_z P)$
over the field of meromorphic germs in $y$. Then $Q$ is
square-free and $Q\mid P\mid Q^{m_*}$. On a sufficiently small
punctured disk, the coefficients of $Q$ and of the two quotients
are holomorphic and the discriminant of $Q$ never vanishes.
The two divisibilities therefore give the same distinct roots
for $P$ and $Q$ at each such $y$. The simple roots of $Q$
continue holomorphically along paths in that disk by the implicit
function theorem. One turn permutes a finite set of roots, so after
$y=t^N$ with $N$ a multiple of the permutation order every root is
single valued. The roots stay in the chosen disk, hence extend
holomorphically over $t=0$ by removability.

On the positive real axis the imaginary part of a branch either
vanishes identically or has no zeros sufficiently near zero.
Keep the real branches, include the endpoints $0,2\pi$, take a
common multiple for $N$, and order by the signs of analytic
differences. The same procedure discards branches outside the
interval. Away from the chosen disks the normalized differences
are bounded away from zero for small $y$. This accounts for all
changes of order and proves the assertion.
\end{proof}

For the next result the number of spatial variables can be
arbitrary. We include an elementary finite covering argument to
make precise the selection used in the odd-dimensional theorem.

\begin{lemma}\label{lem:selection}
Let $A(s,p)$ be analytic on a neighborhood of $\{0\}\times S$.
For all sufficiently small $s>0$ the minimum over $p\in S$ is
a convergent Puiseux germ of $s$ and can be realized by a point
whose coordinates are convergent Puiseux germs.
\end{lemma}

\begin{proof}
We construct a finite cover by induction on the number of
spatial variables. We then sample the critical points in the
charts of $S$.

\step{Step 1. The inductive assertion.}
For finitely many analytic functions on a neighborhood
of $\{0\}\times K$, with $K$ compact in $\R^d$, we can cover $K$
for each sufficiently small $s>0$ by finitely many sets $U_j(s)$
in that neighborhood's spatial slice, each with the following
properties.
\begin{itemize}
\item Within $U_j(s)$ any two points can be joined by a piecewise
$C^1$ path. Each function has constant sign there, allowing zero.
\item Each $U_j(s)$ has a sample point analytic in a root of $s$
at zero. The finite list of samples works for all sufficiently
small positive $s$ and the signs at each sample are fixed.
\end{itemize}
The sets may overlap and may extend beyond $K$. We can require
that their closures stay in a fixed compact subset of any prescribed
open neighborhood of $K$, by restricting the original domain and
working in finitely many smaller closed boxes. The case $d=0$ is the sign rule
for analytic germs.

\step{Step 2. A polynomial in the last coordinate.}
Suppose the assertion holds in dimension $d-1$. Near each
point of $K$, discard identically zero germs and divide
each remaining function by its largest common power of $s$.
For each resulting function the spatial germ at $s=0$ is nonzero.
Choose a common last coordinate direction on which none of their
first nonzero homogeneous terms vanishes. Write spatial coordinates
as $(x,t)$ centered at the point. As in \lem{lem:graphs}, a small
complex disk in $t$ and the contour integrals of power sums give,
for each function, a monic polynomial with coefficients analytic
in $(s,x)$ whose roots in the disk are exactly the zeros there
with multiplicities. A nonvanishing function gives polynomial
one. Work in a smaller real interval $[-a,a]$ in this disk.
Multiply all the polynomials together with $(t-a)(t+a)$ to get
$P$.

\step{Step 3. Graphs and strips over the base.}
On a small compact base box in the $x$ coordinates apply the
induction hypothesis to all minors of the Sylvester matrix of
$P,P_t$, keeping the covering sets in the domain of the coefficients.
Constant rank gives a constant number of distinct complex roots.
Indeed the nullity of the map $(U,V)\mapsto UP+VP_t$ for
$\deg U<\deg P_t$, $\deg V<\deg P$, is $\deg\gcd(P,P_t)$, by
dividing out the gcd and using coprimality. Subtract this nullity
from $\deg P$ to count distinct roots.

On each connected base set, distinct roots cannot split or
coalesce. Near a base point choose disjoint disks about these roots.
Each disk retains its multiplicity and has at least one distinct
root, hence just one. For a real root use a conjugation-invariant
disk. The root stays real and locally equals its contour sum
divided by its multiplicity, an analytic function restricted to
the set. Membership in each original polynomial is locally constant
by the same root counts. Thus the ordered real roots between
$-a$ and $a$, including the two endpoints, are continuous with
local analytic extensions. Their graphs and the strips between
consecutive graphs give the required sets over that base.
Piecewise smooth paths lift to each graph, and in a strip one can
use its middle graph and vertical segments. Each original function
therefore has constant sign on each set.

\step{Step 4. Samples and the minimum.}
At a base sample, the coefficients of $P$ are analytic in a root
of $s$. In this parameter the coefficients are bounded near zero,
so all roots of the monic polynomial are bounded. In the
continuation argument of \lem{lem:graphs}, the puncture is
therefore removable after a further root substitution. The
ordered real roots are convergent Puiseux germs. Roots and
successive midpoints yield samples for the graphs and strips.
The signs at those samples are fixed after decreasing the parameter
interval. Finitely many smaller boxes cover $K$, which completes
the induction.

Finally cover $S$ by finitely many compact subsets of analytic
charts. Apply the assertion to all chart derivatives of $A$ in
the spatial variables. Every set containing a critical point
consists of critical points and $A$ is constant on it by the
path property. The least of the finitely many critical sample
values is the global minimum. Comparison of their Puiseux germs
selects a single minimizing branch for all sufficiently small
positive $s$.
\end{proof}

\end{document}